\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{authblk}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{claim}{Claim}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\exconn}{\operatorname{ex}^{\mathrm{conn}}_r}
\newcommand{\B}{\mathcal{B}}
\newcommand{\BP}{\mathcal{B}P}
\allowdisplaybreaks[1]

\begin{document}
		\title{Exact connected Tur\'an numbers for Berge paths
		\thanks{  Leilei Zhang’s work was supported by  the National Natural Science Foundation of China (Grant Nos. 12601664, 12571365), JSPS KAKENHI (Grant No.~25KF0036), the Hubei Provincial Natural Science Foundation of China (Grant No.~2025AFB309), the China Postdoctoral Science Foundation (Grant No.~2025M773113), the Fundamental Research Funds for the Central Universities, Central China Normal University (Grant No.~CCNU24XJ026).}}

	\author[1]{Leilei Zhang\footnote{Email: \texttt{mathdzhang@163.com.}}}

	\affil[2]{\small School of Mathematics and Statistics, Key Laboratory of Nonlinear Analysis \& Applications (Ministry of Education), Central China Normal University, Wuhan, China}
	
	\date{}
	\maketitle
	\maketitle
	\vspace{-3em}
	\setlength{\abovedisplayskip}{8pt plus 2pt minus 4pt}
	\setlength{\belowdisplayskip}{8pt plus 2pt minus 4pt}
	\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
	
\begin{abstract}
	In this paper, we determine the maximum number of edges in a connected 
	$r$-uniform hypergraph on $n$ vertices containing no Berge path of length 
	$k$, for all $r\ge3$, $k\ge8$ and $n>r$. For $8\le k\le r$, we determine 
	the exact value for every $n>r$ by considering two types of constructions: 
	blocks sharing a common vertex and sunflowers with a core of size $k-2$. 
	When $n\ge3r$ and $k<r$, the former always attains the maximum. 
	However, when $k=r$, the latter may have more edges and provides a 
	counterexample to a previously stated result for sufficiently large $n$. 
	For $k\in\{r+1,r+2\}$ and $n>k$, we show that the maximum is 
	$\max\{2k-r-2,n-r+1\}$. For $k\ge r+3$ and $k+1\le n\le k+r-2$, 
	we prove that the unique extremal hypergraph consists of a complete 
	$r$-uniform hypergraph on $k-1$ vertices and one additional edge 
	containing all the remaining vertices. For $n\ge k+r-1$, we establish 
	an exact formula involving three constructions, one of which is 
	possible only if $r-1$ divides $n-k+1$. In particular, we show that 
	the connected Turán number of Berge paths need not be nondecreasing 
	in $n$. Our results extend several previous results for sufficiently 
	large $n$ to arbitrary orders. We also characterize the extremal 
	hypergraphs in several ranges of $n$.
\end{abstract}
	\noindent\textbf{Keywords:} Berge paths, connected hypergraphs, extremal hypergraphs, Tur\'an numbers. 
	
	\noindent\textbf{2020 Mathematics Subject Classification:} 05C35, 05C65.
	
	\section{Introduction}
	
	All hypergraphs in this paper are finite and simple unless otherwise stated. An $r$-uniform hypergraph (an $r$-graph for short) is a hypergraph in which each edge has size $r$. Its order is its number of vertices. A Berge path of length $k$ is a sequence $v_0,e_1,v_1,\ldots,e_k,v_k$ of distinct vertices and distinct edges with $\{v_{i-1},v_i\}\subseteq e_i$ for $1\le i\le k$. Its order is $k+1$. A Berge cycle of length $c\ge2$ consists of $c$ distinct vertices $v_1,\ldots,v_c$ and $c$ distinct edges $e_1,\ldots,e_c$ such that $\{v_i,v_{i+1}\}\subseteq e_i$ for $1\le i\le c$, where $v_{c+1}=v_1$. The vertices and edges in these sequences are their \emph{defining vertices} and \emph{defining edges}. The circumference of a hypergraph is the length of a longest Berge cycle, or zero if none exists.
	
	The incidence graph of $H$ has parts $V(H)$ and $E(H)$, with adjacency defined by containment. We call its edge nodes \emph{labels}. An $r$-graph is connected if its incidence graph is connected. A vertex in just one edge is \emph{private}. Let $\BP_k$ be the family of Berge paths of length $k$. We denote by $\exconn(n,\BP_k)$ the maximum number of edges in a connected $n$-vertex $r$-graph containing no member of $\BP_k$, whenever such a graph exists. Without connectivity we use $\operatorname{ex}_r(n,\BP_k)$. Throughout, $k$ counts edges. Thus $\BP_k$ corresponds to paths of order $k+1$ in~\cite{LL}. We use $\binom uv=0$ for $0\le u<v$ and let $\ind_P$ be $1$ if $P$ holds and $0$ otherwise.
	
	One of the basic problems in extremal graph theory is to determine the maximum number of edges in a graph that contains no path of a given length. Erd\H{o}s and Gallai~\cite{EG59} proved that a graph on $n$ vertices containing no path of length $k$ has at most $(k-1)n/2$ edges. Faudree and Schelp~\cite{FS75} determined the exact value $u\binom{k}{2}+\binom{v}{2}$, where $n=uk+v$ and $0\le v<k$. If the graph is connected and $n>k\ge4$, Kopylov~\cite{Kopylov} proved that the maximum is
	\[
	\max\left\{\binom{k-1}{2}+n-k+1,\ \binom b2+a(n-b)\right\},
	\qquad a=\lfloor(k-1)/2\rfloor,\quad b=k-a.
	\]
	Balister, Gy\H{o}ri, Lehel and Schelp~\cite[Theorem~1.3]{BGLS} characterized the extremal connected graphs. Stability results related to the theorems of Erd\H{o}s--Gallai and Kopylov were obtained by F\"uredi, Kostochka and Verstra\"ete~\cite{FKV16} and F\"uredi, Kostochka, Luo and Verstra\"ete~\cite{FKLV18}.
	
	These problems have been widely studied for uniform hypergraphs. For $n>r\ge3$, Gy\H{o}ri, Katona and Lemons~\cite{GKL} proved the upper bounds $n(k-1)/(r+1)$ for $3\le k\le r$ and $n\binom kr/k$ for $k\ge r+2$. Davoodi, Gy\H{o}ri, Methuku and Tompkins~\cite{DGMT} proved the latter bound for $k=r+1$. Gy\H{o}ri, Lemons, Salia and Zamora~\cite[Corollary~1]{GLSZ} determined the exact value for $4\le k\le r$, and Cheng, Gerbner, Hama Karim, Miao and Zhou~\cite[Theorem~1.3]{CGHMZ} determined the exact value for $k\ge r+1$. Together with the case $k=3$ discussed below, these results state that, for $n=uk+v$ with $0\le v<k$,
	\[
	\operatorname{ex}_r(n,\BP_k)=
	\begin{cases}
		(k-1)\lfloor n/(r+1)\rfloor+\ind_{r+1\mid n+1},&3\le k\le r,\\
		u\binom kr+\binom vr,& k\ge r+1 .
	\end{cases}
	\]
	For $k=2$, the edges must be disjoint, so the answer is $\lfloor n/r\rfloor$.
	
	We now consider connected $r$-graphs with $r\ge3$. For $n=r$ there is one edge, and for $r<n\le k$ the complete $r$-graph contains no Berge path of length $k$. For $n>r$, connectivity implies the existence of two intersecting edges, so there is no connected $\BP_2$-free $r$-graph. For $k=3$ and $r<n\le2r-2$, Zhang, Broersma, Gy\H{o}ri, Tompkins and Wang~\cite[Proposition~2.1]{ZBGTW} obtained the value two. For $n\ge2r-1$, they obtained $(n-1)/(r-1)$ if $(r-1)\mid(n-1)$, and showed that the class is empty otherwise. The extremal hypergraph in the former case is a sunflower with a one-vertex core. Recall that a sunflower is a family of edges each consisting of a fixed core and a petal, where the petals are pairwise disjoint.
	
	For completeness, the connected result for $k=3$ also yields the formula above without connectivity. A connected component with $t\ge1$ edges has at least $(r+1)\lfloor t/2\rfloor+r\ind_{t\text{ odd}}$ vertices. For $t\le2$ this follows from simplicity. For $t\ge3$, the result just stated implies that the component has at least $1+t(r-1)$ vertices, which is at least the claimed lower bound since $r\ge3$. The sum of these lower bounds over all components with a total of $m$ edges is at least $(r+1)\lfloor m/2\rfloor+r\ind_{m\text{ odd}}$, since $2r\ge r+1$. This number is attained by disjoint pairs of intersecting edges on $r+1$ vertices, together with one further disjoint edge when $m$ is odd. Solving the resulting inequality for $m$ yields the stated formula for $k=3$.
	
	For $3\le k\le r$, Kostochka and Luo~\cite[Corollary~2.9]{KL} proved
	\[
	\exconn(n,\BP_k)\le\max\left\{k-1,\frac{kn}{2r-k+4}\right\}.
	\]
	
	For $4\le k\le r$ and $r<n\le2r$, the exact value is $k-1$. The upper bound follows from~\cite[Corollary~1]{GLSZ}. For the lower bound, take $k-1$ distinct $r$-sets on $r+1$ vertices, all containing a common vertex. By replacing repeated occurrences of other vertices in the edges by distinct new vertices, one at a time, we obtain connected hypergraphs of every order up to $1+(k-1)(r-1)\ge2r$.
	
	We make two remarks on Proposition~2.2 of~\cite{ZBGTW}, as stated in that paper. It gives the value four for $k=4$ and $n\le r+4$, but the result above shows that the value is three for $n=r+1$. For $n\ge r+5$, the proposition states the upper bound $\max\{(n-5)/(r-1)+3,(n-4)/(r-2)+2\}$ and an additional nonexistence assertion. The nonexistence assertion fails when $(r,n)=(4,13)$, since $3\nmid n-5$ and $2\nmid n-4$, yet the sunflower of four edges with a one-vertex core and disjoint petals is connected and contains no $\BP_4$.
	
	Write $k-1=2h+\varepsilon$, where $\varepsilon\in\{0,1\}$. For $5\le k\le r$, sufficiently large $n$ and $r\nmid n$, Zhang et al.~\cite[Theorem~2.1]{ZBGTW} asserted that
	\begin{equation}\label{eq:prior-block}
		\exconn(n,\BP_k)=h\lfloor(n-1)/r\rfloor+\varepsilon.
	\end{equation}
	Zhang et al. also considered the corresponding problem for multihypergraphs in~\cite[Lemma~2.1]{ZBGTW}. Their construction from blocks with a common vertex attains the right-hand side of~\eqref{eq:prior-block}. However, the formula is not true for all the stated values of $r$ and $k$. Consider a sunflower of $m$ edges with a core of size $k-2$ and with disjoint petals of size $r-k+2$. It has $n=k-2+m(r-k+2)$ vertices and contains no $\BP_k$, since every internal vertex of a Berge path belongs to the core. For $k=r\ge5$, let $m=rs$, where $s$ is a positive integer. Then $n=2rs+r-2$, so $r\nmid n$ and the right side of~\eqref{eq:prior-block} is $2sh+\varepsilon<rs=m$. Thus~\eqref{eq:prior-block} fails for arbitrarily large $n$, including the boundary case in~\cite[Theorem~1.4]{LL}. For $(r,k)=(7,6)$ the same construction with $m=7s$ has $n=21s+4$ and $7s>6s+1$ for $s\ge2$.
	
	The construction for $k=r$ is also a counterexample to Lemma~2.2 of~\cite{ZBGTW}. A longest Berge path has length $r-1$, since it can use all $r-2$ core vertices as internal vertices and a petal vertex at each end. Every defining vertex of a Berge cycle belongs to the core, so the circumference is at most $r-2$. A vertex set meeting at most $j<rs$ edges is disjoint from the core and therefore contains at most $2j$ vertices. In particular, when $j=2$ or $j=r-1$, this is less than $2r-2$ or $2r-1$, respectively, as required by the two alternatives of that lemma.
	
	For $k\ge r+1$, previous work determined the exact value for sufficiently large $n$. Zhang et al.~\cite[Theorem~2.2]{ZBGTW} obtained $\exconn(n,\BP_{r+1})=n-r+1$. For $r+2\le k\le2r$, Li and Luo~\cite[Theorem~2.1]{LL} proved
	\[
	\exconn(n,\BP_k)=\binom{k-2}{r}+n-k+2
	\quad\text{if}\quad n\ge\max\left\{(r-1)^2,k-2+2\binom{k-2}{r-1}\right\}.
	\]
	Together with the result for $k=r+1$, this confirms Conjecture~5.1 of~\cite{ZBGTW} for $r+1\le k\le2r-1$ and also covers $k=2r$. At $k=r+2$ the value is again $n-r+1$.
	
	For long paths, Gy\H{o}ri, Methuku, Salia, Tompkins and Vizer~\cite{GMSTV} proved that for fixed $r$,
	\[
	\lim_{k\to\infty}\lim_{n\to\infty}
	\frac{\exconn(n,\BP_k)}{k^{r-1}n}=\frac{1}{2^{r-1}(r-1)!}.
	\]
	For $k\ge2r+1$ and sufficiently large $n$, the exact value is
	\[
	\exconn(n,\BP_k)=\binom{b}{r}+(n-b)\binom{a}{r-1},
	\qquad a=\lfloor(k-1)/2\rfloor,\quad b=k-a .
	\]
	F\"uredi, Kostochka and Luo~\cite[Theorem~18]{FKL} proved this for $k\ge4r$, and Gy\H{o}ri, Salia and Zamora~\cite[Theorem~11]{GSZ} proved it with uniqueness for $k\ge2r+13$. The extremal hypergraph in their result is obtained by choosing a set $A$ of size $a$ and taking every $r$-set that meets $A$ in at least $r-1$ vertices. When $k$ is even, it also contains every $r$-set in $A\cup\{u,v\}$ for two fixed vertices $u,v$ outside $A$.
	
	Gerbner, Nagy, Patk\'os, Salia and Vizer~\cite[Theorems~6 and~7]{GNPSV} proved a stability result for $k\ge(2+\eta)r+C_\eta$ and sufficiently large $n$, where $\eta>0$ and $C_\eta$ depends only on $\eta$. More precisely, if a connected $\BP_k$-free $r$-graph has more than
	\[
	\binom{b+1}{r}+(n-b-1)\binom{a-1}{r-1}
	\]
	edges, then it is contained in a hypergraph obtained from the above construction on at most $n$ vertices by adding edges that meet the old vertex set only in $A$, each containing at least two new vertices, with the sets of new vertices pairwise disjoint. When $k$ is even, the initial construction may instead consist of all $r$-sets meeting $A$ in at least $r-1$ vertices together with one additional edge. Under the additional condition that every vertex has degree at least two, their result requires no added edges with new vertices. Zhao, Gerbner and Zhou~\cite[Theorem~1.8]{ZGZ} extended the formula to $k\ge2r+1$ and showed that the threshold cannot be lowered for this formula.
	
	Our goal in this paper is to determine the exact value for arbitrary order.
	
	Our first theorem establishes~\eqref{eq:prior-block} when $8\le k<r$, $n\ge3r$ and $r\nmid n$. It also determines the exact value for every other $n>r$ when $8\le k\le r$.
	
	\begin{theorem}\label{thm:short}
		Let $8\le k\le r$ and $n>r$, with $k-1=2h+\varepsilon$ and $\varepsilon\in\{0,1\}$. For $n<3r$, the value of $\exconn(n,\BP_k)$ is $k-1$, except that it is $k$ at $n=3r-1$ and also at $n=3r-2$ if $k=r$. For $n\ge3r$,
		\begin{equation}\label{eq:short}
			\exconn(n,\BP_k)=\max\left\{\left\lfloor\frac{n-k+2}{r-k+2}\right\rfloor,\ \beta(n)\right\},
			\qquad \beta(n)=h\left\lfloor\frac{n-1}{r}\right\rfloor+\varepsilon+\ind_{r\mid n}.
		\end{equation}
		For $k<r$, the second term is at least the first.
		
		For $n=3r-1$, an extremal hypergraph consists of $k-2$ distinct $r$-sets on an $(r+1)$-set $U$ and two additional edges meeting each other and $U$ only at a common vertex $u$, where $u$ belongs to at least $k-3$ of the first $k-2$ edges. If $k<r$, these are all the extremal hypergraphs, up to isomorphism.
		
		If $k=r$ and $n=3r-1$, there is one more extremal hypergraph: take a sunflower of $r$ edges with a core of size $r-2$ and replace one occurrence of a core vertex by a new vertex. If $k=r$ and $n\in\{3r-2,3r\}$, the unique extremal hypergraphs are sunflowers with the same core size and $r$ and $r+1$ edges, respectively.
	\end{theorem}
	
	Our second theorem deals with $k=r+1$ and $k=r+2$. The two terms in the formula are equal when $n=2k-3$.
	
	\begin{theorem}\label{thm:transition}
		Let $r\ge3$, $k\in\{r+1,r+2\}$, $k\ge7$ and $n\ge k+1$. Then
		\[
		\exconn(n,\BP_k)=\max\{2k-r-2,\,n-r+1\}.
		\]
	\end{theorem}
	
	Our last theorem determines the exact value for $k\ge r+3$. In this range a complete $r$-graph on $k-1$ vertices may occur in an extremal hypergraph.
	
	\begin{theorem}\label{thm:long}
		Let $r\ge3$, $k\ge r+3$ and $n\ge k+1$. If $k+1\le n\le k+r-2$, then
		\[
		\exconn(n,\BP_k)=\binom{k-1}{r}+1.
		\]
		Up to isomorphism, the unique extremal $r$-graph consists of all $r$-subsets of a $(k-1)$-set and one further edge containing all $n-k+1$ vertices outside this set.
		
		If $n\ge k+r-1$, let $a=\lfloor(k-1)/2\rfloor$ and $b=k-a$. Then
		\begin{equation}\label{eq:long}
			\medmuskip=2mu \thickmuskip=3mu
			\exconn(n,\BP_k)=\max\left\{
			\binom br+(n-b)\binom a{r-1},\,
			\binom{k-2}r+n-k+2,\,
			\binom{k-1}r+\frac{n-k+1}{r-1}\right\}.
		\end{equation}
		The third term is included only when $(r-1)\mid(n-k+1)$.
	\end{theorem}
	
	Together, these theorems determine $\exconn(n,\BP_k)$ for every $r\ge3$, $k\ge8$ and $n>r$. It is worth noting that, due to the divisibility condition in Theorem~\ref{thm:long}, $\exconn(n,\BP_k)$ is not always nondecreasing in $n$. For example, for $(r,k)=(3,10)$ the values at $n=12,13,14$ are $60,86,68$, respectively.
	
	The remainder of the paper is organized as follows. In Section~\ref{sec:prelim} we present several useful lemmas. Sections~\ref{sec:short} and~\ref{sec:upper} contain the proof of Theorem~\ref{thm:short}, first for small $n$ and then by counting the vertices in the components outside a longest cycle. In Section~\ref{sec:transition} we prove Theorem~\ref{thm:transition} according to the circumference of the hypergraph. In Section~\ref{sec:long} we prove Theorem~\ref{thm:long} by finding a $(k-1)$-vertex induced subhypergraph in which every two vertices are joined by a spanning Berge path. The edges meeting its complement explain the divisibility condition in~\eqref{eq:long}.
	
	\section{Preliminaries}\label{sec:prelim}
	
	For a graph or hypergraph $H$, let $e(H)$ and $\delta(H)$ denote its number of edges and its minimum vertex degree, respectively. For a Berge cycle $C$, let $V(C)$ and $E(C)$ be the sets of its defining vertices and defining edges. The two consecutive defining vertices joined by a defining edge are its \emph{defining pair}. If $C$ is a cycle in the incidence graph, then $V(C)$ contains both vertex nodes and labels.
	
	In a labelled family, repeated edges have different labels. Recall that a vertex in only one edge is private. The \emph{nonprivate incidence graph} is obtained from the incidence graph by deleting all private vertices. When some incidences are deleted, the remaining neighbours of a label form its \emph{support}. The multiplicity of a support is the number of labels having that support, and the minimum rank is the smallest support size. Isolated vertices are counted unless otherwise stated. A block of a graph is a maximal connected subgraph with no cut vertex. For a real number $x$, let $x_+=\max\{x,0\}$.
	
	We first state two results on long Berge cycles that will be used for short paths.
	
	\begin{lemma}[Gy\H{o}ri, Lemons, Salia and Zamora~{\cite[Theorems~9 and~11]{GLSZ}}]\label{lem:glsz}
		Let $R\ge j+2$ and $j\ge2$. Let $\mathcal H$ be an $R$-uniform labelled family on $N$ vertices with $t\ge1$ labels and no Berge cycle of length at least $j+1$. Then
		\[
		t\le j\left\lfloor\frac{N-1}{R-1}\right\rfloor.
		\]
		If $\mathcal H$ is simple, then $t\le j\lfloor(N-1)/R\rfloor+\ind_{R\mid N}$.
	\end{lemma}
	
	For $t=qj+s\ge1$, where $0\le s<j$, the bound for simple families in Lemma~\ref{lem:glsz} is equivalent to
	\[
	N-1\ge qR+R\ind_{s>0}-\ind_{s=1}
	=R\lceil t/j\rceil-\ind_{t\equiv1\pmod j}=: \Phi_j^{(R)}(t).
	\]
	Indeed, if $s=0$, then the bound holds precisely when $N-1\ge qR$, since $(q-1)j+1<qj$. If $s=1$, then it holds precisely when either $\lfloor(N-1)/R\rfloor\ge q+1$ or $\lfloor(N-1)/R\rfloor=q$ and $R\mid N$, namely when $N-1\ge(q+1)R-1$. If $s\ge2$, then it holds precisely when $N-1\ge(q+1)R$.
	
	We observe that $\Phi_j^{(R)}(t_1+t_2)\le\Phi_j^{(R)}(t_1)+\Phi_j^{(R)}(t_2)$ for positive integers $t_1,t_2$. If $\lceil(t_1+t_2)/j\rceil<\lceil t_1/j\rceil+\lceil t_2/j\rceil$, then the difference between the right-hand side and the left-hand side is at least $R-2>0$. Suppose that the ceilings are equal. If $t_1\equiv1\pmod j$, then $j\mid t_2$, since otherwise $\lceil(t_1+t_2)/j\rceil=\lceil t_1/j\rceil+\lceil t_2/j\rceil-1$. The same holds with the indices exchanged. Hence if the right-hand side has a unit deduction, then it has only one, and the left-hand side has the same deduction. This proves the inequality.
	
	\begin{lemma}[Kostochka and Luo~{\cite[Theorem~2.13]{KL}}]\label{lem:kl}
		Let $G$ be a $2$-connected bipartite graph with parts $X,Y$, where $|X|,|Y|\ge s$, $s\ge4$ and $R\ge s+1$. If $G$ has no cycle of length at least $2s$, then
		\[
		(2R-s+2)|X|\le s\left(|Y|-1+\sum_{x\in X}(R-d_G(x))_+\right).
		\]
	\end{lemma}
	
	We will repeatedly join two Berge cycles whose defining nodes in the incidence graph are disjoint. Take a shortest incidence path joining their sets of defining nodes. Its interior is disjoint from both sets. At an end that is a vertex node, remove either incident defining edge from the corresponding cycle to obtain a spanning path ending at that vertex. At an end that is a label, remove that defining edge from the cycle. The remaining cycle edges form a path spanning its defining vertices, and the removed edge joins an end of this path to the connector. Applying this at both ends yields a Berge path that contains all defining vertices of the two cycles and all internal vertex nodes of the connector: no label or vertex is repeated, by the choice of the shortest path.
	
	\begin{lemma}\label{lem:circ}
		Every Berge cycle in a connected $\BP_k$-free $r$-graph of order $n\ge k+1$ has length at most $k-1$.
	\end{lemma}
	\begin{proof}
		Let $C$ be a Berge cycle. If $C$ has at least $k+1$ defining vertices, then $k$ consecutive defining edges form a Berge path of length $k$. Suppose that $C$ has length $k$. Since $n\ge k+1$ and the hypergraph is connected, some edge $f$ meets both $V(C)$ and its complement. Let $w\in f\setminus V(C)$. If $f\in E(C)$, remove $f$ from the cycle, leaving a Berge path of length $k-1$ whose ends lie in $f$. Extend this path to $w$ through $f$. If $f\notin E(C)$, let $v\in f\cap V(C)$ and remove one of the two defining edges at $v$. The remaining Berge path has length $k-1$ and ends at $v$, so we again extend it to $w$ through $f$. In either case we obtain a Berge path of length $k$, a contradiction.
	\end{proof}
	
	For $S\subseteq V(H)$, let $H[S]$ denote the hypergraph on $S$ whose edges are the edges of $H$ contained in $S$. We say that $H[S]$ is Hamilton-connected if for any two distinct vertices of $S$, there is a Berge path between them in $H[S]$ with defining vertex set $S$. For a family $\B$ of hyperedges, let $\partial_2\B$ denote the set of pairs contained in its members. These pairs form the edge set of the \emph{shadow} of $\B$. We say that a graph lifts to $\B$ if its edges can be assigned distinct members of $\B$ that contain them.
	
	\begin{lemma}[Li and Luo~{\cite[Lemma~2.6]{LL}}]\label{lem:spacing}
		Let $X,Y$ be subsets of the vertex set of a cycle of length $m$, with $|X|,|Y|\ge a\ge1$. Suppose that every pair of distinct vertices $x\in X$ and $y\in Y$ has distance at least $s+1$ on the cycle, where $s\ge1$. If $|X\cap Y|\le a-1$, then $m\ge 2a+2s+|X\cap Y|(s-1)$.
	\end{lemma}
	
	\begin{lemma}[Kostochka, Luo and McCourt~{\cite[Theorem~1.4]{KLM23}}]\label{lem:klm}
		Let $H$ be an $r$-graph of order $N$. If $N-1\ge r>N/2\ge3$ and $\delta(H)\ge r-1$, or if $(r,N)=(3,5)$ and $\delta(H)\ge3$, then $H$ is Hamilton-connected.
	\end{lemma}
	
	\begin{lemma}\label{lem:outside}
		Let $r,k\ge3$ and let $H$ be a connected $\BP_k$-free $r$-graph on $n\ge k+1$ vertices. Suppose that $|Q|=k-1$ and $H[Q]$ is Hamilton-connected. If there is only one edge outside $H[Q]$, then it contains all vertices outside $Q$. Otherwise, all edges outside $H[Q]$ meet $Q$ in the same single vertex, and their intersections with $V(H)\setminus Q$ partition this set into $(r-1)$-sets.
	\end{lemma}
	
	\begin{proof}
		First we show that every edge of $H$ meets $Q$. Suppose that there is a two-edge Berge path from a vertex $a$ of $Q$ through two distinct vertices outside $Q$. Since both edges of this path are outside $H[Q]$, appending it to a Hamilton path in $H[Q]$ ending at $a$ yields a Berge path of length $(k-2)+2=k$, a contradiction. Take a shortest incidence path from $Q$ to any vertex outside $Q$. All its vertex nodes other than its first node belong to $V(H)\setminus Q$ by minimality, so the above argument shows that the path has only one label. Hence each vertex outside $Q$ lies in an edge meeting $Q$. If an edge $f$ is disjoint from $Q$, take any $x\in f$ and an edge $e$ containing $x$ that meets $Q$, and choose $a\in e\cap Q$ and $y\in f\setminus\{x\}$. The path $a,e,x,f,y$ is forbidden by the same argument. Thus every edge meets $Q$, as claimed.
		
		If only one edge lies outside $H[Q]$, it contains every vertex outside $Q$, since $H$ is connected. Suppose now that there are at least two such edges. Let $e,f$ be distinct edges outside $H[Q]$. If there are distinct vertices $x\in e\setminus Q$ and $y\in f\setminus Q$, and distinct vertices $a\in e\cap Q$ and $b\in f\cap Q$, then a Hamilton path from $a$ to $b$ in $H[Q]$ extends at its ends through $e$ and $f$ to a Berge path of length $k$. Thus no such choice is possible.
		
		Since $n-|Q|\ge2$, if an edge $e$ has only one vertex $x$ outside $Q$, we may take another edge $f$ that contains a vertex $y\notin Q\cup\{x\}$. By the first paragraph, there is a vertex $b\in f\cap Q$. As $|e\cap Q|=r-1\ge2$, there exists $a\in(e\cap Q)\setminus\{b\}$. This gives the forbidden choice above. Therefore each edge outside $H[Q]$ has at least two vertices outside $Q$.
		
		If two distinct edges $e,f$ share a vertex $x$ outside $Q$, choose $a\in e\cap Q$ and $y\in f\setminus(Q\cup\{x\})$. The path $a,e,x,f,y$ is again forbidden by the first paragraph. Thus their parts outside $Q$ are disjoint. Since their parts inside $Q$ are nonempty, the forbidden choice of $a,b$ above forces $e\cap Q=f\cap Q$ to be a singleton. This holds for any pair of edges outside $H[Q]$. By $r$-uniformity and connectivity, their parts outside $Q$ therefore partition $V(H)\setminus Q$ into $(r-1)$-sets.
	\end{proof}
	
	The next lemma gives restrictions on the edges meeting the complement of a cycle of length $k-1$; see also~\cite[Claim~3.2]{LL}.
	
	\begin{lemma}\label{lem:external}
		Let $H$ be a connected $\BP_k$-free $r$-graph of order $n\ge k+1$, where $r+1\le k\le2r$. Let $C$ be a Berge cycle of length $c=k-1$ and let $U=V(C)$. An edge is \emph{external} if it meets $V(H)\setminus U$. Let $p$ be the number of external defining edges of $C$. For each external edge $f_i\notin E(C)$, let $T_i=f_i\cap U$ and $X_i=f_i\setminus U$. Then every $T_i$ is nonempty, the $X_i$ are pairwise disjoint, and the two defining edges of $C$ at each vertex of $T_i$ are contained in $U$. Moreover,
		\[
		p\le c-|T_i|-1,\qquad p\le c-|T_i|-|T_j|\quad\text{for }i\ne j.
		\]
	\end{lemma}
	\begin{proof}
		Recall that $H$ has no Berge path on $c+2$ vertices and, by Lemma~\ref{lem:circ}, no Berge cycle of length at least $c+1$.
		
		We first show that each $T_i$ is nonempty. Suppose for a contradiction that $T_i=\varnothing$. Take a shortest incidence path from the defining nodes of $C$ to the label $f_i$. Its interior avoids the defining nodes of $C$, and its last vertex belongs to $f_i$ but no earlier vertex does. Open $C$ at the first node of this path as in the above argument for joining cycles. The resulting path passes through all $c$ defining vertices of $C$ and ends with the label $f_i$. Since $f_i$ is disjoint from $U$ and no other vertex of the path belongs to $f_i$ except its last vertex node, we may extend it to another vertex of $f_i$. This yields a Berge path on at least $c+2$ vertices, a contradiction.
		
		Next let $g$ be a defining edge joining $u$ to $v\in T_i$, and suppose that some $x\in g\setminus U$. If $y\in X_i\setminus\{x\}$, start at $x$ and reach $u$ through $g$, follow all the remaining defining edges of $C$ from $u$ to $v$, and reach $y$ through $f_i$. Since $x,y$ are distinct vertices outside $U$ and $f_i\notin E(C)$, this is a Berge path on $c+2$ vertices. If there is no such $y$, then $X_i=\{x\}$, and replacing $u,g,v$ in $C$ by $u,g,x,f_i,v$ yields a Berge cycle of length $c+1$. Both cases are impossible. Thus every external defining pair lies in $U\setminus T_i$. As $1\le |T_i|\le r-1<c$, deleting $T_i$ from the ordinary cycle on $U$ leaves a disjoint union of nonempty paths with at least one component. The number of defining pairs remaining is therefore at most $c-|T_i|-1$, so $p\le c-|T_i|-1$.
		
		We now show that $X_i\cap X_j=\varnothing$ for $i\ne j$. Suppose that $x\in X_i\cap X_j$. If one part, say $X_j$, contains a vertex $y\ne x$, then opening $C$ at a vertex $v\in T_i$ and appending $v,f_i,x,f_j,y$ there yields a Berge path on $c+2$ vertices. Thus $X_i=X_j=\{x\}$, and, since $H$ is simple, $T_i,T_j$ are distinct $(r-1)$-sets. If consecutive vertices of $C$ belong to $T_i$ and $T_j$, respectively, then replacing the defining edge between them by the two-edge path through $f_i,x,f_j$ yields a Berge cycle of length $c+1$. Consequently every pair of distinct vertices from $T_i,T_j$ has distance at least two on $C$. Since $|T_i\cap T_j|\le r-2$, applying Lemma~\ref{lem:spacing} with $a=r-1$ and $s=1$ gives $c\ge2r$, contrary to $c=k-1\le2r-1$.
		
		Finally orient $C$ and let $T_j^-$ be the set of predecessors of vertices in $T_j$. If $T_i\cap T_j^-\ne\varnothing$, then removing the defining edge from a vertex of $T_i$ to its successor in $T_j$ yields a Berge path through all $c$ defining vertices. Since $X_i\cap X_j=\varnothing$, we can extend the path at its two ends using $f_i$ and $f_j$, respectively, to obtain a Berge path on $c+2$ vertices, a contradiction. Hence $T_i$ and $T_j^-$ are disjoint. The first vertex of an external defining pair avoids $T_i$ by the second paragraph of the proof, and it also avoids $T_j^-$ since its successor avoids $T_j$. Therefore at least $|T_i|+|T_j^-|=|T_i|+|T_j|$ of the $c$ defining pairs are not external, yielding $p\le c-|T_i|-|T_j|$.
	\end{proof}
	
	\section{Constructions and small orders for short paths}\label{sec:short}
	
	We prove Theorem~\ref{thm:short} in this section and the next. Throughout these two sections, suppose that $8\le k\le r$ and $k-1=2h+\varepsilon$, where $\varepsilon\in\{0,1\}$. In particular, $h\ge3$, and $\varepsilon=1$ if $h=3$. Let $M(n)$ be the value stated in the theorem, with $M(r)=1$.
	
	We first make two observations. Let $E_1v_1E_2\cdots v_{t-1}E_t$ be a path on $t\le r$ labels in the incidence graph of a simple $r$-graph. If $t=1$, then any two vertices of $E_1$ yield a Berge path. If $t\ge2$, then, by simplicity, for $S=\{v_1,\ldots,v_{t-1}\}$ we have
	\[
	|E_1\setminus S|,|E_t\setminus S|\ge r-t+1\ge1,\qquad
	|(E_1\cup E_t)\setminus S|\ge r-t+2\ge2.
	\]
	Hence we can choose distinct vertices in $E_1\setminus S$ and $E_t\setminus S$ to obtain a Berge path of length $t$. We call this operation \emph{endpoint completion}. In particular, in a $\BP_k$-free $r$-graph every incidence path with label ends has at most $k-1$ labels.
	
	We can increase the order of a connected $\BP_k$-free $r$-graph with $n$ vertices and $m$ edges to any integer between $n$ and $1+m(r-1)$, without changing $m$. Indeed, fix a spanning tree of its incidence graph. For each incidence outside the tree, replace the corresponding vertex of the edge by a new private vertex. Each such step preserves simplicity and connectivity: the spanning tree remains, with the new vertex adjacent to one label. Since the new vertex is private, the operation creates no new incidence path with label ends. By endpoint completion, the resulting family is still $\BP_k$-free. There are $rm-(n+m-1)$ incidences outside the tree, as required. We call this operation \emph{padding}.
	
	We now prove the lower bounds. For the constructions in this section, a block of size $j\ge2$ consists of $j$ distinct $r$-sets on $r+1$ vertices that contain a fixed vertex, called the root; a block of size one is a single edge containing the root. If several blocks have only the root in common, each Berge path uses at most two blocks, since any change of block uses the root as a defining vertex.
	
	For $r<n\le3r-2$, take a block of size $k-1$ and pad it to order $n$, which is possible since $1+(k-1)(r-1)\ge3r-2$. At $n=3r-1$, take the family on $U$ together with the two extra edges in Theorem~\ref{thm:short}. This family has $k$ edges. A path containing both extra edges must also contain the root $u$ between them and cannot contain a third edge. Thus the family contains no $\BP_k$.
	
	For $k=r$ and $n\ge3r-2$, let $m=\lfloor(n-r+2)/2\rfloor$. A sunflower with core of size $r-2$ and $m$ edges has order $r-2+2m\in\{n-1,n\}$. If its order is $n-1$, replace one occurrence of a core vertex by a new private vertex. Since any internal defining vertex of a Berge path must be in the old core, every Berge path in either family has length at most $r-1$.
	
	For $n\ge3r$, write $n-1=ar+s$, where $0\le s<r$. Take $a$ blocks of sizes $h+\varepsilon,h,\ldots,h$ with a common root. Here $a\ge2$ and the family has $ar+1$ vertices. If $s=r-1$, add one further edge meeting the blocks only at the root; otherwise pad to order $n$. The latter is possible since $1+ah(r-1)\ge(a+1)r$. The two largest blocks together have $2h+\varepsilon=k-1$ edges, so these constructions are $\BP_k$-free. In both cases the number of edges equals $ah+\varepsilon+\ind_{s=r-1}=\beta(n)$.
	
	It remains to compare the two terms in~\eqref{eq:short} when $r>k$. Let $D=r-k+2$. Since $r-k\ge1$ and $h\ge3$,
	\[
	hD-r=(h-1)(r-k-1)+h-\varepsilon-2\ge0.
	\]
	Consequently,
	\[
	k-2+(\beta(n)+1)D-n
	=a(hD-r)+(\varepsilon+\ind_{s=r-1})D+r-1-s>0.
	\]
	Indeed, if $s<r-1$, the last term is positive, and if $s=r-1$, the second term is positive. It follows that $\lfloor(n-k+2)/D\rfloor\le\beta(n)$, which proves all the lower bounds. We also observe that $M(n)$ is nondecreasing: $\beta(n)-\beta(n-1)=\ind_{r\mid n}+(h-1)\ind_{r\mid n-1}\ge0$ for $n>3r$, and $\beta(3r)=k=M(3r-1)$. The other term in~\eqref{eq:short} is nondecreasing as well.
	
	For the upper bounds, we first consider paths from a fixed vertex $v$ of a connected $r$-graph $J$ with $u$ edges. For $2\le p\le r-2$, write $\Phi_p=\Phi_p^{(r)}$ as in Section~\ref{sec:prelim}, and let $\Phi_1(u)=u(r-1)$. We claim that if every Berge path starting at $v$ has length at most $p$, where $1\le p\le r-2$, then $|V(J)|-1\ge\Phi_p(u)$. For $p\ge2$, suppose for a contradiction that $J$ contains a Berge cycle of length at least $p+1$. In the incidence graph, take a shortest path from $v$ to the defining nodes of the cycle and follow the cycle from its first node, stopping at the $(p+1)$st label. This is possible since the interior of the first path avoids the cycle. The last edge has at least $r-(p+1)\ge1$ vertices not yet used, so we obtain a path of length $p+1$ from $v$, a contradiction. By Lemma~\ref{lem:glsz}, $|V(J)|-1\ge\Phi_p(u)$. For $p=1$, if an edge does not contain $v$, a shortest incidence path from $v$ to its label contains at least two labels; using the first two yields a Berge path of length two from $v$. Thus all edges contain $v$. If two of them share another vertex, they again form a path of length two from $v$. Hence they are disjoint outside $v$ and $|V(J)|-1=u(r-1)$.
	
	For $3\le u\le r-1$, we have $1+\Phi_{u-1}(u)=2r$ and $1+\Phi_{u-2}(u)\ge2r+1$. In the second inequality, if $u=3$, then $1+\Phi_1(3)=3r-2\ge2r+1$; if $u\ge4$, then $1+\Phi_{u-2}(u)=1+2r$. Hence every vertex of $J$ is the first vertex of a Berge path using all $u$ edges when $|V(J)|\le2r-1$, and at least $u-1$ edges when $|V(J)|\le2r$. In the former case, connectivity follows from $|V(J)|\le2r-1$, since any two edges have a common vertex.
	
	Let $\mathcal H$ be a connected $\BP_k$-free $r$-graph with $m\ge k$ edges. Add a new vertex $c$ to the vertex side of its incidence graph and join it to every label. Let $B$ be the enlarged vertex side and let $R=r+1$. Then $|B|=n+1$, and each label has degree $R$. Every path with distinct label ends in the original incidence graph forms a cycle through $c$ in the new graph. Conversely, a cycle with at least $k$ labels, whether or not it contains $c$, contains a path with $k$ labels avoiding $c$, a contradiction to endpoint completion. We also claim that every longest cycle contains $c$. Indeed, a longest cycle that avoids $c$ omits a label since it has at most $k-1<m$ labels. Take a shortest path from an omitted label to that cycle in the original incidence graph. From its first node on the cycle, follow the cycle through all its labels, ending at a label. Adding $c$ yields a longer cycle, a contradiction.
	
	Following Kostochka, Luo and Zirlin~\cite[Section~2]{KLZ}, choose a longest cycle $C=y_1a_1\cdots y_\ell a_\ell y_1$ and a label $x$ outside $C$ such that $t=|N(x)\cap V(C)|$ is maximum. We call $(C,x)$ a \emph{tight pair}. Here $y_1=c$, the $y_i$ belong to $B$, the $a_i$ are labels, $\ell\le k-1$, and indices are taken cyclically. For a label $a$, let $d_C(a)=|N(a)\cap V(C)|$ and $\overline N(a)=N(a)\setminus V(C)$. Call $a_i$ a successor if $y_i\in N(x)$, and full if $d_C(a_i)=\ell$. Two distinct labels $a_i,a_j$ cross at $q$ if, after exchanging $i,j$ if necessary, $q$ lies strictly between $i$ and $j$ in the cyclic order and $y_{q+1}\in N(a_i)$, $y_q\in N(a_j)$. In applying the arguments of~\cite{KLZ}, we may keep all of $B$, the labels of $C$, $x$ and at most one other label. The degrees of the remaining labels and the tightness of the pair are unchanged, and the number of remaining labels is at most $\ell+2\le R$, as required in~\cite{KLZ}.
	
	\begin{claim}\label{c:lem16}
		Let $g=R-\ell$ and $s=(n-3r)_+$. If $2\le t<\ell$, $R\ge s+8$, $g>s$ and $2(g-1)>s+1$, then $t=2$. In either orientation, the degree sum on $C$ of the two successors is at most $\ell+2$, and if they cross, one of them is full.
	\end{claim}
	\begin{proof}
		Let $\sigma=\sum_{i:y_i\in N(x)}d_C(a_i)$. By~\cite[Claims~2.2 and~2.3]{KLZ}, the neighbourhoods of $x$ and the successors are pairwise disjoint outside $C$. Therefore $3R-2+s\ge |B|\ge\ell+(R-t)+tR-\sigma$, and hence
		\begin{equation}\label{eq:successor-degree-sum}
			\sigma\ge\ell+(t-2)(R-1)-s.
		\end{equation}
		Suppose first that a successor is full. By the first cycle exchange in the proof of~\cite[Lemma~2.6]{KLZ}, we may replace any other successor by $x$ without changing $V(C)\cap B$. By the choice of $(C,x)$, each of the other successors has at most $t$ neighbours on $C$. Thus $\sigma\le\ell+t(t-1)$. If $t\ge3$, then~\eqref{eq:successor-degree-sum} together with $t\le\ell-1\le R-3$ yields
		\[
		s+2\ge(t-2)(R-t-2)=R-5+(t-3)(R-t-3)\ge s+3,
		\]
		a contradiction. Hence $t=2$ and $\sigma\le\ell+2$.
		
		Suppose next that no two successors cross. Summing~\cite[Lemma~2.5]{KLZ} over all pairs of successors yields $(t-1)\sigma\le\binom t2(\ell+2)$. If $t\ge3$, then~\eqref{eq:successor-degree-sum}, $R\ge s+8$ and $g\ge s+1$ give
		\[
		0\ge(t-2)(R+g-2)-2t-2s\ge(t-3)(2s+5)+1,
		\]
		a contradiction. It follows that $t=2$ and $\sigma\le\ell+2$.
		
		Finally, suppose that two successors cross at $q$ and that none of the successors is full. The cycle exchanges in Case~2 of the proof of~\cite[Lemma~2.6]{KLZ} yield $d_C(a_q)\le t$ and $\overline N(a_q)\cap\overline N(b)=\varnothing$ for $b=x$ and for each successor $b\ne a_q$. If $a_q$ is not a successor, then the disjoint neighbourhood $\overline N(a_q)$ contains at least $R-t$ additional vertices. As in~\eqref{eq:successor-degree-sum}, this gives
		\[
		\ell+(t-2)(R-1)-s+R-t\le\sigma\le t(\ell-1),
		\]
		which implies $(t-1)g\le s+t-2$. However, $(t-1)g\ge(t-1)(s+1)>s+t-2$. Thus $a_q$ must be a third successor. Since $\sigma\le(t-1)(\ell-1)+t$, by~\eqref{eq:successor-degree-sum} we have $(t-2)(g-1)\le s+1<2(g-1)$, so $t=3$.
		
		For the chosen pair of successors, the only possible crossing index is that of the third successor. There are $\ell-2$ possible indices, and each missing incidence on $C$ at either of the two labels excludes at most one of them: for one arc it excludes an incidence with a predecessor and for the other arc an incidence with a successor, on disjoint sets of vertices. Thus the degree sum of the pair on $C$ is at most $2\ell-(\ell-3)$. As the third successor has degree at most three on $C$, by~\eqref{eq:successor-degree-sum} and $R\ge s+8$ we obtain
		\[
		\ell+7\le\ell+R-1-s\le\sigma\le2\ell-(\ell-3)+3=\ell+6,
		\]
		a contradiction. Reversing $C$ gives the assertion for the other orientation.
	\end{proof}
	
	\begin{claim}\label{c:thm3}
		Let $\mathcal H$ be a connected $\BP_k$-free $r$-graph with $m\ge k$ edges. Suppose that $n<3r$, or that $n=3r$ and $m>k$, or that the nonprivate incidence graph is $2$-connected and $n\le4r-k+\ind_{r>k}$. Then either $t=\ell$ and $n\ge k-2+m(r-k+2)$, or $n=3r-1$, $m=k$ and the nonprivate incidence graph has a cut vertex. In the latter case every tight pair has $t=2$, $\ell=k-1$, and its omitted edge has only one nonprivate vertex.
	\end{claim}
	\begin{proof}
		First we show that $\ell\ge3$. If $\ell\le2$, then there is no incidence path with three labels and label ends. Hence for every edge meeting two distinct other edges, both intersections are the same singleton. The intersection graph of the hyperedges is connected and the neighbours of each vertex form a clique, so the graph is complete. Since $m\ge k\ge8$, all pairs of edges then intersect in the same vertex and are disjoint outside it. We obtain $n=1+m(r-1)>4r$, a contradiction. Hence $\ell\ge3$. Let $C^+[a,b]$ and $C^-[a,b]$ denote the forward and reverse paths, respectively, from $a$ to $b$ on $C$; if $a=b$, this is a single node.
		
		Suppose that $t=\ell$. By~\cite[Lemma~2.7]{KLZ}, every off-cycle neighbour $w$ of a cycle label is private: if another label contains $w$, then the latter label joins $w$ to $c$ even after the first label is removed, contrary to that lemma. If $x$ shares an off-cycle vertex $w$ with an omitted label $v\ne x$, then $C^+[c,y_\ell]xwv c$ is a cycle with $\ell+1$ labels, a contradiction.
		
		We claim that no two other omitted labels share an off-cycle vertex. Otherwise, their component after removing $V(C)$ (in the enlarged incidence graph) avoids $x$. By connectivity of the original incidence graph and the privacy property above, there is a label $u$ in the component meeting $y_j$ for some $2\le j\le\ell$. As this component contains more than one label, $u$ shares an off-cycle vertex $w$ with another label $v$ of the component. The cycle
		\[
		C^+[c,y_{j-1}]\,x\,C^-[y_\ell,y_j]\,u\,w\,v\,c
		\]
		has $(j-2)+1+(\ell-j)+2=\ell+1$ labels, again a contradiction. It follows that every original vertex outside $\{y_2,\ldots,y_\ell\}$ is private. Let $\Delta$ be the number of missing incidences between these $\ell-1$ vertices and the $m$ labels. Counting the private vertices yields
		\begin{equation}\label{eq:private-order}
			\begin{split}
				n&=\ell-1+m(r-\ell+1)+\Delta\\
				&=k-2+m(r-k+2)+(k-1-\ell)(m-1)+\Delta.
			\end{split}
		\end{equation}
		This proves the first assertion. Moreover, at $n=3r-1$, $m=k$, this equality reads $1=(k-3)(r-k)+(k-1-\ell)(k-1)+\Delta$. Since $k\ge8$, we obtain $r=k$, $\ell=k-1$ and $\Delta=1$. The nonprivate incidence graph is then $K_{r,r-2}$ minus one edge and is $2$-connected.
		
		Suppose now that $t<\ell$. With $s=(n-3r)_+$ and $g=R-\ell$, our assumptions yield $s\le r-k+\ind_{r>k}$ and $g\ge r-k+2$. In particular, $R\ge s+8$ and $g\ge s+1$. If $g=s+1$, we necessarily have $r>k$, $s=r-k+1\ge2$ and $\ell=k-1\ge7$. In this case $2(g-1)=2s>s+1$; if $g\ge s+2$, we again have $2(g-1)>s+1$. Since $c\in N(x)$, we have $t\ge1$, and Claim~\ref{c:lem16} leaves only $t=1$ and $t=2$.
		
		We next show that a node $H$ of $C$ separates the omitted labels from all other nodes of $C$ in the original incidence graph. If $t=2$, take $H=y_j$ with $N(x)\cap V(C)=\{c,y_j\}$. If $t=1$, every omitted label avoids all $y_i$ except $c$. By connectivity, there are an omitted label $x$ and a cycle label $a_j$ with a common off-cycle neighbour $z$. Choose such an $x$ and let $H=a_j$. Note that no omitted label has an off-cycle neighbour in common with $a_1$ or $a_\ell$, since such a label could be inserted next to $c$ to obtain a longer cycle. Hence $2\le j\le\ell-1$ when $t=1$.
		
		Deleting $c,H$ from $C$ leaves two paths with label ends, namely
		\[
		P_1=C^+[u,q],\qquad P_2=C^+[v,b],\qquad
		u=a_1,\quad q=a_{j-1},\quad v=a_{j+2-t},\quad b=a_\ell .
		\]
		Write $X,U,Q,V,W$ for the off-cycle neighbourhoods of $x,u,q,v,b$, respectively. If a vertex belongs to $U\cap W$, then replacing $c$ by it yields a longest cycle avoiding $c$, which is impossible. Thus $U\cap W=\varnothing$. We prove that in either orientation,
		\begin{equation}\label{eq:both-arcs}
			X,U,V\text{ are pairwise disjoint},\qquad d_C(u)+d_C(v)\le\ell+2.
		\end{equation}
		For $t=2$, this follows from~\cite[Claims~2.2 and~2.3]{KLZ} and Claim~\ref{c:lem16} because $u,v$ are successors. For $t=1$, we adapt the exchanges in~\cite[Section~3]{KLZ} using $cxza_j$. We already know $X\cap U=\varnothing$. If $w\in U\cap V$, then
		$c x z C^-[a_j,u] w C^+[v,c]$ has $\ell+1$ labels. If $u,v$ cross at $j$, then
		$c x z a_j y_{j+1} C^+[u,y_j] C^+[v,c]$ also has $\ell+1$ labels. If $u,v$ cross at $i\ne j$, we obtain one of the following cycles:
		\[
		\begin{aligned}
			&c\,x\,z\,C^-[a_j,y_{i+1}]\,C^+[u,y_i]\,C^+[v,c] &&(2\le i<j),\\
			&c\,x\,z\,C^-[a_j,u]\,C^-[y_i,v]\,C^+[y_{i+1},c] &&(j+2\le i\le\ell).
		\end{aligned}
		\]
		In either case the cycle has $\ell$ labels, with $a_i$ replaced by $x$, and contains both $y_i,y_{i+1}$. Thus $a_i$ has at least two neighbours on the new cycle, contrary to $t=1$. It follows from~\cite[Lemma~2.5]{KLZ} that $d_C(u)+d_C(v)\le\ell+2$. Finally, if $w\in X\cap V$, then replacing $a_j y_{j+1}v$ in $C$ by $a_j z x w v$ when $w\ne z$ yields a longer cycle, and replacing it by $a_j z v$ when $w=z$ makes $x$ have two neighbours on a longest cycle. This proves~\eqref{eq:both-arcs}, including its reverse version.
		
		By~\eqref{eq:both-arcs}, each of $X\cup U\cup V$ and $X\cup W\cup Q$ contains at least $3R-t-\ell-2$ vertices outside $C$. Thus at most $D=|B|-\ell-(3R-t-\ell-2)=n-3r+t$ off-cycle vertices lie outside either union. As $U\cap W=\varnothing$ and $X$ avoids $U\cup W$, it follows that $|U\setminus Q|,|W\setminus V|\le D$. Let $y\ne x$ be an omitted label. Since $c\in N(y)$, the same insertion next to $c$ shows that $\overline N(y)$ avoids $U\cup W$. Together with $d_C(y)\le t$, this implies
		\[
		\begin{split}
			|X\cap\overline N(y)|
			&\ge2(R-t)-(|B|-\ell-|U|-|W|)\\
			&=|U|+|W|-g-D+2-t.
		\end{split}
		\]
		If $t=1$, then $|U|,|W|\ge g$; if $t=2$ and neither $u$ nor $b$ is full, then $|U|,|W|\ge g+1$. In both cases the last bound is at least $g-s>0$ since $D\le s+t$. If $t=2$ and $u$ is full, then~\eqref{eq:both-arcs} yields $d_C(v)=2$. Since $v$ sees $c$ as well as its two consecutive vertices on $C$, it follows that $v=b$ and $|W|=R-2$. The bound above is $R-2-D\ge R-4-s>0$. If $b$ is full, reverse the orientation of $C$. Consequently, every omitted label other than $x$ has an off-cycle neighbour in common with $x$.
		
		We now prove that each $P_i$ has a path starting at any prescribed label and containing all its labels, and a path starting at any prescribed internal vertex and containing all but at most one of its labels. It suffices to consider $P_1$ with at least two labels, since the other case follows by symmetry. If $U\cap Q\ne\varnothing$, a vertex of $U\cap Q$ closes $P_1$ to a cycle. Following this cycle from the prescribed node until we have used its labels gives the required path. Otherwise, suppose that $u$ misses an internal vertex of $P_1$. Then
		\[
		g+1\le|U|=|U\setminus Q|\le D\le s+t\le g+1,
		\]
		and equality holds throughout. Thus $t=2$, $g=s+1$, $\ell\ge7$, $d_C(u)=\ell-1$ and, by~\eqref{eq:both-arcs}, $d_C(v)\le3$. If $j<\ell$, then $u$ sees $y_\ell$ (it misses only one vertex of $C$, which is internal to $P_1$), and $v$ sees $c$. Hence $u,v$ cross at $\ell$, contrary to Claim~\ref{c:lem16} as neither label is full. Therefore $j=\ell$ and $u$ sees $H=y_\ell$. If $w\in Q\cap V$, then $x H P_1 w v$ would be a path with $\ell+1$ labels. As $Q$ also avoids $X$ by~\cite[Claim~2.2]{KLZ} in the reverse orientation and avoids $U$ by assumption, we have $|Q|\le D=g+1$. Thus each end of $P_1$ misses at most one vertex of $C$, and in particular at most one of its internal vertices. Moreover, $P_1$ has at least six labels.
		
		Write $P_1=L_1z_1\cdots z_{a-1}L_a$, and let $P_1^+$ and $P_1^-$ denote its forward and reverse subpaths. If $L_1$ sees every internal vertex, the required paths starting at $L_i$ and $z_i$ are, respectively,
		\[
		P_1^-[L_i,L_1]\,z_i\,P_1^+[L_{i+1},L_a],
		\qquad
		P_1^-[z_i,L_1]\,z_{i+1}\,P_1^+[L_{i+2},L_a],
		\]
		where we stop at $L_1$ if the next label does not exist. Otherwise, as proved above, each end misses at most one internal vertex and $a\ge6$. For a label $L_i$, the first path works in one orientation unless $z_i\notin L_1$ and $z_{i-1}\notin L_a$. By reversing the path if necessary, we may assume $i\le a-2$. Then $z_{a-1}\in L_1$ and $z_i\in L_a$, and the required path is
		$P_1^-[L_i,L_1] z_{a-1} P_1^-[L_{a-1},L_{i+1}] z_i L_a$.
		For a vertex $z_i$, orient the path so that $a-i\ge3$. Then $L_1$ sees at least one of $z_{i+1},z_{a-1}$. In the former case the second path above suffices; in the latter case we use $P_1^-[z_i,L_1]z_{a-1}P_1^-[L_{a-1},L_{i+1}]$. This proves the assertion. In this argument, the paths use only nodes of $P_i$ except for the extra vertex in $U\cap Q$ or $V\cap W$ when used to close $P_i$ to a cycle. Such extra vertices avoid all omitted labels.
		
		We can now establish the separation property. Suppose some omitted label meets a label of either $P_i$ at an off-cycle vertex $e$. Traverse $P_i$ from the contact label using all its labels, reverse this path and continue to $e$. If $t=1$ and $e=z$, we may continue through $H$ and the other path along $C$. Closing through $c$ yields a longest cycle avoiding $x$ but containing both $c$ and $z$, a contradiction to $t=1$. In other cases with $e\in X$, continue through $e x H$ for $t=2$ and through $e x z H$ for $t=1$. If $e\notin X$ belongs to an omitted label $y$, choose $w\in X\cap\overline N(y)$ and continue through $e y w x H$ for $t=2$ and through $e y w x z H$ for $t=1$. For $t=1$ and $z\in y$, use $e y z H$ instead. These paths are valid because off-cycle neighbours of omitted labels avoid $U\cup W$ and hence avoid any extra vertex used to close $P_i$ in the argument above. By then traversing the other path along $C$ and closing through $c$, we obtain a cycle with more than $\ell$ labels, a contradiction.
		
		The only other possible contact away from $H$ is at a vertex $e\in\{y_2,\ldots,y_\ell\}\setminus\{H\}$ for $t=2$. In this case $e$ belongs to an omitted label $y\ne x$. Start at $e$ and traverse its path using all but at most one label. Reverse this path, continue through $e y w x H$ with $w\in X\cap\overline N(y)$, follow the other path along $C$ and close through $c$. This yields at least $\ell-1+2$ labels, again a contradiction. Therefore deleting $H$ in the original incidence graph separates the omitted labels from the remaining cycle labels. Each of these sets is nonempty and each label has a nonprivate neighbour because the original family is connected and $m>1$. Hence the nonprivate incidence graph has a cut vertex. In particular, by the hypotheses of the claim, $n\le3r$, with $m>k$ if $n=3r$.
		
		We rule out $t=1$. The omitted edges are disjoint from the edges with labels $a_i\ne H$, by the separation property and $t=1$. As the union of any two distinct $r$-sets has size at least $r+1$, the union of the $\ell-1$ edges with labels $a_i\ne H$ has size at most $n-r-\ind_{m-\ell\ge2}\le2r-1$. Here if $m-\ell=1$, then $m=k$, $\ell=k-1$ and $n<3r$. If $\ell\ge4$, the observation about paths starting at a fixed vertex now supplies a Berge path from $y_j$ through all $\ell-1$ edges (their union induces a connected family). Reverse this path, remove its first vertex, and append $H,z,x$ to the end $y_j$. The vertex $z$ is not in any of the $\ell-1$ edges by the separation property, and this yields $\ell+1$ labels. If $\ell=3$, then $m\ge k\ge8$ guarantees another omitted label $y$. Since $s=0$, the bound on $|X\cap\overline N(y)|$ above yields $|X\cap y|\ge g\ge2$. For $w\in (X\cap y)\setminus\{z\}$, the path $a_1 y_2 a_2 z x w y$ has four labels. Both cases contradict the maximality of $C$.
		
		Thus $t=2$. If another label $y$ is omitted, then simplicity implies $|(x\cup y)\setminus\{H\}|\ge r$. By the separation property, the union of the cycle edges has size at most $n-r\le2r$. These edges form a connected family, since the cycle without $c$ is a path with label ends. Therefore a path from $H$ uses at least $\ell-1$ of them. Reverse the path, drop its first vertex and continue from $H$ through $x,w,y$, where $w\in X\cap y$. This path has at least $\ell+1$ labels, a contradiction. Hence $m=\ell+1=k$ and $H$ is the only nonprivate vertex of $x$. If $n\le3r-2$, then the other edges have union of size $n-(r-1)\le2r-1$ and a path from $H$ through all these edges extends through $x$. This is again a contradiction. Since $m=k$ excludes $n=3r$ in the hypotheses of the claim, only $n=3r-1$ remains.
		
		All these arguments apply to any tight pair. In the cut-vertex case, no such pair can have $t=\ell$, since the equality case of~\eqref{eq:private-order} at $n=3r-1$ and $m=k$ has a $2$-connected nonprivate incidence graph. This completes the proof of the claim.
	\end{proof}
	
	Rearranging~\eqref{eq:private-order} in the case $t=\ell$ yields
	\[
	n=3r-2+(k-3)(r-k)+(m-k)(r-k+2)+(k-1-\ell)(m-1)+\Delta.
	\]
	Since $m\ge k$ and $\ell\le k-1$, this implies $n\ge3r-2+(k-3)(r-k)$ for $m=k$ and $n\ge3r+(k-2)(r-k)$ for $m\ge k+1$. In particular, at $n=3r$ the value $m>k$ is possible only if $r=k$ and $m=k+1$. Together with Claim~\ref{c:thm3} and the constructions above, this proves the bounds through $n=3r$. In the case $t=\ell$, each of $(n,m)=(3r-2,k),(3r-1,k),(3r,k+1)$ forces $r=k$ and $\ell=k-1$, with $\Delta=0,1,0$, respectively. These are the sunflower constructions in Theorem~\ref{thm:short}.
	
	For completeness, we determine the extremal families in the cut-vertex case $n=3r-1$, $m=k$. By Claim~\ref{c:thm3}, some edge $x$ meets the remaining edges only at a vertex $d$. Their union $U'$ has size $2r$. As these edges form a connected family, a path starting at $d$ uses at least $k-2$ of them. By prepending $x$ and retaining the subpath with label ends, we obtain
	$x d E_1 z_1\cdots z_{k-3}E_{k-2}$.
	Let $y$ be the remaining edge. We claim that $y\cap\{d,z_1,\ldots,z_{k-3}\}\ne\varnothing$. Otherwise, if $E_{k-2}$ meets $y$, we may extend the path to $y$, obtaining $k$ labels. Hence the two $r$-sets are disjoint in $U'$, so $E_{k-2}=U'\setminus y$ contains every internal vertex of the path. Exchanging $E_{k-3},E_{k-2}$ therefore preserves the path and makes its last label $E_{k-3}$. Since $E_{k-3}\ne U'\setminus y$, it meets $y$ and we can again append $y$. This proves the claim. Closing through $c$ now yields a tight pair (it has $k-1$ labels and $y$ sees at least two vertices on it, while Claim~\ref{c:thm3} ensures $t=2$ for the cut-vertex case). The omitted label $y$ thus has only one nonprivate vertex, say $e$.
	
	Deleting $x,y$ and their private vertices leaves $k-2$ distinct $r$-sets on $3r-1-2(r-1)=r+1$ vertices. If $d\ne e$, then connectivity implies that both $d$ and $e$ belong to this remaining family. By~\cite[Claim~1]{GLSZ}, a Berge path from $d$ to $e$ uses all its $k-2$ edges. Adding $x$ and $y$ at the two ends yields a Berge path of length $k$, a contradiction. Hence $d=e$, and at most one of the remaining $r$-sets omits $d$, since there is just one $r$-set on $r+1$ vertices that omits a given vertex. These yield precisely the other families stated in Theorem~\ref{thm:short}.
	
	\section{Short paths at larger orders}\label{sec:upper}
	
	\begin{lemma}\label{lem:normalization}
		Suppose a connected $\BP_k$-free $r$-graph has $m>M(n)$ edges. Among all such graphs, choose $\mathcal H$ with the fewest edges $m$ and, subject to this, the largest order $n$. Then the nonprivate incidence graph of $\mathcal H$ is $2$-connected, and its circumference $c$ satisfies $h+1\le c\le k-2$. Moreover,
		\[
		n\ge3r+1,\qquad m=M(n)+1\ge3h+\varepsilon+1,\qquad
		(2r-c+1)m\le(c+1)(n-1).
		\]
		Write $m=qh+\varepsilon+\ell$, where $1\le\ell\le h$. Then $q\ge3$, and
		\[
		\begin{aligned}
			n&=(q+1)r+\ell-2, &&\text{if }r>k,\quad\ell\in\{1,2\},\\
			n&=\min\{2m+k-3,(q+1)r+\min\{\ell,2\}-2\}, &&\text{if }r=k.
		\end{aligned}
		\]
	\end{lemma}
	\begin{proof}
		Since $n\le1+m(r-1)$ by connectivity, the choice of $\mathcal H$ is possible. By the result for $n\le3r$ and the definition of $\beta(n)$, we have $n>3r$ and $m>M(n)\ge\beta(n)\ge3h+\varepsilon$. If $c\le h$, Lemma~\ref{lem:glsz} gives $m\le h\lfloor(n-1)/r\rfloor+\ind_{r\mid n}\le\beta(n)$, a contradiction. If $c\ge k$, the cycle contains a path with $k$ labels and with label ends in the incidence graph. If $c=k-1$, then $m>c$. Take a shortest path from a label outside the cycle to the cycle, then follow the cycle through all $c$ of its labels. Again, there is a path with at least $k$ labels and with label ends. Endpoint completion yields a forbidden path in both cases. Thus $h+1\le c\le k-2$.
		
		Let $G$ be the nonprivate incidence graph of $\mathcal H$. We show that $G$ is $2$-connected. Suppose a node of $G$ is a cut node. Delete it and restore the private vertices of each remaining label. Each resulting component contains a label, since every vertex node of $G$ initially has degree at least two. If the cut node is a vertex $v$, let $i=0$, restore $v$ in each component, and consider Berge paths starting at $v$. If it is a label $e$, let $i=1$ and consider Berge paths starting at any vertex of $e$ in the component. In either case let $u_0\ge u_1\ge\cdots\ge u_b$ be the maximum lengths of these paths in the respective components.
		
		Joining paths of lengths $u_0,u_1$ at $v$ if $i=0$, or through $e$ if $i=1$, gives $2u_1+i\le u_0+u_1+i\le k-1=2h+\varepsilon$. In particular, $u_1+i\le h$ unless $i=\varepsilon=1$ and $u_0=u_1=h$. In this last case, the rooted path bound shows that each component has circumference at most $h$. By Lemma~\ref{lem:glsz} applied to $\mathcal H-e$ on the original $n$ vertices, $m-1\le h\lfloor(n-1)/r\rfloor+\ind_{r\mid n}=\beta(n)-1$, a contradiction.
		
		Retain the first component. For $i=1$, choose $v$ in its intersection with $e$. Let $u=u_1$, and for $1\le j\le b$ let $t_j$ be the number of labels in component $j$. We deleted $t+i$ labels, where $t=\sum_{j=1}^b t_j$. Since $u_j\le u$ and $u\le h\le r-2$, the rooted path bound and the subadditivity of $\Phi_u$ show that the number of vertices deleted is at least
		\[
		\sum_{j=1}^b\bigl(\Phi_u(t_j)+i\bigr)\ge\Phi_u(t)+i.
		\]
		Here, for $i=1$, the root in each deleted component is also deleted; for $u=1$ the subadditivity follows from $\Phi_1(t)=t(r-1)$.
		
		Replace the $t$ deleted labels by blocks at $v$ of size $u$, except for a possible last block of smaller size. Each block of size at least two is on $r+1$ vertices; a block of size one consists of a single edge. The number of new vertices is $\Phi_u(t)$: a block of size at least two needs $r$ vertices other than $v$, and a block of size one needs $r-1$. When $i=1$, add one more edge through $v$ to one block. This is possible on the same vertex set if the block has at least two edges, since $u+1\le h<r$. For a singleton block, one further vertex is enough. The resulting family is simple and connected, has $m$ edges, and uses at most $n$ vertices.
		
		A path consisting of new edges uses at most two new blocks, each with at most $u+i$ edges, and has length at most $2(u+i)\le2h<k$. A path using both old and new edges meets the two parts at $v$ and uses only one new block. Its segment in that block has length at most $u+i$. There is a path of length $u+i$ from $v$ through the deleted part of the original family: use a longest rooted path in the second component, preceded by $e$ when $i=1$. This path meets the retained part only at $v$. It can therefore replace the segment in the new block. Consequently, the new family is $\BP_k$-free.
		
		Delete any of the new blocks of size $s$ with its $\delta=r-\ind_{s=1}$ vertices other than $v$, and let $N$ be the remaining order. We have $N+\delta\le n$, and minimality of $m$ implies
		\[
		M(N)\ge m-s\ge 3h+\varepsilon+1-h=k.
		\]
		Suppose $N\ge3r$. By the definition of $\beta$, $\beta(N+r)-\beta(N)=h\ge s$. If $s=1$ then $\delta=r-1$, and among any $r-1$ consecutive integers there is an integer congruent to $0$ or $1$ modulo $r$, at which $\beta$ increases. Hence $\beta(N+\delta)\ge\beta(N)+s$ in both cases. If $r=k$, we also have $\delta\ge 2s$, so $\lfloor(N+\delta-k+2)/2\rfloor\ge\lfloor(N-k+2)/2\rfloor+s$. Since $M$ is nondecreasing, the two bounds give $M(n)\ge M(N+\delta)\ge M(N)+s\ge m$, a contradiction.
		
		Suppose $N<3r$. The result for small orders gives $k\ge M(N)\ge m-s\ge k+h-s\ge k$, so $s=h$. If $r=k$, then $N\in\{3r-2,3r-1\}$, where $\lfloor(N-k+2)/2\rfloor=k=M(N)$. As $N+\delta\ge3r$ and $\delta\ge2s$, we again have $M(n)\ge M(N)+s\ge m$. If $r>k$, then $N=3r-1$ and the family remaining after the deletion attains $M(N)$. By the characterization for this order, it contains $k-2$ edges on an $(r+1)$-set. A shortest path from $v$ to this set meets it only at its last vertex and uses none of these $k-2$ edges. By the rooted path bound it extends through all of them. The deleted block of size $h$ also contains a path from $v$ through all its edges. Joining these paths yields a path of length at least $k-2+h\ge k$, a contradiction. Thus $G$ has no cut node. Since $c\ge h+1$, it has at least three nodes, and it is $2$-connected.
		
		Let $b_0$ be the number of vertex nodes of $G$. Since each label has at most $b_0$ neighbours in $G$, the private vertices number at least $(r-b_0)m$. By~\eqref{eq:short}, $k-2+(r-k+2)m>n\ge b_0+(r-b_0)m$, so $b_0>k-2$. As $m,b_0\ge c+1$ and $r\ge c+2$, Lemma~\ref{lem:kl} applies with $s=c+1$ and $R=r$. The number of private vertices of a label $E$ is $r-d_G(E)$. Hence
		\[
		(2r-c+1)m
		\le(c+1)\left(b_0-1+\sum_{E\in\mathcal H}(r-d_G(E))\right)
		=(c+1)(n-1).
		\]
		
		Deleting one label and its private vertices preserves connectivity, since $G$ is $2$-connected. By minimality of $m$ and monotonicity of $M$, we have $m-1\le M(n)<m$, so $m=M(n)+1$. Write $m=qh+\varepsilon+\ell$, where $1\le\ell\le h$. Since $m\ge3h+\varepsilon+1$, we have $q\ge3$. From the definition of $\beta$,
		\[
		\beta(n)<qh+\varepsilon+\ell
		\quad\Longleftrightarrow\quad
		n\le(q+1)r+\min\{\ell,2\}-2.
		\]
		Indeed, on increasing $n$ from $(q+1)r-1$ to $(q+1)r+1$, the values of $\beta$ are $qh+\varepsilon$, $qh+\varepsilon+1$ and $(q+1)h+\varepsilon$, respectively. If $r>k$, then $m=\beta(n)+1$, so $\ell\in\{1,2\}$. If $r=k$, we also require $\lfloor(n-k+2)/2\rfloor<m$, that is, $n\le 2m+k-3$. Since $m\ge3q+1$, we have $(q+1)r\le1+m(r-1)$. Padding up to the largest order satisfying these inequalities preserves the counterexample. Maximality of $n$ gives the stated formulas.
	\end{proof}
	
	Let $\mathcal H$ be the counterexample in Lemma~\ref{lem:normalization}. Fix a longest Berge cycle $C$ with $c$ labels and defining vertex set $U$. We have
	\[
	p=k-1-c,\qquad 1\le p\le h+\varepsilon-1,\qquad
	d=r-c\ge p+1,\qquad b=\lfloor c/2\rfloor.
	\]
	Delete the nodes of $C$ from the incidence graph and let $Q_1,\ldots,Q_J$ be the components containing labels. Let $W$ be the set of the remaining isolated vertices. Denote the numbers of labels and vertex nodes of $Q_i$ by $t_i$ and $v_i$, respectively. Thus $T=m-c=\sum_i t_i$, $V=\sum_i v_i$ and $N=n-c=V+|W|$.
	
	For each label $E$ outside $C$, call the vertices of $A_E=E\cap U$ its \emph{ports}. The \emph{outside trace} of $Q_i$ is the labelled family of the sets $E\setminus U$ for $E\in Q_i$. Let $A_i=\bigcup_{E\in Q_i}A_E$, $a_i=|A_i|$ and $\alpha_i=\max_{E\in Q_i}|A_E|$. We omit the index $i$ when considering a single component $Q$.
	
	An \emph{attachment} of $Q_i$ is a node of $C$ adjacent to $Q_i$. An \emph{arm} starts at an attachment, has all its other nodes in $Q_i$, and ends at a label. Its depth is its number of labels outside $C$. Let $\lambda_i$ denote the minimum, over all attachments of $Q_i$, of the maximum depth of an arm starting at that attachment. A $C$-ear is a path joining distinct nodes of $C$ with all internal nodes outside $C$. Its length (in incidences) is at most that of either of the arcs between its ends on $C$, because replacing either arc by the ear cannot give a longer cycle.
	
	We will use the following consequence of $2$-connectivity several times. Contract $C$ in the nonprivate incidence graph and retain the contracted node and the nodes from $Q_i$. If this graph has at least three nodes, then it is $2$-connected. Indeed, deleting the contracted node leaves $Q_i$ with its private leaves removed, which is connected. If any other node is deleted, each surviving node of $Q_i$ has a path to $C$ in the original graph avoiding that node. Such a path stays in $Q_i$ until its first visit to $C$, so the contracted graph remains connected.
	
	\begin{claim}\label{comp:arms}
		Every arm has depth at most $p$. The circumference of the outside trace of $Q_i$ is at most $\lambda_i$. If $E,F$ are distinct labels of $Q$, no port of $E$ is consecutive to a port of $F$ on $U$, and $|A_E|+|A_F|\le c$. Moreover, a cycle label next to a port of $Q$ on $C$ has no neighbour in $Q$. If $t\ge2$, then $|A|\le c-2$.
	\end{claim}
	\begin{proof}
		Reverse an arm of depth $s$ and follow $C$ from its attachment through all $c$ labels, ending at a label. By endpoint completion, $s+c\le k-1$, so $s\le p$. If the outside trace contains a cycle with $j$ labels, take a shortest path from any attachment to this cycle and continue around it through all $j$ labels. Thus from each attachment there is an arm of depth at least $j$, so $j\le\lambda_i$.
		
		Suppose $E,F$ have consecutive ports $x,y$ on $U$. Take a path from $E$ to $F$ through $Q$, and extend it at its ends to $x,y$. The resulting $C$-ear contains at least two labels and replaces a single cycle label, a contradiction. In a fixed orientation of $C$, let $A_E^+$ be the set of successors of $A_E$ on $U$. We obtain $A_E^+\cap A_F=\varnothing$, so $|A_E|+|A_F|\le c$. If a cycle label next to a port of $Q$ has a neighbour in $Q$, a path through $Q$ from the port to that label has length at least three and replaces one incidence of $C$, again a contradiction.
		
		Lastly, suppose $|A|\ge c-1$. Then the ports form a path or a cycle on $U$, every cycle label is next to a port, and no cycle label has a neighbour in $Q$. Since consecutive ports cannot lie in distinct labels, all ports lie in the same label of $Q$ and no other label of $Q$ has a port. By $2$-connectivity, deleting this label cannot separate another label of $Q$ from $C$. Hence $t=1$.
	\end{proof}
	
	\begin{claim}\label{comp:shrink}
		Suppose a labelled family has minimum support size at least $R\ge j+2$, circumference at most $j\ge2$, and multiplicity at most $M\ge1$ among the supports of size $R$. All supports can be reduced to size $R$ while preserving the last two bounds.
	\end{claim}
	\begin{proof}
		Let $D$ be a support of size greater than $R$. If every $(|D|-1)$-subset of $D$ is present, choose distinct vertices $x_1,\ldots,x_{j+1}$ of $D$. With indices modulo $j+1$, the distinct supports $D\setminus\{x_{i+2}\}$ contain the pairs $\{x_i,x_{i+1}\}$, forming a Berge cycle of length $j+1$. Thus some $D\setminus\{x\}$ is absent. Replace $D$ by this set. Deleting an incidence cannot create a cycle, and the new support occurs only once. Repeat until all sizes are $R$.
	\end{proof}
	
	\begin{claim}\label{comp:ear}
		If $s\ge2$ labels outside $C$ have pairwise intersections of size at least $s+1$ outside $U$, then there is a $C$-ear containing all $s$ labels. In particular, $c\ge2s$.
	\end{claim}
	\begin{proof}
		By Menger's theorem in the nonprivate incidence graph, there are two vertex-disjoint paths from the prescribed labels to $C$. Choose them with the least total length. Denote their initial labels by $E_1,E_2$. No other prescribed label is on either path, and neither path meets $C$ before its last node. On either path, a vertex outside $U$ other than its first vertex node cannot be common to two prescribed labels. Otherwise one of these labels is not the initial label of the other path, so using it as the initial label shortens the path without meeting the other path.
		
		Order the prescribed labels with $E_1$ first and $E_2$ last. Join consecutive labels at distinct common vertices outside $U$ and off both paths. At each step, at most two vertices are forbidden by the two paths and at most $s-2$ are used in earlier steps. Since $s+1-2-(s-2)=1$, such a choice exists. The two paths and the incidences just chosen form a $C$-ear containing all $s$ labels, of length at least $2s$. Each of the two arcs between its ends on $C$ has length at least $2s$. Thus $2c\ge4s$.
	\end{proof}
	
	\begin{claim}\label{comp:smallcost}
		If $t=1$, then $v=r-|A|\ge d$. If $2\le t\le p$, then $v\ge r-\lfloor c/t\rfloor+1$. Moreover, if $2t>c$, then $v\ge r+1$.
	\end{claim}
	\begin{proof}
		The first assertion follows by counting the outside vertices of the only label. Suppose $2\le t\le p$ and $v\le r$. By Claim~\ref{comp:arms}, for any distinct labels $E,F$ of $Q$,
		\[
		|(E\cap F)\setminus U|
		\ge2r-|A_E|-|A_F|-v\ge2r-c-v\ge d\ge t+1.
		\]
		Claim~\ref{comp:ear} now gives $c\ge2t$, proving the last assertion.
		
		Let $a'=\lfloor c/t\rfloor$ and suppose $v\le r-a'$. Then every label has at least $a'$ ports. For distinct ports on different labels, order the $t$ labels with these two labels at the ends. Since each pair of labels has at least $t+1$ common outside vertices, we can join each consecutive pair at a distinct outside vertex. The resulting ear between the two ports has length $2t$, so their distance on $U$ is at least $t$.
		
		Call a port shared if it lies in at least two labels, and let $y$ be the number of shared ports. The clockwise gap from a shared port to the next port has length at least $t$, so $y\le a'$. If $y<a'$, each label has at least $a'-y$ ports belonging only to itself. Hence there are at least $y+t(a'-y)$ ports. In addition to the $y$ gaps following the shared ports, for each label choose the last port of a maximal consecutive run of its own ports in the circular list of ports. The gap following this port has length at least $t$. These $y+t$ gaps are distinct. Counting one step for each port and a further $t-1$ steps for each such gap gives
		\[
		c\ge y+t(a'-y)+(t-1)(y+t)=ta'+t(t-1)\ge ta'+t,
		\]
		contrary to $c<t(a'+1)$. Thus $y=a'$. If there were another port, the gap containing it between two shared ports would have length at least $2t$, while each other gap between shared ports has length at least $t$. This gives $c\ge(a'+1)t$, a contradiction. Therefore the $t$ labels have exactly the same $a'$ ports. Since each has size $r$ and $a'+v\le r$, all of them coincide, contrary to simplicity.
	\end{proof}
	
	\begin{claim}\label{comp:ports}
		If $\alpha\ge2$, then the outside trace of $Q$ has circumference at most $c-\alpha$.
	\end{claim}
	\begin{proof}
		Choose a label $E$ with $\alpha$ ports, and suppose the outside trace contains a cycle with $s$ labels. In the graph obtained by contracting $C$, Menger's theorem gives vertex-disjoint paths from $E$ and the contracted node to distinct nodes of this cycle (the first path may have length zero). The longer of the two arcs between their ends on the cycle has length at least $s$. The path from the contracted node has length at least one. Thus, on lifting the contracted node, these paths and the longer arc form a path of length at least $s+1$ from $E$ to its first contact $y$ with $C$. For every port of $E$ other than $y$, adjoining its incidence with $E$ forms a $C$-ear of length at least $s+2$.
		
		Measure the gaps between consecutive ports of $E$ in steps on $U$. If $y$ lies strictly inside a gap, the two subarcs from $y$ to the ends of this gap each have length at least $s+2$ in incidences. Hence the gap has length at least $s+2$ in steps on $U$, and $c-\alpha\ge s+1$. If $y$ is a port, each of its two adjacent gaps has length at least $\lceil(s+2)/2\rceil$ in steps on $U$. Therefore $c-\alpha\ge2(\lceil(s+2)/2\rceil-1)\ge s$. In either case, the claim follows.
	\end{proof}
	
	\begin{claim}\label{comp:union}
		In a fixed orientation of $C$, select the cycle label immediately preceding each port of $Q_i$. The outside supports of the selected labels are pairwise disjoint and avoid $Q_i$. Each other component meets at most one selected label. Consequently, $|W|\ge d(a_i-J+1)_+$. If a selected label meets $Q_j$, then $\lambda_i+\lambda_j\le p$, and no port of $Q_j$ immediately precedes a port of $Q_i$ on $U$. In particular, $a_i+a_j\le c$.
	\end{claim}
	\begin{proof}
		By Claim~\ref{comp:arms}, the selected labels avoid $Q_i$. Let $f,g$ be two selected labels preceding ports $x,y$, respectively. Delete the incidences $fx,gy$ on $C$ and join $x,y$ through $Q_i$. The resulting path joins $f$ and $g$, contains all of $C$ and uses at least one additional label. If $f,g$ share an outside vertex, or meet a common component $Q_j$, $j\ne i$, a path outside $C$ and $Q_i$ joins $f$ to $g$ and closes a cycle longer than $C$. Thus the outside supports of the selected labels are pairwise disjoint, and at least $a_i-J+1$ of these supports are contained in $W$. Each has size at least $d$.
		
		Suppose the label $f$ preceding $x\in A_i$ meets $Q_j$. Extend the longer arc between $x$ and $f$ at both ends by arms into $Q_i$ and $Q_j$. It contains all $c$ labels of $C$ and at least $\lambda_i+\lambda_j$ outside labels, with label ends. By endpoint completion, $c+\lambda_i+\lambda_j\le k-1$, so $\lambda_i+\lambda_j\le p$.
		
		Suppose $w\in A_j$ immediately precedes $x'\in A_i$, with intervening label $g$. By Claim~\ref{comp:arms}, neither defining vertex of $f$ belongs to $A_j$. In particular, $x'\ne x$, and the cyclic order is $f,x,\ldots,w,g,x',\ldots,f$. Delete the incidence $fx$ and the two incidences of $w,g,x'$. Join $x,x'$ by an ear through $Q_i$, and join $f,w$ by an ear through $Q_j$. The two ears have lengths at least two and three, respectively, and use disjoint components. The resulting cycle has length at least $2c-3+2+3>2c$, a contradiction. Thus the set of predecessors of $A_i$ on $U$ is disjoint from $A_j$, and $a_i+a_j\le c$.
	\end{proof}
	
	\begin{claim}\label{comp:drop}
		If $|W|<2d$, every arm has depth at most $p-1$, and there is a connected graph $\Gamma$ on the component indices such that
		\begin{equation}\label{per:contact}
			J\ge2\quad\text{and}\quad\lambda_i+\lambda_j\le p
			\quad\text{for every }ij\in E(\Gamma).
		\end{equation}
		For any $W$, if all arms into $Q$ have depth at most $j$, where $2\le j\le p$, then
		\begin{equation}\label{eq:restoreport}
			v\ge
			\begin{cases}
				\Phi_j^{(r-a+1)}(t),& a>0,\\
				1+\Phi_j^{(r)}(t),& a=0.
			\end{cases}
		\end{equation}
	\end{claim}
	\begin{proof}
		Suppose first that $|W|<2d$. Write $C=u_1f_1\cdots u_cf_cu_1$ with cyclic indices. Consider the graph on all attachments to the components, in which two attachments are adjacent if there is a path between them through all $c$ cycle labels, using only $C$ and vertices of $W$. Such a path may use incidences between cycle labels and $W$. By $2$-connectivity there are at least two attachments. Two successive cycle labels that are attachments are adjacent in this graph, as are a port and either of its incident cycle labels that is an attachment. In each case the longer arc of $C$ is a witnessing path.
		
		We show that the graph on attachments is connected. Suppose otherwise. In each connected component there is an attachment $u_i$ or $f_i$ such that $f_{i-1}$ is not an attachment: if every such preceding label were an attachment, the longer arcs just described would place it in the same component, and by repetition all cycle labels and then all ports would belong to that component. Choose such attachments in two distinct connected components, with indices $i,j$. The indices must be distinct because $u_i$ and $f_i$, whenever both are attachments, are adjacent. All outside vertices of $f_{i-1}$ and $f_{j-1}$ belong to $W$. Since each label has at least $d$ outside vertices, $|f_{i-1}\cap f_{j-1}\cap W|\ge2d-|W|>0$. Delete the incidences $f_{i-1}u_i,f_{j-1}u_j$ and join $f_{i-1},f_{j-1}$ at a common vertex of $W$. This is a path through all $c$ labels with ends $u_i,u_j$. If the chosen attachment is $f_i$ or $f_j$, delete the respective end vertex $u_i$ or $u_j$. The resulting path witnesses adjacency of the chosen attachments, a contradiction.
		
		If adjacent attachments $x,y$ both meet $Q_i$, then a return path from $x$ to $y$ through $Q_i$ containing a label outside $C$ would close their witnessing path to a longer cycle. Thus $x,y$ must be cycle labels and must have the same unique neighbour in $Q_i$. In fact, if they have distinct neighbours, a path between these neighbours in $Q_i$ uses a label of $Q_i$ and gives such a return path. If $J=1$, connectivity of the graph on attachments would force all attachments to have a common unique neighbour, whose removal separates the labels of $Q_1$ from $C$, contrary to $2$-connectivity. Hence $J\ge2$.
		
		Suppose an attachment $x$ starts an arm of depth $p$ into $Q_i$. No adjacent attachment $y$ can meet a different component $Q_j$, since extending the witnessing path at $x$ by that arm and at $y$ by an arm with at least one label in $Q_j$ would produce a path on at least $p+c+1=k$ labels. Consequently, each such $y$ meets only $Q_i$, and $x,y$ share their unique neighbour in $Q_i$. The same arm therefore starts at $y$. Repeating the argument along the connected graph on attachments shows that every attachment meets only $Q_i$, contrary to $J\ge2$. This proves the depth bound.
		
		Join distinct indices $i,j$ in $\Gamma$ whenever adjacent attachments meet $Q_i$ and $Q_j$, respectively. For adjacent attachments, their two nonempty sets of component indices are joined across in all possible ways for distinct indices, so the union of these sets is connected in $\Gamma$. Since the graph on attachments is connected, so is $\Gamma$. Extend the witnessing path for any $ij\in E(\Gamma)$ at both ends by arms in $Q_i,Q_j$ of depths at least $\lambda_i,\lambda_j$. By endpoint completion, $c+\lambda_i+\lambda_j\le k-1$, proving~\eqref{per:contact}.
		
		We prove~\eqref{eq:restoreport}. Suppose $a>0$ and restore one port to each label that originally contained it. The resulting family on $v+1$ vertices has circumference at most $j$: a shortest path from the restored port to any cycle, followed by all labels of that cycle, is an arm. Every support has size at least $r-a+1\ge d+1\ge j+2$. The supports attaining the minimum size $r-a+1$ are distinct, since the corresponding original edges lost the same $a-1$ ports. Apply Claim~\ref{comp:shrink} with multiplicity one and then Lemma~\ref{lem:glsz}. If $a=0$, the outside trace is already simple and $r$-uniform, and its circumference is at most $j$ by Claim~\ref{comp:arms}. Lemma~\ref{lem:glsz} gives the second bound.
	\end{proof}
	
	Suppose $|W|<2d$ and choose positive integers $z_i$ with $t_i\le\lambda_i z_i$. Let $Z=\sum_i z_i$. Since each index has a neighbour in $\Gamma$, we have $\lambda_i\le p-1$. For any $ij\in E(\Gamma)$, (\ref{per:contact}) implies
	\[
	T\le\sum_{\nu=1}^{J}\lambda_\nu z_\nu
	\le\lambda_i+\lambda_j+(p-1)(Z-2)
	\le1+(p-1)(Z-1).
	\]
	
	We will also use the following bound. Let $1\le\theta_i\le j$ be integer upper bounds on the circumferences of the outside traces, where $j\ge2$. Let $z_i=\lceil t_i/\theta_i\rceil$, $Z=\sum_i z_i$, and suppose $r-a_i\ge\theta_i+2$ whenever $\theta_i\ge2$. We claim that
	\begin{equation}\label{eq:sharedcost}
		V\ge J+\sum_i(r-a_i)z_i-\left\lfloor\frac{jZ-T}{j-1}\right\rfloor .
	\end{equation}
	For $\theta_i\ge2$, all outside supports of size $r-a_i$ are distinct because they lost the same set of ports. By Claim~\ref{comp:shrink} and Lemma~\ref{lem:glsz},
	\[
	1+(r-a_i)z_i-v_i
	\le\ind_{t_i\equiv1\pmod{\theta_i}}
	\le\frac{jz_i-t_i}{j-1}.
	\]
	The last inequality holds since $t_i\le jz_i$, and $t_i\equiv1\pmod{\theta_i}$ implies $t_i=(z_i-1)\theta_i+1\le(z_i-1)j+1$. For $\theta_i=1$, the incidence graph of the outside trace is a tree, so $v_i+t_i-1\ge(r-a_i)t_i$. In this case $z_i=t_i=(jz_i-t_i)/(j-1)$, and the same bound on $1+(r-a_i)z_i-v_i$ follows. Summing these bounds and using integrality yields~\eqref{eq:sharedcost}.
	
	\begin{claim}
		Suppose every arm into $Q$ has depth at most $u$, where $3\le u\le p$. If $t\ge u+1$, then
		\begin{equation}\label{eq:armrate}
			(u+1)v\ge (2r-c+3-u)t.
		\end{equation}
	\end{claim}
	\begin{proof}
		We construct a $2$-connected bipartite graph with the $t$ labels of $Q$ as one part and with no cycle on more than $u$ labels. Delete from $Q$ the $L$ vertex nodes of degree one, leaving a connected graph $B$. Mark each label with a port or with a deleted vertex on a cycle label. Also mark each remaining vertex on a cycle label. Since the nonprivate incidence graph is $2$-connected, after deletion of any node of $B$, each remaining component has a path to $C$ avoiding that node. Before its first visit to $C$ this path passes through a surviving mark, either directly or through a deleted vertex. Hence each remaining component has a mark, and $B$ has at least two distinct marks.
		
		If $B$ is $2$-connected and there is no port, use $B$ itself. Otherwise add a vertex $o$ adjacent to every marked label. If $B$ has several blocks, choose a mark different from the cut node in each leaf block, where a leaf block is a block containing exactly one cut node of $B$. Such a mark exists since deleting the cut node leaves the rest of that block in a component of $B$ containing a mark. Prefer a label whenever possible. If $B$ is $2$-connected, choose two distinct marks, again preferring labels. In this case, at least one chosen mark is a label since some port exists. Identify each chosen vertex node with $o$, keeping only one copy of any repeated incidence.
		
		The new graph is $2$-connected. To see this, initially join $o$ to the chosen vertex nodes as well as the marked labels. After deleting a cut node of $B$, each remaining component of $B$ contains a chosen mark from a leaf block. After deleting any other node of $B$, the remaining graph $B$ is connected and at least one chosen mark remains. Thus the graph is connected after any such deletion. Identifying the chosen vertices with $o$ preserves connectivity after deletion of any node other than $o$. Deleting $o$ leaves $B$ with at most one noncut vertex removed in each leaf block, or with at most one vertex removed from a single $2$-connected block. In either case the remaining graph is connected.
		
		Every cycle that avoids $o$ (or every cycle of $B$ if $o$ is absent) lies in $Q$. A cycle through $o$, with $o$ removed, becomes a path in $Q$ with label ends. The initial incidence at $o$ is due to a port, a deleted vertex adjacent to a cycle label, or a chosen vertex identified with $o$. In the last two cases, the corresponding vertex does not lie on this path. Prepend the port or the cycle label followed by that vertex, respectively. We obtain an arm containing every label on the cycle. As the depths of all arms into $Q$ are at most $u$, every cycle of the new graph contains at most $u$ labels.
		
		Let $z$ be the maximum of one and the second largest port count. By Claim~\ref{comp:arms}, $2z+(\alpha-z)_+\le c$. Indeed, if the second largest count is positive this follows from the sum of the two largest counts; otherwise $z=1$ and $\alpha\le c-2$ suffices. Let $s=u+1$ and $R=r-z+1$. Since $z\le c-1$ and $d\ge p+1\ge u+1$, we have $R\ge d+1\ge s+1$. Denote the number of vertices in the new graph by $y$, the number of vertices identified with $o$ by $j$, and the degree deficiency of the label side by $D=\sum_E(R-d(E))_+$ (with $j=0$ if we use $B$ itself). For each label $E$, let $L_E$ count its neighbours among the deleted vertices. As these vertices had degree one in $Q$, $\sum_E L_E=L$.
		
		Before identification, each label with a port has gained a neighbour $o$. If $A_E\ne\varnothing$, its degree deficiency is at most $(|A_E|-z+L_E)_+\le L_E+(|A_E|-z)_+$. Otherwise its degree deficiency is at most $(1-z+L_E)_+\le L_E$. The same bounds hold if we use $B$ itself (where there is no port). Since at most one label has more than $z$ ports, the total deficiency before identification is at most $L+(\alpha-z)_+$.
		
		Now consider a chosen vertex in a leaf block. Since a label would have been chosen if possible, no noncut label in that block is marked. Each noncut label adjacent to the chosen vertex exchanges that vertex for $o$ without loss of degree, since it belongs to just this block and was not adjacent to $o$. Thus only the cut label, if there is one, can lose a neighbour, at most one for each chosen vertex. If $B$ consists of one block, a vertex is chosen only if there is exactly one marked label. Again, at most one incidence is lost. In all cases, at most $j$ incidences are lost. Since $y\le v-L-j+1$ and $D\le L+(\alpha-z)_++j$, we have $y-1+D\le v+(\alpha-z)_+$.
		
		If $y\ge s$, Lemma~\ref{lem:kl} applies and gives $(2R-s+2)t\le s(y-1+D)$. If $y<s$, then $D\ge(R-s+1)t$ and $y\ge1$. The same inequality follows since
		\[
		s(R-s+1)-(2R-s+2)=(s-2)(R-s)-2\ge0
		\]
		for $s\ge4$ and $R\ge s+1$. Accordingly,
		\[
		\frac vt\ge\frac{2R-s+2}{s}-\frac{(\alpha-z)_+}{t}
		\ge\frac{2R-s+2-(\alpha-z)_+}{s}
		\ge\frac{2r-c+3-u}{u+1},
		\]
		where the last two inequalities follow from $t\ge s$ and $2z+(\alpha-z)_+\le c$, respectively.
	\end{proof}
	
	\medskip
	\noindent\textit{The cases $p=1$ and $p=2$.}
	Choose an outside label with the maximum number $s$ of ports. Select the $s$ cycle labels immediately preceding these ports. By Claim~\ref{comp:union}, the outside supports of the selected labels are disjoint and each component meets at most one of them.
	
	By the Fan Lemma applied to the graph obtained by contracting $C$, for any two distinct labels in a component there is an arm containing both and ending at the second label. Indeed, find two paths from the first label to the contracted node and to the second label, disjoint except at the first label, and lift the incidence at the contracted node.
	
	Suppose $p=1$. By Claim~\ref{comp:arms} and the fan argument, all components are singletons. Furthermore, no selected label meets another component, since the two components would have depth parameters with sum greater than one, contrary to Claim~\ref{comp:union}. Thus $V\ge(r-s)T$ and $|W|\ge sd$. As $0\le s\le c$, we have
	\[
	N\ge(r-s)T+sd=rT+s(d-T)\ge\min\{rT,dm\},
	\]
	where $T+c=m$. If $N\ge dm$, then $n\ge k-2+(r-k+2)m$, contrary to~\eqref{eq:short}. Thus $N\ge rT$, so $T\le a=\lfloor(n-1)/r\rfloor$. Since $a\ge3$, $h\ge3$ and $c=2h+\varepsilon-1$, we have $(h-1)a\ge2h-1$ and $m=c+T\le c+a\le ha+\varepsilon\le\beta(n)$, a contradiction.
	
	We need the following bound on a component also for larger $p$. If $t\ge3$ and every arm into $Q$ has depth at most two, then
	\begin{equation}\label{rethink:two:large}
		v\ge t(r-2-c/2)+2.
	\end{equation}
	In the next argument, intersections are taken outside $U$. By the fan argument, any two labels meet. For distinct labels $E,F$, choose a third label $H$ and an arm containing $H$ and ending at $E$. It has two labels and at most two outside vertices. If $|E\cap F|\ge3$, we can extend this arm through an unused vertex of $E\cap F$ to $F$, giving depth three. Thus $|E\cap F|\le2$. For each label $E$, choose $F\ne E$ maximizing $|E\cap F|$. Suppose $y\in(E\cap H)\setminus F$ for some $H\ne E,F$. Choose $z\in F\cap H$. If $x\in E\cap F$ and $x\ne z$, then $x,y,z$ are distinct and form a Berge triangle with labels $E,H,F$. This contradicts Claim~\ref{comp:arms}. Therefore $E\cap F=\{z\}$, while $E\cap H$ contains both $y$ and $z$, contrary to the choice of $F$. Consequently, $|E\cap\bigcup_{H\ne E}H|=|E\cap F|\le2$. Further, Claim~\ref{comp:arms} gives
	\[
	(t-1)\sum_E|A_E|=\sum_{\{E,F\}}(|A_E|+|A_F|)\le c\binom{t}{2}.
	\]
	Since each support meets the union of all other supports in at most two vertices, counting the first support in full and then the new vertices of each remaining support gives
	$v\ge rt-\sum_E|A_E|-2(t-1)\ge t(r-2-c/2)+2$, as required.
	
	Suppose now that $p=2$, so $c=2h+\varepsilon-2$, and let $\mu=(d+h+\varepsilon)/2$. We first show that $N\ge\min\{dm,\mu T+2d\}$. For $t=2$, Claim~\ref{comp:smallcost} gives $v\ge r-\lfloor c/2\rfloor+1=2\mu$. For $t\ge3$, by~\eqref{rethink:two:large} and $d,h\ge3$, we have $v-\mu t\ge(d+h-6)t/2+2>0$. For $t=1$, we have $v\ge r-s$. Thus if $|W|\ge2d$ and $r-s\ge\mu$, then $N\ge\mu T+2d$. Otherwise, we have $v\ge(r-s)t$ for each component: if $r-s<\mu$ this follows from the bounds just proved, while if $|W|<2d$ then every arm has depth at most one by Claim~\ref{comp:drop}, so every component is a singleton.
	
	Let $x=2s-c$. By Claim~\ref{comp:union}, each selected cycle label either has at least $d$ outside vertices in $W$, or meets a distinct component with $\lambda_i=1$ and $a_i\le c-s$. In the second case, the incidence graph of the outside trace is a tree and every support has size at least $r-a_i\ge d+s$. Hence $v_i+t_i-1\ge(d+s)t_i$, and
	\[
	v_i-(r-s)t_i\ge\max\{0,1+t_i(x-1)\}\ge x_+.
	\]
	For the last inequality, if $x\ge1$ then $1+t_i(x-1)\ge x$; the case $x\le0$ is immediate. Summing over the selected labels and using the disjointness in Claim~\ref{comp:union}, we obtain $N\ge(r-s)T+s\min\{d,x_+\}$. If $x\ge d$, then $N\ge\min\{rT,dm\}$ as in the case $p=1$. Since $T\ge h+3$ and $r-\mu\ge d/2$, we have $(r-\mu)T\ge2d$. If $x<d$, then
	\[
	N-\mu T\ge\frac{(d+h-2-x)T}{2}+sx_+\ge2(d-x)+2x=2d,
	\]
	where the last inequality follows from $h\ge3$, $T\ge h+3$ and $s\ge2$ whenever $x>0$. Thus $N\ge\min\{dm,\mu T+2d\}$ in all cases.
	
	To finish the proof for $p=2$, we show that both terms of this minimum exceed the upper bound on $N$ in Lemma~\ref{lem:normalization}. If $r=k$, then $d=3$ and $N\le2m<dm$. Since $\mu>2$ and $T\ge h+3$, we also have
	\[
	\begin{aligned}
		2(\mu T+2d-N)
		&\ge (2\mu-4)(h+3)+12-4c\\
		&=(h-3)^2+8+\varepsilon(h-1)>0.
	\end{aligned}
	\]
	If $r>k$, then $d\ge4$, $T=(q-2)h+\ell+2\ge3q-3$ and $N=qr+d+\ell-2$. From $q,h\ge3$, $1\le\ell\le2$ and $d(h-1)>c$, we obtain
	\[
	dm-N=q[d(h-1)-c]+d(\varepsilon+\ell-1)+2-\ell>0.
	\]
	Substituting $c=2h+\varepsilon-2$ and $r=c+d$ also gives
	\[
	\begin{aligned}
		2(\mu T+2d-N)
		&=(h-3)(h-2+\varepsilon)+4+(d-4)(T-2q+2)\\
		&\quad+\big((q-3)(h-2)+\ell-1\big)(h+2+\varepsilon)>0,
	\end{aligned}
	\]
	since $T-2q+2\ge q-1>0$. This completes the proof for $p=2$.
	
	\medskip\noindent\textbf{The case $p\in\{3,4\}$.}
	
	Before treating this case, we prove a bound valid for every $p\ge3$. Let $u=p-1$ if $|W|<2d$, and let $u=p$ otherwise. By Claims~\ref{comp:arms} and~\ref{comp:drop}, every arm has depth at most $u$. For every component with $t\ge2$, we first prove that
	\begin{equation}\label{eq9}
		\frac vt\ge\frac{r+1-\lfloor c/u\rfloor}{u}\ge A_u,
		\qquad A_u=\frac{r+1}{u}-\frac c{u^2}.
	\end{equation}
	If $t=u$, Claim~\ref{comp:smallcost} gives the first inequality, and $\lfloor c/u\rfloor\le c/u$ gives the second. Suppose $u=2$ and $t\ge3$. Let $S=r-b+1$. By~\eqref{rethink:two:large} and $c-b\ge b$, we obtain
	\begin{equation}\label{eq:p3depthtwo}
		2v-St\ge(d+b-5)t+4>0.
	\end{equation}
	Here $d\ge4$ and $b\ge2$, so the last expression is positive. Hence $v/t>S/2$, as required. Now suppose $u\ge3$. Since $r>c$, the function $A_x$ is strictly decreasing for real $x\ge2$: its derivative is $(2c-(r+1)x)/x^3<0$. Thus Claim~\ref{comp:smallcost} gives $v/t\ge A_t\ge A_{u-1}$ for $2\le t<u$. If $t>u$, we use~\eqref{eq:armrate}. Substituting $r=c+d$ and using $d,c\ge u+1$ and $u\ge3$, we obtain
	\[
	\begin{aligned}
		u^2(A_{u-1}-A_u)
		&=\frac{u(u-1)(d+1)+(u^2-3u+1)c}{(u-1)^2}\ge u+1,\\
		u^2\left(\frac{2r-c+3-u}{u+1}-A_u\right)
		&=\frac{c+u(u-1)(d-u+1)}{u+1}\ge u+1 .
	\end{aligned}
	\]
	For the first lower bound, one may replace $d+1$ by $u+1$ and $c$ by $u+1$, since $u^2-3u+1>0$; the resulting value is at least $u+1$. For the second, $d-u+1\ge2$ and $c\ge u+1$ give the bound. Thus $v/t\ge A_u+(u+1)/u^2$ if $t\ne u$. Since $c/u-\lfloor c/u\rfloor<1$, this proves~\eqref{eq9}. If $c=u+1$, then $A_u+(u+1)/u^2=(r+1)/u$. At $t=u$ the same bound follows from $2u>c$ and Claim~\ref{comp:smallcost}.
	
	We now assume $p\in\{3,4\}$. Let $w=\lfloor |W|/d\rfloor$ and $a=h-p\ge0$. Thus $u=p-\ind_{w\le1}$, $c=p+2a+\varepsilon$ and $T=(q-2)h+p+\ell\ge h+p+1$. We claim that any lower bound $G$ on $v/t$ valid for every component with $t\ge2$ satisfies
	\begin{equation}\label{eq:comparison}
		GT+wd\le N .
	\end{equation}
	Suppose otherwise. Since $V=N-|W|\le N-wd$, we have $V/T<G$. Choose $Q_i$ whose ratio $v_i/t_i$ is smallest. As $V/T$ is the weighted mean of these ratios with weights $t_i$, we have $v_i/t_i\le V/T<G$. Hence $t_i=1$. By Claim~\ref{comp:union}, $a_i\le J+w-1\le T+w-1$. Since $a_i\le c$ and $v_i=r-a_i$, we obtain $V\ge Tv_i\ge T\max\{d,r+1-T-w\}$. Thus
	\[
	N\ge wd+T\max\{d,r+1-T-w\}
	=d(T+w)+T(c+1-T-w)_+.
	\]
	In particular, $dT\le N$. We show that $T\ge d$ and $N<d(c+1)$. If $r=k$, then $T\ge h+p+1>d=p+1$. Since $n\le2m+r-3$, Lemma~\ref{lem:normalization} gives $N\le2T+2c+p-2$. Combining this with $dT\le N$ gives
	\[
	(p-1)T\le2c+p-2<(p-1)(c+1),\qquad
	N\le2T+2c+p-2<d(c+1).
	\]
	For the second strict inequality, use $2c+p-2<(p-1)(c+1)$ and $T<c+1$.
	If $r>k$, then $N=qr+d+\ell-2$ and
	\[
	0\ge dT-N=d(h+p-3)-3c+1+(q-3)(d(h-1)-c)+(\ell-1)(d-1).
	\]
	Since $d\ge p+2\ge5$, $h\ge p$ and $c=2h+\varepsilon-p\le2h-2$, we have $d(h-1)>c$. The displayed inequality therefore gives $dh\le3c-1\le6h-7$. It follows that $d<6$, so $d=5$, $p=3$ and $h\ge7$. If $q\ge4$, the same inequality gives $0\ge dT-N\ge5(2h-1)-4c+1\ge2h+4>0$. Thus $q=3$. In this case $T\ge h+4>5$, $c\ge11$ and $N\le3c+20<5(c+1)$. In both cases, using $T\ge d$ and the vertex bound above, we obtain $N\ge d(T+w)+d(c+1-T-w)_+\ge d(c+1)>N$. This proves~\eqref{eq:comparison}.
	
	First suppose $w\ge2$, so $u=p$. Except when $(p,c)=(3,6)$, we may take $G=(r+1-a)/p$. Indeed, for $a=0$ the condition $c\ge h+1$ gives $c=p+1$, so we use the stronger bound following~\eqref{eq9}. For $a\ge1$, we have $p(a+1)-c=(p-2)a-\varepsilon>0$ outside the exception, and hence $\lfloor c/p\rfloor\le a$. If $r=k$, then $G>2$ and $N\le2T+2c+p-2$, so
	\[
	\begin{aligned}
		p(GT+2d-N)&\ge p\big((G-2)(h+p+1)+2d-2c-p+2\big)\\
		&=a^2+(3-2p)a-p^2+8p+2+(a+1)\varepsilon\\
		&\ge a^2-5a+17=(a-5/2)^2+43/4>0 .
	\end{aligned}
	\]
	If $r>k$, the increments of $GT+2d-N$ in $q,\ell$ are $hG-r=1+a(r+1-a-p)/p>0$ and $G-1>0$. At $q=3,\ell=1$ its slope in $d$ is $(2p+a+1)/p-2>0$. Evaluating at $d=p+2$ yields
	\[
	\begin{aligned}
		p(GT+2d-N)&\ge a^2+(4-2p)a-p^2+5p+3+(a-p+1)\varepsilon\\
		&\ge(a-2)^2+3+(a-3)\varepsilon>0 .
	\end{aligned}
	\]
	The last expression is positive for $\varepsilon=0$, and for $\varepsilon=1$ it equals $(a-2)^2+a>0$. Both cases contradict~\eqref{eq:comparison}, since $wd\ge2d$. If $p=3,c=6$, then $h=4$ and $\varepsilon=1$. By~\eqref{eq9}, we may take $G=(r-1)/3$. For $r=k$, $GT+2d-N\ge T-5>0$. For $r>k$, $0\ge3(GT+2d-N)=2d-11+(q+\ell-4)(d+2)$. Since $d\ge5$, $q\ge3$ and $\ell\ge1$, the latter inequality forces $d=5,q=3,\ell=1$. Hence $T=8$ and $V\le N-2d=27$.
	
	We treat this exception together with $w\le1,p=4,r=k,c=6$. In the latter case $T\ge10$ and~\eqref{eq9} yields $G=10/3$. Thus $0\ge3(GT-N)\ge4T-42$, so $T=10$ and $V\le34$. In both cases $u=3,c=6,r=11$. Claim~\ref{comp:smallcost} gives $v\ge5,9,10$ for $t=1,2,3$, respectively, and~\eqref{eq:armrate} implies $v\ge4t$ for $t\ge4$. For $t=1,2$, we have $3v-10t\ge5,7$, respectively; for $t=3$, we have $3v-10t\ge0$; for $t\ge4$, we have $3v-10t\ge2t\ge8$. In either exceptional case $3\nmid T$, so at least one component has $t_i\ne3$. Summing these inequalities yields
	\[
	5\le5\sum_i\ind_{t_i\ne3}\le3V-10T\le\max\{3\cdot27-80,3\cdot34-100\}=2.
	\]
	
	Suppose next that $w\le1$ and $p=3$. Here $u=2$, $S=r-b+1=d+h$ and $G=S/2$ by~\eqref{eq9}. For $r=k$, $ST-2N\ge(h-2)^2+6-4\varepsilon>0$. For $r>k$, expansion of~\eqref{eq:comparison} yields
	\[
	\begin{aligned}
		0\ge ST+2wd-2N
		&=(h-4)d+(h-4)^2+4-6\varepsilon+2wd\\
		&\quad +(q-3)(hS-2r)+(\ell-1)(S-2).
	\end{aligned}
	\]
	Since $hS-2r=(h-2)d+(h-2)^2+2-2\varepsilon>0$ and $S-2>0$, the last two terms are nonnegative. For $h\ge5$, using $d\ge5$ and $\varepsilon\le1$, the right side is at least $5+1+4-6=4$, a contradiction. If $h=4$ and $\varepsilon=0$, it is at least four. Finally, $h=3$ implies $\varepsilon=1$ since $k\ge8$. Thus only $h\in\{3,4\}$ and $\varepsilon=1$ remain. By~\eqref{eq9} and $2d-S=d-h>0$, we have $2v-St\ge0$ for all components. Since $\Gamma$ has an edge and $p=3$, \eqref{per:contact} forces some $\lambda_i=1$. The trace of $Q_i$ is a forest. If $t_i=1$, then $2v_i-S\ge2d-S=d-h>0$. If $t_i=2$, the two outside supports meet in at most one point and their total size is at least $2r-c$ by Claim~\ref{comp:arms}; hence $v_i\ge2r-c-1>S$. If $t_i\ge3$, inequality~\eqref{eq:p3depthtwo} gives $2v_i-St_i>0$. Hence $ST+2wd-2N<0$. For $h=3$ this reads $(q+\ell-5)(d+1)+2wd<0$. For $h=4$ it reads $(2q+\ell-7)(d+2)+2wd<2$. If $h=3$, then $q+\ell\ge5$ would make the left side nonnegative. Thus $q=3,\ell=1$; then $w=1$ would give $d-1>0$. If $h=4$, then $2q+\ell-7\ge0$, and increasing $q$, $\ell$ or $w$ from their respective minimum values $3,1,0$ increases the left side by at least $d+2>2$. Both cases therefore force $q=3,\ell=1,w=0$.
	
	Now $T=h+4$, and substitution of $q=3,\ell=1$ shows that $2N-ST$ equals $d+1$ for $c=4$ and $2$ for $c=6$. For any component, the sum of the nonnegative contributions $2v_i-St_i$ is at most $2N-ST$. If $t\ge3$, we use~\eqref{eq:p3depthtwo}; if $t=2$ and its trace is acyclic, the outside supports meet in at most one point. Both cases are impossible:
	\[
	\begin{aligned}
		2N-ST&\ge 2v-St\ge3(d+b-5)+4>2N-ST &&(t\ge3),\\
		2N-ST&\ge 2v-2S\ge2(2r-c-1-S)>2N-ST &&\text{(acyclic pair)}.
	\end{aligned}
	\]
	Here the strict inequalities follow by substituting $b=2,h=3$ or $b=3,h=4$, and using $d\ge5$. Let $s$ count the singleton components. Every other component is a pair with a cycle of length two, so its $\lambda_i$ equals two. Because some $\lambda_i=1$, we have $s\ge1$. Counting labels and summing the contributions from the singletons gives $s\equiv T\pmod2$ and $s(d-h)\le2N-ST$. For $c=6$, we have $T=8$, and hence $s$ is even. The inequality $s(d-4)\le2$ forces $s=2$ and $d=5$. Thus $J=5$. By Claim~\ref{comp:union}, $a_i\le J-1=4$ for each singleton, and by~\eqref{eq9} each of the three pairs has at least $S$ outside vertices. Therefore $V\ge2(r-4)+3S=5d+16>4d+17=N$.
	
	For $c=4$, $s$ is odd and $s(d-3)\le d+1$, so $s=1$ or $(s,d)=(3,5)$. Since $|W|<d$ and $2+2>p$, each port of a fixed pair selects a preceding cycle label meeting a different singleton by Claim~\ref{comp:union}. If $s=1$, each pair has at most one port. If any of its two edges has no port, then $v\ge r$. Otherwise, each edge has the same single port and thus has $r-1$ outside vertices. By simplicity these outside sets are distinct, so again $v\ge r$. Thus $V\ge d+3r=4r-4>N$. If $s=3$, then $d=5$ and $s(d-3)=d+1$, so each singleton contributes exactly $d-h$ to $2V-ST$. Its outside support has size $d$, and hence it has all four ports. No cycle label then meets a singleton by Claim~\ref{comp:arms}. The four labels selected by one singleton must meet four distinct pairs, but $(T-s)/2=2$.
	
	Finally suppose $w\le1$ and $p=4$, so $u=3$. If $a=0$, then $c=5$ and we may take $G=(2r-5)/4$. To see this, Claim~\ref{comp:smallcost} gives $v\ge r-1>2G$ if $t=2$, and~\eqref{eq:armrate} gives $v\ge Gt$ if $t\ge4$. If $t=3$, two of the three supports meet in at most three points, for otherwise Claim~\ref{comp:ear} gives $c\ge6$. By Claim~\ref{comp:arms}, the two supports have total size at least $2r-5$. Hence $v\ge2r-8\ge3G$, since $r=c+d\ge10$. For $r=k$, $GT-N\ge7T/4-12>0$. For $r>k$, $hG-r=d>0$, so $GT-N\ge9G-3r-d+1=(2d-11)/4>0$.
	
	Now let $a\ge1$. Since $c=4+2a+\varepsilon<3(a+2)$, we have $\lfloor c/3\rfloor\le a+1$. Thus~\eqref{eq9} allows $G=(r-a)/3$. If $r=k$, we have already excluded $c=6$ (that is, $a=1,\varepsilon=0$). Since $r-a-6=a+3+\varepsilon>0$ and $T\ge a+9$, we have
	\[
	3(GT-N)\ge a^2-3+(a+3)\varepsilon+(r-a-6)(T-a-9)>0.
	\]
	For $r>k$, we have
	\[
	\begin{aligned}
		3(GT+wd-N)&=a^2+(1+\varepsilon)a-15+(a-3)(d-6)+3wd\\
		&\quad+(q-3)\big((a+1)r-a(a+4)\big)+(\ell-1)(r-a-3).
	\end{aligned}
	\]
	For $a\ge3$, we have $c<3(a+1)$, so~\eqref{eq9} also permits $G+1/3$. In the last displayed expression, all terms except possibly $a^2+(1+\varepsilon)a-15$ are nonnegative and this term is at least $-3$. Thus $3((G+1/3)T+wd-N)\ge-3+T\ge9$, contrary to~\eqref{eq:comparison}. For $a\in\{1,2\}$ we have $(a+1)r-a(a+4)\ge2d+7$ upon substituting $r=d+4+2a+\varepsilon$. Consequently, $q\ge4$ or $w=1$ would imply $3(GT+wd-N)\ge-13-2(d-6)+\min\{2d+7,3d\}>0$.
	
	It remains to exclude $q=3,w=0,h\in\{5,6\}$. Now $6\le c\le9$, $T=h+4+\ell$ and $N=4r-c+\ell-2$. Let $Z=\sum_i\lceil t_i/\lambda_i\rceil$. By the count following Claim~\ref{comp:drop}, $T\le3Z-2$. Since $a_i\le J-1$ and $\lambda_i\le3<d-1$, \eqref{eq:sharedcost} with $j=3$ and $\theta_i=\lambda_i$ yields
	\[
	V\ge(r-J+1)Z+J-\lfloor(3Z-T)/2\rfloor.
	\]
	For $J\le3$, increasing $Z$ by one increases the right side by at least $r-J-1>0$. Increasing $J$ by one changes it by $1-Z<0$, since $T\ge10$ implies $Z\ge4$. Thus we obtain $V\ge4(r-2)+3-\lfloor(12-T)/2\rfloor\ge4r-6\ge N$. Equality requires $c=6,\ell=2$, but then $T=11$ and the floor is zero. If $c\ge8$ and $J=4$, then $T\ge11$, $Z\ge5$ and $V\ge5(r-3)+4-2>N$.
	
	Hence $j=\min\{J,c+1\}\ge b+1$. We claim $v\ge r-j+t$ for every component. For $t=1$ use $a_i\le j-1$. For $t=2,3$ apply Claim~\ref{comp:smallcost} with $b\le j-1$ and $\lfloor c/3\rfloor\le j-2$. For $t\ge4$, \eqref{eq:armrate} yields $v-t\ge(2r-c-4)t/4\ge2r-c-4\ge r-j$. Thus $V\ge J(r-j)+T$. For $4\le J\le c+1$ the right side equals the concave quadratic $J(r-J)+T$, and for $J>c+1$ it increases with $J$, since $r-c-1>0$. It suffices to evaluate its excess over $N$ at $J=4$ and $J=c+1$. These values are, respectively,
	\[
	h+c-10>0,\qquad
	(c-3)r-c^2-c+h+5\ge2c+h-13>0,
	\]
	where $r\ge c+6$. This completes the proof for $p=3,4$.
	
	\medskip\noindent\textbf{The case $p\ge5$.}
	
	As before, $a=h-p\ge0$ and $w=\lfloor |W|/d\rfloor$. Let $\eta=c-p=2a+\varepsilon$ and $y=T/p$. By Lemma~\ref{lem:normalization},
	\[
	T=(q-1)p+(q-2)a+\ell,\qquad
	N\le qr+d+\min\{\ell,2\}-2.
	\]
	We first prove that $q<d$. The incidence bound in Lemma~\ref{lem:normalization} and $n\le(q+1)r+\ell-2$ imply $I\le0$, where $I=(2r-c+1)m-(c+1)((q+1)r+\ell-3)$. If $a\le1$, then $c\le p+3$. Substituting $m=q(p+a)+\varepsilon+\ell$ shows that the partial derivatives of $I$ in $r$ and $\ell$ are $q(p-\varepsilon-1)+2\varepsilon+2\ell-c-1\ge2p-8>0$ and $2(r-c)>0$, respectively. If $a=0$, then $c\ge h+1$ forces $\varepsilon=1$. Since $r\ge2p+2$ and $\ell\ge1$, evaluating at $r=2p+2$ and $\ell=1$ gives $I\ge(q-3)(p^2-2p-4)+p^2-4p-4>0$, since $p\ge5$ and $q\ge3$. This is a contradiction. Thus $a\ge1$.
	
	For $r>k$ we prove $q\le p-1$. Suppose $q\ge p$. Let $e=2\ind_{w\ge2}$ and $u=p-1+e/2$. Since $|W|\ge ed$ and singletons use at least $d$ vertices, Claim~\ref{comp:drop} and~\eqref{eq9} imply
	\[
	\min\{d,A_u\}T\le N-ed=qr+(1-e)d+\ell-2.
	\]
	For $L\in\{d,A_u\}$, let $H_L=LT+ed-N$. Since $d\ge p+2$ and $u\le p$, we have $d>2$ and $A_u\ge A_p=(r+1)/p-c/p^2>2$. Using $\partial_r L\ge1/u$, $\partial_r N=q+1$, and $\partial_\ell T=\partial_\ell N=1$, we obtain $\partial_r H_L\ge T/u-q-1+e$ and $\partial_\ell H_L=L-1>0$. Here $T\ge qp-1$ follows from $a\ge1$. If $e=0$, then $u=p-1$, so $T/u-q-1\ge(q-p)/(p-1)\ge0$. If $e=2$, then $u=p$ and $T/u-q+1\ge1-1/p>0$. Thus to contradict $H_L\le0$, it suffices to prove $H_L>0$ at $r=r_0=c+p+2$ and $\ell=1$. Now $d=p+2\ge7$, $T=(q-2)h+p+1$ and $r_0\le2h+3$, so
	\[
	H_d\ge dT-N\ge7(q-2)h-q(2h+3)=(5q-14)h-3q>0.
	\]
	For $L=A_u$, we regard $a$ as a real variable, with $r=r_0=p+2+c$ and $c=p+2a+\varepsilon$. In this range $T\ge p^2-1$ and $u\le p$, so
	\[
	\partial_a H_{A_u}=\frac{2(u-1)T}{u^2}+(q-2)A_u-2q
	>\frac{2(p-1)(p^2-1)}{p^2}-4>0.
	\]
	Here $(u-1)/u^2\ge(p-1)/p^2$ for $2\le u\le p$, and the final expression is positive for $p\ge5$. We may therefore evaluate at $a=1$. In this case $h=p+1$, $c=p+2+\varepsilon$ and $r_0=uA_u+(c-u)/u$. Hence $\partial_q H_{A_u}=hA_u-r_0=(h-u)A_u-(c-u)/u>0$, since $h-u\ge1$, $A_u>2$ and $(c-u)/u\le1$. It suffices to evaluate at $q=p$, when $T=p^2-1$. We obtain
	\[
	H_{A_u}=\bigl(p(p-u)-1\bigr)A_u-p(c-u)/u+(e-1)(p+2)+1.
	\]
	If $e=0$, then $u=p-1$ and $A_{p-1}=2+(6+\varepsilon)/(p-1)-(3+\varepsilon)/(p-1)^2\ge2+5/(p-1)$, using $p\ge5$. Since $c-u\le4$, we have $H_{A_u}\ge p+2-4p/(p-1)>0$. If $e=2$, then $u=p$, so $A_p=2+(4+\varepsilon)/p-(2+\varepsilon)/p^2<3$ since $p\ge5$. Also $c-p\le3$. Thus $H_{A_u}\ge p-3>0$. Both cases contradict $H_L\le0$, and hence $q\le p-1$.
	
	For $r=k$, we have $d=p+1$. Substituting $n\le2m+r-3$ into $(2r-c+1)m\le(c+1)(n-1)$, and using $r=2p+\eta+1$, gives $(p-\eta+1)m\le(p+\eta+1)(2p+\eta-3)$. Since $a\ge1$, we have $\eta\ge2$. If $\eta=2$, then $h=p+1$ and the inequality gives $m\le2p+7+4/(p-1)<3h+1$ for $p\ge5$. This contradicts $m\ge3h+\varepsilon+1$. Thus $\eta\ge3$. Since $T\ge2p+a+1$ and $N\le2T+2c+p-2$,
	\[
	dT-N\ge(p-1)(2p+a+1)-3p-4a=2p^2-4p-1+(p-5)a>0.
	\]
	For every nonsingleton component,~\eqref{eq9} with $u=p$ gives $v_i\ge A_pt_i$; this bound is valid also when $|W|<2d$, since the function $A_x$ decreases with $x$. A singleton has at least $d$ outside vertices. Therefore $\min\{d,A_p\}T\le N$. Since $dT>N$, we have $A_pT\le N$. Substituting $c=p+\eta$ and $r=c+p+1$ in $A_p$, we obtain
	\[
	(1+\eta-\eta/p)y=(A_p-2)T\le3p+2\eta-2<(1+\eta-\eta/p)(p+1),
	\]
	since the last term minus the preceding one is $\eta(p-2-1/p)-2p+3\ge p-3-3/p>0$. Consequently $y<p+1$. Since $q\ge p+1$ would imply $T\ge(q-1)p+q-1\ge p(p+1)$, we again have $q<d$.
	
	We now combine the port counts for the components. Let
	\[
	\theta_i=\min\{\lambda_i,\max\{1,c-\alpha_i\}\},\qquad
	z_i=\lceil t_i/\theta_i\rceil,\quad Z=\sum_i z_i,\quad D=pZ-T.
	\]
	By Claims~\ref{comp:arms} and~\ref{comp:ports}, the circumference of the outside trace of $Q_i$ is at most $\theta_i$ (for $\alpha_i\le1$, use $c-\alpha_i\ge p$). Select the preceding cycle label at each port of $Q_i$ as in Claim~\ref{comp:union}. At most $w$ of the selected supports lie wholly in $W$. The others meet distinct components $Q_j$ with $\theta_i+\theta_j\le p$. Thus $a_i\le w+|\{j\ne i:\theta_i+\theta_j\le p\}|$. If no such pair exists, then~\eqref{per:contact} forces $w\ge2$, and $a_i\le w$ for every $i$. Let $R=r-\min\{w,c\}+1$. Since $a_i\le\min\{w,c\}$, the bound~\eqref{eq:restoreport} with $j=p$ gives $v_i\ge\Phi_p^{(R)}(t_i)$ for every $i$. This follows directly from the formula for $\Phi_p^{(R)}$ and $R\le r-a_i+1$ if $a_i>0$; if $a_i=0$ it follows from $R\le r$, as $w\ge2$. By $T\ge(q-1)p+2$ and subadditivity,
	\[
	qr+d\ge N\ge wd+\Phi_p^{(R)}(T)\ge wd+qR\ge qr+d+(w-1)(d-q)>qr+d.
	\]
	Here $\Phi_p^{(R)}(T)\ge qR$ because $T\ge(q-1)p+2$; if $\lceil T/p\rceil=q$, the deduction by one does not occur, while if $\lceil T/p\rceil>q$ the bound follows from $R\ge2$. The last strict inequality uses $w\ge2$ and $d>q$. Hence some $i\ne j$ satisfy $\theta_i+\theta_j\le p$. As $t_i\le\theta_i z_i$ and $z_i\ge1$, we have $D=pZ-T\ge\sum_i(p-\theta_i)z_i\ge2p-(\theta_i+\theta_j)\ge p$. Thus $J\ge2$ and $Z=y+D/p\ge y+1>q$. Let $f$ count the labels with all $c$ ports. Each is alone in its component with $d$ outside vertices by Claim~\ref{comp:arms}. In every other component $r-\alpha_i\ge d+\theta_i$. If $\theta_i\ge2$, then $d+\theta_i\ge\theta_i+2$. Reduce the outside supports to size $d+\theta_i$ by Claim~\ref{comp:shrink}, allowing arbitrary multiplicities. Lemma~\ref{lem:glsz} implies $t_i\le\theta_i\lfloor(v_i-1)/(d+\theta_i-1)\rfloor$, and hence $v_i\ge1+(d+\theta_i-1)z_i$. For $\theta_i=1$ the trace is a forest, so $v_i+t_i-1\ge(d+1)t_i$ and the same bound holds. Since $t_i\le\theta_i z_i$ and a label with all $c$ ports has $t_i=z_i=\theta_i=1$, summation yields
	\[
	V\ge (d-1)Z+\sum_i\theta_i z_i+J-f\ge (d-1)Z+T+J-f.
	\]
	
	We claim that $J-f\ge2$. Suppose otherwise. Since $J\ge2$, we have $f\ge1$. The $c$ preceding labels at a full port set have disjoint outside supports avoiding all $f$ such components. Each other component meets at most one selected support, so $w\ge c-(J-f)\ge c-1$. Let $\gamma=(d+p+1)/p$. Since $d\ge\gamma>2$ and $p^2(A_p-\gamma)=(p-1)c-p^2\ge0$, \eqref{eq9} implies $V\ge\gamma T$. But $\gamma h-r=1-\varepsilon+(d-p+1)a/p>0$, so
	\[
	\begin{aligned}
		0&\ge (c-1)d+\gamma T-(qr+d+\ell-2)\\
		&\ge\gamma(2p+a+1)+(c-5)d-3c+1>3c-7>0,
	\end{aligned}
	\]
	Indeed, the expression in the first line increases with $q$ and $\ell$ by $\gamma h-r>0$ and $\gamma-1>0$, respectively. At $q=3$, $\ell=1$, it equals the second line. Since $c\ge p+2\ge7$, $d\ge6$, $\gamma>2$ and $2p+a+1\ge11$, the second line exceeds $22+6(c-5)-3c+1=3c-7$. Thus $J-f\ge2$ and
	\begin{equation}\label{eq11}
		(d-1)Z+T+2+wd\le N .
	\end{equation}
	
	For a second estimate let $\delta_i=p-\theta_i$. Since $\delta_i+\delta_j\ge p$ for each pair counted in the bound on $a_i$,
	\[
	p\sum_i(a_i-w)z_i
	\le\sum_{i<j}(z_i+z_j)(\delta_i+\delta_j)
	=(J-2)\sum_i\delta_i z_i+Z\sum_i\delta_i
	\le(J+Z-2)D.
	\]
	When $\theta_i\ge2$, Claim~\ref{comp:arms} gives $a_i\le c-2$ for nonsingletons, and $\alpha_i=a_i\le c-2$ for a singleton follows from the definition of $\theta_i$. Thus $r-a_i\ge d+2\ge\theta_i+2$. Consequently~\eqref{eq:sharedcost} with $j=p$ applies. Subtracting the port count from $rZ$ gives
	\[
	N\ge rZ+w(d-Z)+J-(J+Z-2)D/p-\lfloor D/(p-1)\rfloor.
	\]
	Since $J\le Z$ and $D/p=Z-y\ge1$, we have $J-(J+Z-2)D/p\ge Z-2(Z-1)D/p$. With $Z-\lfloor D/(p-1)\rfloor=\lceil(T-Z)/(p-1)\rceil$ this yields
	\begin{equation}\label{deep:noncontacts}
		rZ-2(Z-1)(Z-y)+w(d-Z)+\left\lceil\frac{T-Z}{p-1}\right\rceil\le N.
	\end{equation}
	
	First let $r>k$. In~\eqref{eq11} and~\eqref{deep:noncontacts}, subtract $N=qr+d+\ell-2$ from the left sides. Since $d=r-c$, both differences increase by $Z+w-q-1\ge0$ when $r$ increases by one; the parameters $c,p,T,Z,w$ are fixed. As $r\ge r_0=c+p+2$, both inequalities also hold after replacing $r,d,N$ by $r_0,p+2,qr_0+p+\ell$, respectively. In what follows in this case we use $r=r_0,d=p+2,N=qr+p+\ell$. Let $x=Z-q\ge1$. By~\eqref{eq11} and $q\le p-1$,
	\[
	(p+1)(x+w)\le q(a+\varepsilon+1)+2p+2a-2
	\le (p+1)(a+3+\varepsilon)-6-2\varepsilon.
	\]
	Hence $x+w\le a+2+\varepsilon$. If $a=1$, the monotonicity of $I$ in $r,\ell$ gives $I\le0$ at $r=r_0$, $\ell=1$, or
	\[
	q(p^2-5-(2p+7)\varepsilon)\le2p^2+5p-1-3\varepsilon.
	\]
	For $\varepsilon=0$, $4(p^2-5)-(2p^2+5p-1)=2p^2-5p-19>0$ forces $q=3$. For $\varepsilon=1$ and $p\ge7$, $6(p^2-2p-12)-(2p^2+5p-4)=4p^2-17p-68>0$ forces $q\le5$. For $p\le6$ we already know $q\le p-1$. Thus $q\le\min\{5,p-1\}$ and $x+w\le2+(3q-2)/(p+1)<4$. Let $B=3$ if $a=1$, and $B=a+2+\varepsilon$ otherwise. As $x\le a+3$, we have $T-Z-(q-2)(p-1)=p+(q-2)a+\ell-x-2>0$: the expression is at least $p+\ell-5>0$ because $q\ge3$. Hence $\lceil(T-Z)/(p-1)\rceil\ge q-1$. Also $0\le w\le B-x$ and $d-Z=d-q-x\ge3-x$. If $x\le3$, the product $w(d-Z)$ is nonnegative; if $x>3$, then $w(d-Z)\ge w(3-x)\ge(B-x)(3-x)$. Thus~\eqref{deep:noncontacts} implies
	\[
	F(x)+\min\{0,(B-x)(3-x)\}\le0,\qquad
	F(x)=r(q+x)-2(q+x-1)(q+x-y)+q-1-N.
	\]
	The two quadratic functions $F(x)$ and $F(x)+(B-x)(3-x)$ have second derivatives $-4$ and $-2$, respectively. Their pointwise minimum is concave on $[1,B]$, because each function lies above the chord joining the two corresponding endpoint values. The additional term vanishes at both endpoints. It is thus enough to show that $F(1)>0$ and $F(B)>0$.
	
	For $a=1$, let $\rho=p-q\ge1$. Substitution gives
	\[
	\begin{aligned}
		pF(1)&=\rho^2+(3+\varepsilon-\ell-q)\rho+q(\ell+\varepsilon-1),\\
		pF(3)&=5\rho^2+(3q+3\varepsilon-\ell-5)\rho+q(3\varepsilon+\ell-5)+4\ell-8.
	\end{aligned}
	\]
	If $\varepsilon=0$, then $q=3$ and $\rho\ge2$, so $pF(1)=\rho(\rho-\ell)+3(\ell-1)>0$ for each $\ell\in\{1,2\}$. Also $pF(3)=5\rho^2+(4-\ell)\rho+7\ell-23\ge20+4+7-23>0$. If $\varepsilon=1$, then $3\le q\le5$ and $1\le\ell\le2$. Thus $pF(1)\ge\rho^2-3\rho+3>0$. Since $\rho\ge1$ and $3q-\ell-2>0$, we also have $pF(3)\ge5+(3q-\ell-2)+q(\ell-2)+4\ell-8=q(\ell+1)+3\ell-5>0$. For $a\ge2$, using $2a+1-\ell\ge3$, $(q-2)a+\ell\ge2q-3$ and $q\ge3$, we obtain
	\[
	\begin{aligned}
		pF(1)&=p(p+2a+\varepsilon+1-\ell-3q)+2q((q-2)a+\ell)\\
		&\ge p(p+4-4q)+2q(2q-3)=(2q-p-3/2)^2+p-9/4>0.
	\end{aligned}
	\]
	At $B=a+2+\varepsilon$,
	\[
	pF(B)=(2B-1)p^2-\bigl((2B+1)q+(2+\varepsilon)B+\ell-1\bigr)p
	+2(q+B-1)((q-2)a+\ell).
	\]
	Since $q\le p-1$, $\varepsilon\le1$ and $\ell\le2$, the partial derivative in $p$ of the displayed polynomial is at least $(2B-3)p-B>0$. It suffices to take $p=\max\{5,q+1\}$. As $B=a+2+\varepsilon$ and $p\ge q+1$, its derivative in $a$ is at least $-p+2(q+B-1)(q-2)>0$ (for $q=3$ we have $p=5,B\ge4$; for $q\ge4$ we have $p=q+1,B\ge4$). Therefore it suffices to evaluate at $a=2$. For $q=3$, $pF(B)=29-11\varepsilon+(7+2\varepsilon)\ell>0$. For $q\ge4$, $pF(B)=2q^2+2q-24-(q+13)\varepsilon+(q+5+2\varepsilon)\ell\ge2q^2+2q-30>0$. This excludes $r>k$.
	
	Finally let $r=k$, so $d=p+1$, $q\le p$, $\eta\ge3$ and $y<p+1$. Let $N_*=\min\{2T+2c+p-2,qr+d\}$ and $z_*=(N_*-T-2)/p$. By~\eqref{eq11}, $q+1\le Z\le z_*$ and $wd\le p(z_*-Z)$. Thus~\eqref{deep:noncontacts} implies $G(Z)\le0$, where
	\[
	G(z)=rz-2(z-1)(z-y)-N_*+\frac{T-z}{p-1}
	+\min\{0,p(z_*-z)(d-z)/d\}.
	\]
	The two quadratics have second derivatives $-4$ and $-4+2p/d<0$. By concavity it suffices to prove $\min\{G(q+1),G(z_*)\}>0$. At $z=q+1$ the minimum term is zero, since $q+1\le d$ and $q+1\le Z\le z_*$. Moreover $q+1\le Z\le T$, since $z_i\le t_i$ for every $i$. The term $(T-q-1)/(p-1)$ is therefore nonnegative. Since $0\le q\le p$ and $N_*$ is the smaller of $2T+2c+p-2$ and $qr+d$, we have
	\[
	\begin{aligned}
		pN_*&\le q(2T+2c+p-2)+(p-q)(qr+d),\\
		pG(q+1)&\ge pr(q+1)-2q\bigl(p(q+1)-T\bigr)-pN_*\\
		&\ge(p-2q)^2+3(p-q)+(\eta-3)(p+q(q-2))>0 .
	\end{aligned}
	\]
	
	At $z_*$ the minimum term vanishes. With $\tau=z_*-y$ we have $1\le\tau\le s=3+(2\eta-4)/p$ by $Z\ge y+1$ and the bound on $N_*$. Substituting $N_*=pz_*+T+2$ gives
	\[
	G(z_*)=(\eta+2-2\tau)(y+\tau)+\bigl(p+1-1/(p-1)\bigr)\tau-2.
	\]
	This is concave in $\tau$, with second derivative $-4$, so it suffices to consider $\tau=1$ and $\tau=s$. At $\tau=1$ it equals $\eta(y+1)+p-1-1/(p-1)>0$. At $\tau=s$, using $\eta\ge3$ and $p\ge5$, we obtain $\eta+2-2s=(1-4/p)\eta-4+8/p\ge-1-4/p$ and $s\ge3+2/p$. Furthermore $y<p+1$. Since $(4/p+1/(p-1))(3+2/p)\le(4/5+1/4)(3+2/5)<4$ and $(1+4/p)(p+1)=p+5+4/p<p+6$, we obtain
	\[
	\begin{aligned}
		\left.G(z_*)\right|_{\tau=s}
		&>(p-4/p-1/(p-1))(3+2/p)-(1+4/p)(p+1)-2\\
		&>3p+2-4-(p+6)-2=2p-10\ge0 .
	\end{aligned}
	\]
	Thus $G(z_*)>0$, contradicting $G(Z)\le0$. This completes the proof of Theorem~\ref{thm:short}.
	
	\section{Paths of length \texorpdfstring{$r+1$ or $r+2$}{r+1 or r+2}}\label{sec:transition}
	
	In this section we prove Theorem~\ref{thm:transition}. Thus $k\in\{r+1,r+2\}$, $k\ge7$ and $n\ge k+1$. We shall use the following theorem of Jackson~\cite{Jackson}: if a bipartite graph has parts $X$ and $Y$ with $2\le |X|\le d$ and $|Y|\le2d-2$, and each vertex in $X$ has degree at least $d$, then it contains a cycle through all vertices of $X$. In particular, the incidence graph of any family of $t$ edges, where $2\le t\le r$, on at most $2r-2$ vertices contains a cycle through all $t$ edge nodes.
	
	First we prove the lower bound. For an $(r-1)$-set $A\subset V$, the sunflower with edges $A\cup\{v\}$ for $v\in V\setminus A$ has $n-r+1$ edges. Since every internal vertex of a Berge path belongs to $A$, the path has at most $r+1$ vertices.
	
	For $k=r+1$, we only need the other construction when $r+2\le n\le2r-1$. Take the $r$ edges on an $(r+1)$-set containing a fixed vertex $v$. In one edge replace $n-r-1$ vertices other than $v$ by distinct new vertices. Every replaced vertex belongs to at least one other edge, and all the edges contain $v$. Hence the resulting $r$-graph is connected, has $n$ vertices and has $r<k$ edges.
	
	For $k=r+2$, it suffices to consider $r+3\le n\le2r$. Take the complete $r$-graph on an $(r+1)$-set and add one edge consisting of all $n-r-1$ new vertices and $2r+1-n\ge1$ old vertices. Every new vertex has degree one. Therefore, if a Berge path contains two new vertices, they are its two ends and their incident edge is the same; such a path has length one. Any other path has at most $r+2$ vertices. The construction is connected and has $r+2$ edges. Together, these constructions prove the required lower bound, since $2k-r-2$ equals $r$ or $r+2$, respectively.
	
	For the upper bound, let $H$ be a connected $\BP_k$-free $r$-graph and let $m=e(H)$. By Lemma~\ref{lem:circ}, the circumference of $H$ is at most $k-1$. We consider three cases.
	
	\medskip
	\noindent\textbf{Case 1.} The circumference of $H$ is at most $r-1$.
	
	We prove the slightly stronger statement that $e(H)\le\max\{r-1,n-r+1\}$ for every connected $\BP_{r+2}$-free $r$-graph with circumference at most $r-1$. By Gy\H{o}ri, Lemons, Salia and Zamora~\cite[Theorem~10]{GLSZ}, any $r$-graph of circumference at most $r-1$ on $N\ge r$ vertices has at most
	\[
	\max\left\{(r-1)\left\lfloor\frac{N-1}{r}\right\rfloor,\ N-r+1\right\}
	\]
	edges. When $r\le N\le2r$, the first term is at most $r-1$. Also, for $N\ge r+1$, we have $(r-1)\lfloor(N-1)/r\rfloor\le(N-1)-(N-1)/r\le N-2$ and $N-r+1\le N-2$. For $2\le N\le r$, the number of edges is at most $\binom Nr\le N-2$. Thus every such hypergraph of order $N\ge2$ has at most $N-2$ edges. Suppose the stronger statement is false and choose a counterexample $H$ of minimum order. By the bound above, $n\ge2r+1$ and $m\ge n-r+2$.
	
	We first establish a counting fact. Let $H_1,\ldots,H_t$ be proper connected subhypergraphs of $H$, where $t\ge2$, $n_i=|V(H_i)|<n$ and $q_i=e(H_i)\ge1$. Suppose that, for any $i\ne j$, either $H_i$ and $H_j$ meet in exactly one vertex, or they are vertex-disjoint and there is a path in the incidence graph between a vertex of $H_i$ and a vertex of $H_j$ whose interior avoids all the vertex and edge nodes of $H_i$ and $H_j$. We show that
	\[
	\sum_{i=1}^t(n_i-q_i)>r+t-3.
	\]
	Indeed, the bound above implies $n_i-q_i\ge2$. If some $q_i=1$, then $n_i-q_i=r-1$. If some $n_i\ge2r-2$, then, by the choice of $H$, $q_i\le\max\{r-1,n_i-r+1\}=n_i-r+1$, so again $n_i-q_i\ge r-1$. In either case,
	$\sum_{i=1}^t(n_i-q_i)\ge r-1+2(t-1)>r+t-3$.
	
	We may now assume that $q_i\ge2$ and $r+1\le n_i\le2r-3$ for all $i$. If $q_i\ge r$, then Jackson's theorem applied to any $r$ of its edges yields a Berge cycle of length $r$, a contradiction. Hence $q_i\le r-1$, and Jackson's theorem applied to $H_i$ yields a Berge cycle passing through all its $q_i$ edges. We claim that every vertex of $H_i$ is an end of a Berge path of length $q_i$ in $H_i$. If the vertex is a defining vertex of this cycle, follow the cycle from it using $q_i-1$ edges and then use the remaining edge to reach a vertex outside the cycle (such a vertex exists since $r>q_i$). Otherwise, the vertex belongs to an edge of the cycle; start with this edge from the given vertex to one of its two defining vertices, and then follow the remaining $q_i-1$ edges around the cycle. This proves the claim.
	
	For any two pieces, join these paths at their common vertex or by the prescribed path in the incidence graph. By the assumptions on the pieces and the joining path, all defining vertices and edges of the resulting Berge path are distinct. Since $H$ is $\BP_{r+2}$-free, $q_i+q_j\le r+1$. Summing over all pairs gives
	\[
	(t-1)\sum_{i=1}^t q_i\le\binom t2(r+1),\qquad
	\sum_{i=1}^t(n_i-q_i)\ge \frac{t(r+1)}2>r+t-3.
	\]
	The last strict inequality follows from $t\ge2$ and $r\ge5$. This proves the counting fact.
	
	We next show that the incidence graph of $H$ is $2$-connected. If a vertex node $v$ is a cut vertex, restore $v$ to each of the $t\ge2$ components of the incidence graph with $v$ deleted, together with all the incidences between $v$ and the edge nodes in that component. The resulting hypergraphs satisfy the counting fact, but $\sum_i(n_i-q_i)=n-m+t-1\le r+t-3$, a contradiction.
	
	If an edge node is a cut vertex, delete the corresponding edge and let $t$ be the number of components containing at least one edge and $z$ the number of isolated vertices that remain. Since $m>1$, $t\ge1$. If $t\ge2$, any two of the components can be joined by the deleted edge, and the counting fact gives
	$\sum_i(n_i-q_i)>r+t-3$. On the other hand, $\sum_i(n_i-q_i)=n-z-m+1\le r-1\le r+t-3$, a contradiction. If $t=1$, then $z\ge1$ and the remaining connected $r$-graph on $n-z$ vertices has $m-1\ge n-r+1\ge r+2$ edges. Its size is greater than both $r-1$ and $(n-z)-r+1$, contrary to the choice of $H$. Thus the incidence graph is $2$-connected. In particular, every vertex of $H$ has degree at least two.
	
	Apply the structural lemma of Gy\H{o}ri, Lemons, Salia and Zamora~\cite[Lemma~1]{GLSZ}, with the edge multiplicity equal to one and the forbidden cycle length equal to $r$. The first alternative of their lemma would give $r-1$ vertices incident with at most one edge in total, which is impossible by the minimum degree. In the third alternative, the deletion of one edge leaves two subhypergraphs $A$ and $K$ sharing exactly one vertex, where $A$ is a sunflower with a common $(r-1)$-set and $|V(K)|\ge2$. By the bound $e(K)\le |V(K)|-2$ proved above,
	\[
	m=1+e(A)+e(K)\le1+|V(A)|-r+1+|V(K)|-2=n-r+1,
	\]
	a contradiction.
	
	It remains to consider the second alternative: there are $r$ vertices incident with a total of $d\le r-1$ edges. Delete these vertices and the $d$ edges. Let the components containing edges have orders $n_i$ and sizes $q_i$, and let $z$ be the number of isolated vertices. Then
	\[
	\sum_i(n_i-q_i)+z=n-r-m+d\le d-2\le r-3.
	\]
	Any two components containing edges satisfy the hypotheses of the counting fact, since a shortest incidence path between their vertex sets in $H$ has its interior outside the two components, including their edge nodes. Hence at most one component contains edges. Since $m>d$, there is exactly one such component, say $J$. By the choice of $H$, if $|V(J)|\ge2r-2$, then $|V(J)|-e(J)\ge r-1$, contrary to the inequality above. Thus $|V(J)|\le2r-3$. Jackson's theorem again implies $e(J)\le r-1$. Since $m=e(J)+d$, we obtain $n\le m+r-2\le3r-4$.
	
	We now show that $n\ge3r-4$. For this purpose we apply the cycle arguments of Kostochka, Luo and Zirlin~\cite[Theorem~1.6]{KLZ}. Let $C=y_1x_1\cdots y_\ell x_\ell y_1$ be a longest cycle in the incidence graph, where the $x_i$ are edge nodes and the $y_i$ are vertex nodes. Among all choices of $C$ and an edge node $x$ outside $C$, choose a pair that maximizes $t=|N(x)\cap V(C)|$. Such a pair exists since $\ell\le r-1<m$. (The neighborhood $N(x)$ here is in the incidence graph.)
	
	If $t\le1$, Cases~1.1 and~1.2 in the proof of Theorem~1.6 in~\cite{KLZ} imply that there exist distinct edge nodes $x_i,x_j$ of $C$ satisfying
	\[
	\begin{aligned}
		|N(x_i)\cap V(C)|+|N(x_j)\cap V(C)|&\le\ell+2,\\
		(N(x_i)\cap N(x_j))\setminus V(C)&=\varnothing,\\
		|(N(x)\cap(N(x_i)\cup N(x_j)))\setminus V(C)|&\le2-t.
	\end{aligned}
	\]
	These conclusions are obtained there from two paths joining $x$ to distinct vertices of $C$, with disjoint interiors outside $C$, chosen to maximize the number of ends in the vertex part. The arguments use only $2$-connectivity, the choice of $(C,x)$ and the existence of the three edge nodes $x,x_i,x_j$; in particular, they hold even though $m>r$ here. Since all edge nodes have degree $r$, counting the $\ell$ vertex nodes on $C$ and the neighbors outside $C$ of $x,x_i,x_j$ yields $n\ge\ell+3r-(\ell+2+t)-(2-t)=3r-4$.
	
	If $2\le t<\ell$, consider the bipartite graph with the same vertex part as the incidence graph of $H$ and with edge part $\{x,x_1,\ldots,x_\ell\}$. In this graph $(C,x)$ still has the required maximality property, every edge node has degree $r$ and $\ell+1\le r$. By Lemma~2.6 in~\cite{KLZ}, we have $n\ge3r-4$.
	
	If $t=\ell$, we show that the incidence graph is not $2$-connected. Since $r>\ell$, there is a neighbor $y$ of $x_1$ outside $C$. In the incidence graph with $x_1$ removed, take a shortest path $P$ from $y$ to $C-x_1$. If $x$ lies on $P$, replace the segment $y_1x_1y_2$ of $C$ by $y_1x_1yPxy_2$, where $yPx$ is the subpath of $P$ from $y$ to $x$. This gives a longer cycle. We may therefore assume that $x$ does not lie on $P$. If $P$ ends at $y_1$ or $y_2$, replace the same segment of $C$ by the path using $x_1,y,P$ to obtain a longer cycle. Otherwise, $P$ ends at $y_j$ or $x_j$, where $2\le j\le\ell$. Starting at $y_1$, follow $x_1,y,P$ to its end (and then to $y_j$ if its end is $x_j$), follow $C$ backwards from $y_j$ to $y_2$, use $x$ to reach $y_{j+1}$, and follow $C$ forwards to $y_1$. Here $y_{\ell+1}=y_1$. This cycle contains all $y_1,\ldots,y_\ell$ and at least one more vertex, namely $y$, a contradiction. In each case the constructed cycle has no repeated node, since the interior of $P$ avoids $C$, and in the last case $P$ avoids $x$ as well. Thus $t=\ell$ is impossible.
	
	We conclude that $n=3r-4$. Since $n-r+2\le m\le2r-2$, it follows that $m=2r-2$, $d=r-1$ and $e(J)=r-1$. Let $A=V(J)$ and $B=V(H)\setminus A$. By the definition of $J$, $|A|=2r-4-z$ and $|B|=r+z$. Every edge $f$ outside $J$ has at least $3+z$ vertices in $B$: otherwise the $r$ edges of $E(J)\cup\{f\}$ lie on at most $2r-2$ vertices, and Jackson's theorem gives a cycle of length $r$.
	
	Recall that every vertex in $J$ is an end of a Berge path of length $r-1$ in $J$. Thus there is no Berge path using three edges outside $J$ and passing from a vertex in $A$ through three distinct vertices in $B$, for it would extend such a path in $J$ to length $r+2$.
	
	Consider an edge $e$ outside $J$ that meets $A$, and another edge $f$ containing a vertex $x\in e\cap B$. Necessarily $f$ is also outside $J$. For every $y\in(f\cap B)\setminus\{x\}$, if there is an edge $g\notin\{e,f\}$ containing $y$, then $g$ is outside $J$. Take $a\in e\cap A$ and $w\in(g\cap B)\setminus\{x,y\}$, the latter existing since $|g\cap B|\ge3+z$. We obtain the forbidden path $a,e,x,f,y,g,w$. Since the minimum degree of $H$ is at least two, $y$ belongs to both $e$ and $f$ and to no other edge. Applying the same argument with $x$ and $y$ exchanged shows that the same conclusion holds for $x$. In particular $f\cap B\subseteq e\cap B$. As $e$ meets $A$, so does $f$, and exchanging $e$ and $f$ yields $f\cap B=e\cap B$.
	
	Consider the bipartite graph of incidences between $B$ and the $r-1$ edge nodes outside $J$. Each component contains the node of an edge meeting $A$, since otherwise it would form a component of the incidence graph of $H$ disjoint from $A$. For such an edge $e$, choose any $x\in e\cap B$. The minimum degree at $x$ gives another edge $f$ as in the preceding paragraph. As every vertex in $e\cap B=f\cap B$ lies in exactly these two edges, this component has precisely two edge nodes and at least $3+z$ vertex nodes. Consequently,
	\[
	|B|\ge\frac{(r-1)(3+z)}2=r+z+\frac{(r-3)(1+z)}2>r+z=|B|,
	\]
	a contradiction. This proves Case~1.
	
	\medskip
	\noindent\textbf{Case 2.} The circumference is $r$ and $k=r+2$.
	
	Suppose that $m>\max\{r+2,n-r+1\}$. Let $C$ be a Berge cycle of length $r$ with the maximum number of defining edges contained in $U=V(C)$. If $U\in E(H)$, it is a defining edge of $C$: otherwise it could replace any defining edge, increasing this number. In particular, at most one defining edge is contained in $U$. Let $f_1,\ldots,f_a$ be the nondefining edges of $C$, where $a=m-r\ge3$. Write $X_i=f_i\setminus U$ and $q=n-r$. Since $m\ge n-r+2$, we have $q\le r+a-2$. Also, each $X_i$ is nonempty.
	
	We first show that $X_1,\ldots,X_a$ are pairwise disjoint, using cycle exchanges as in~\cite[proof of Claim~5.1]{LL}. Suppose that $x\in X_i\cap X_j$ for some distinct $i,j$, and that at least one of $f_i,f_j$ meets $U$. We may assume that $|f_i\cap U|\ge|f_j\cap U|$. Take $v\in f_i\cap U$. If there is $y\in X_j\setminus\{x\}$, then one of the two defining edges of $C$ incident with $v$, say $g$, contains a point $w$ outside $U$. Let $u$ be the other vertex of the defining pair of $g$. If $w=x$, then replacing $u,g,v$ by $u,g,x,f_i,v$ on $C$ yields a longer cycle. If $w\ne x$, start at $w$, use $g$ to reach $u$, follow $C-g$ to $v$, and append the sequence $v,f_i,x,f_j,y$. This is either a Berge path of order $r+3$ (if $w\ne y$) or a Berge cycle of length $r+2$ (if $w=y$), both impossible. If $X_j=\{x\}$, then $X_i=\{x\}$ since $|X_i|\le|X_j|$. The two sets $f_i\cap U$ and $f_j\cap U$ have size $r-1$. As $2(r-1)>r$, in any fixed orientation of $C$ some vertex in $f_i\cap U$ is followed by a vertex in $f_j\cap U$. Replacing the defining edge between them by the two edges $f_i,f_j$ through $x$ yields a longer cycle. Hence any two nondefining edges with a common vertex outside $U$ are both disjoint from $U$.
	
	We claim that each edge $f_i$ disjoint from $U$ contains at most one vertex belonging to some other $X_j$. Otherwise, take a shortest incidence path $P$ from the vertex set of $f_i$ to the nodes of $C$. Its first vertex $w$ is the only vertex of $f_i$ on $P$, and $P$ does not use the node $f_i$. Choose a vertex $x\in f_i\setminus\{w\}$ belonging to another $X_j$. If $P$ contains at least two outside vertices, extend it at $w$ by $f_i,x$ and at its other end by opening $C$ as in Section~\ref{sec:prelim}. This gives a Berge path containing all $r$ vertices of $U$ and at least three vertices outside $U$. If $P$ contains only one outside vertex and ends at a vertex of $U$, then $P$ uses a nondefining edge of $C$ meeting both $f_i$ and $U$. This was ruled out above. The only remaining case is that $P$ is the incidence $w,g$ for some defining edge $g$ of $C$. Choose a nondefining edge $f_j$ containing $x$. Since $f_j$ is disjoint from $U$, choose $y\in f_j\setminus\{w,x\}$. The sequence $y,f_j,x,f_i,w,g$, followed by one end of the defining pair of $g$ and all other defining edges of $C$, gives a Berge path of order $r+3$. This proves the claim.
	
	If a vertex belongs to $s\ge2$ of the $X_i$, then by the claim the corresponding edges are disjoint from $U$, intersect pairwise exactly in this vertex, and meet none of the other $X_i$. Their union has $1+s(r-1)$ vertices. The remaining outside parts are either disjoint single parts or groups of the same type, each using at least as many vertices as the number of parts in the group. Thus $q\ge a+1+s(r-2)\ge a+r$, contrary to $q\le r+a-2$. Therefore the $X_i$ are disjoint.
	
	Let $B_i=U\setminus f_i$ and $s_i=|B_i|=|X_i|$. Since the outside parts are nonempty and disjoint, $s_i+(a-1)\le q\le r+a-2$, so $s_i\le r-1$. Let $W$ be the set of vertices outside $U\cup X_1\cup\cdots\cup X_a$, and orient $C$. If a defining edge of $C$ meets $X_i$, both ends of its defining pair belong to $B_i$; otherwise we could insert $f_i$ and the common outside vertex into $C$ next to the end in $f_i\cap U$.
	
	We shall also use the following fact: if two defining edges share a vertex $z$ outside $U$, their defining pairs cannot both have their first vertices in $U\setminus B_i$. Indeed, remove the two defining pairs from the cyclic order. The two remaining paths each join the final vertex of one removed pair to the first vertex of the other. Join the two first vertices using $f_i$ and join the two final vertices through $z$ using the two removed edges. The resulting Berge cycle includes all of $U$ and $z$, even if one of the two remaining paths has no edges. Its defining edges are distinct, since $f_i$ is not a defining edge of $C$. This contradicts the choice of $C$. Reversing the orientation gives the same conclusion for the final vertices of the defining pairs.
	
	Suppose first that some $X_i=\{z\}$. By the defining-pair restriction, no defining edge meets this singleton, since $|B_i|=1$. We show that no defining edge meets any $X_j$. Otherwise a defining edge $g$ meets $X_j$ at $x$, where $j\ne i$. As just proved, $|X_j|\ge2$; take $y\in X_j\setminus\{x\}$. At least one of the two defining vertices of $g$, say $v$, lies in $f_i$, since $|B_i|=1$. Start from $z$ through $f_i$ to $v$, follow $C-g$ to the other defining vertex of $g$, and then use $g,x,f_j,y$. Since the outside parts are pairwise disjoint, this is a Berge path of order $r+3$, a contradiction.
	
	Hence every defining edge not contained in $U$ meets $W$. By the preceding fact applied to both orientations of $C$, the only pair of defining edges that can share a vertex outside $U$ consists of the two edges incident with the unique vertex $b$ of $B_i$. If these two edges, say $g_1,g_2$, share a vertex $w$ outside $U$ and $U$ itself is a defining edge, replace the defining edge $U$ by $f_i$ (its defining pair avoids $b$). The new cycle has the same defining vertex set. If $u,g_1,b,g_2,v$ is its segment containing $b$, replace that segment by $u,g_1,w,g_2,b,U,v$. This gives a longer cycle. It follows that if $U$ is a defining edge, the other $r-1$ edges have disjoint nonempty parts in $W$. If $U$ is not a defining edge, there are $r$ edges, all with nonempty parts in $W$, and at most one pair of these parts intersects. Both possibilities yield $|W|\ge r-1$. Consequently $q\ge a+r-1$, a contradiction.
	
	We may therefore assume that $s_i\ge2$ for all $i$. Fix $i$. Since at most one defining edge lies in $U$, at least $r-s_i-1$ defining edges not contained in $U$ have the first vertex of their defining pair outside $B_i$. Such an edge does not meet $X_i$. If it meets $X_j$ for some $j\ne i$, both ends of its defining pair belong to $B_j$. As $B_j$ is a proper subset of $U$, at most $s_j-1$ defining pairs of $C$ have both ends in $B_j$. Every vertex in $W$ belongs to at most one of the counted edges, by the preceding fact. Since every counted edge meets either $W$ or some $X_j$ with $j\ne i$, we obtain
	\[
	r-s_i-1\le\sum_{j\ne i}(s_j-1)+|W|=q-s_i-a+1\le r-s_i-1.
	\]
	All inequalities are equalities, for every $i$ and for both orientations of $C$. For each $j\ne i$, equality implies that there are $s_j-1$ defining pairs inside $B_j$, all having their first vertex outside $B_i$. By reversing the orientation, their final vertices also lie outside $B_i$. Since $B_j$ is a proper subset of the cycle and contains exactly $s_j-1$ defining pairs, its vertices occur consecutively on the cycle. As $s_j\ge2$, every vertex in $B_j$ is on one of these pairs. Thus $B_i\cap B_j=\varnothing$.
	
	There is a vertex $z\in W$ occurring in at least two defining edges: otherwise, counting all defining edges not contained in $U$ as before would give at most $\sum_j(s_j-1)+|W|=q-a\le r-2$, whereas there are at least $r-1$. Let $b\ge2$ be the number of defining edges containing $z$. By equality in the count for each $i$, exactly one of these edges has the first vertex of its defining pair outside $B_i$. The other $b-1$ first vertices belong to $B_i$. Since the $B_i$ are disjoint, we have $a(b-1)\le b$, which is impossible for $a\ge3$ and $b\ge2$. This proves Case~2.
	
	\medskip
	\noindent\textbf{Case 3.} The circumference is $k-1$.
	
	Let $C$ be a Berge cycle of length $k-1$ with the maximum number of defining edges in $H[U]$, where $U=V(C)$. We use the notation of Lemma~\ref{lem:external}.
	
	For $k=r+1$, we have $|U|=r$ and $e(H[U])\le1$. By Lemma~\ref{lem:external}, any nondefining edge meeting $V(H)\setminus U$ would require two defining edges of $C$ in $H[U]$, which is impossible. Therefore a nondefining edge can only be $U$ itself. Replacing any defining edge by $U$ would contradict our choice of $C$. Thus $m=r$.
	
	Let $k=r+2$ and suppose that $m>\max\{r+2,n-r+1\}$. We first show that $e(H[U])\ge r$. Suppose instead that $e(H[U])<r$. Every edge of $H[U]$ is then a defining edge of $C$. Indeed, any unused edge of $H[U]$ is missing exactly one vertex of the $(r+1)$-set $U$. By our choice of $C$, this vertex is an end of every defining pair whose edge is not contained in $U$; otherwise we could replace that edge by the unused edge. At most two such pairs have this end, so at least $r-1$ defining edges lie in $H[U]$. Including the unused edge, $e(H[U])\ge r$, a contradiction. Hence there are $p=|E(C)\setminus E(H[U])|\ge2$ external defining edges, and all $a=m-r-1\ge2$ nondefining edges $f_i$ meet $V(H)\setminus U$.
	
	By Lemma~\ref{lem:external} the outside parts $X_i$ are disjoint, and for all $i\ne j$ we have
	$|X_i|+|X_j|=2r-|T_i|-|T_j|\ge r-1+p\ge r+1$.
	Summing over all pairs and dividing by $a-1$, we obtain
	\[
	n-r-1\ge\sum_{i=1}^a|X_i|\ge \frac{a(r+1)}2\ge r+a-1.
	\]
	The last inequality is equivalent to $(a-2)(r-1)\ge0$. Thus $m=r+1+a\le n-r+1$, a contradiction. This proves $e(H[U])\ge r$.
	
	Each vertex of $U$ is omitted by at most one edge of $H[U]$, so $\delta(H[U])\ge e(H[U])-1\ge r-1$. Since $r\ge5$ and $r>(r+1)/2\ge3$, Lemma~\ref{lem:klm} shows that $H[U]$ is Hamilton-connected. By Lemma~\ref{lem:outside} with $Q=U$, if exactly one edge is outside $H[U]$, then $m\le\binom{r+1}{r}+1=r+2$. Otherwise, let $s\ge2$ be the number of these edges. Then $n-r-1=s(r-1)$ and, since $s(r-2)\ge r-1$,
	\[
	m\le r+1+s\le s(r-1)+2=n-r+1.
	\]
	In both cases we obtain a contradiction. This completes the proof of Theorem~\ref{thm:transition}.
	
	\section{Paths of length at least \texorpdfstring{$r+3$}{r+3}}\label{sec:long}
	
	In this section we prove Theorem~\ref{thm:long}. Let $k\ge r+3$ and $n\ge k+1$.
	
	First we give the constructions. For $k\ge2r+1$, let $a=\lfloor(k-1)/2\rfloor$, $b=k-a$, and choose $A\subset Q$ with $|A|=a$ and $|Q|=b$. Take all $r$-subsets of $Q$ and all edges consisting of one vertex outside $Q$ and $r-1$ vertices of $A$. Let $P$ be a path in the shadow of this hypergraph. Deleting the vertices of $A$ from $P$ leaves at most $a+1$ subpaths. Each vertex outside $Q$ forms a subpath on one vertex, since all its neighbors belong to $A$. As $1\le b-a\le2$, the $a+1$ subpaths have at most $a+1+(b-a-1)$ vertices in total. Hence $|V(P)|\le a+b=k$, and the hypergraph contains no $\BP_k$.
	
	For $r+3\le k\le2r$, it suffices to consider the second and third terms of~\eqref{eq:long}. Indeed, the first term is at most one if $k\le2r-2$, is $n-r+1$ if $k=2r-1$, and is $n$ if $k=2r$. Since $k-2\ge r+1$, we have $\binom{k-2}{r}\ge k-2$, so the second term is at least $n$.
	
	For the second term, take all $r$-subsets of a $(k-2)$-set $Q$ and, for each $x\notin Q$, add one edge consisting of $x$ and some $r-1$ vertices in $Q$. Each vertex outside $Q$ has degree one and thus can occur only as an end vertex of a Berge path. Consequently, every Berge path has at most $|Q|+2=k$ defining vertices.
	
	For $k+1\le n\le k+r-2$, take all $r$-subsets of a $(k-1)$-set $Q$ and add one edge containing all the $n-k+1$ vertices outside $Q$ and $r-(n-k+1)\ge1$ vertices of $Q$. For the third term of~\eqref{eq:long}, take the complete $r$-graph on $Q$, partition the vertices outside $Q$ into $(r-1)$-sets, and add each such set together with the same vertex of $Q$ as an edge. In both cases, every vertex outside $Q$ has degree one. If both end vertices of a Berge path lie outside $Q$, their incident edges must be used. In the first construction these are the same edge, so the path has length one. In the second construction, if they are distinct, they both meet $Q$ only in the same vertex, and the path has length two. All other paths have at most $|Q|+1=k$ defining vertices. These constructions are connected.
	
	For the upper bound, let $H$ be a connected $\BP_k$-free $r$-graph of order $n$, and let $c=k-1$, $q=n-c$, and $L=\binom{c-1}{r}+q+1$. If $2\le q\le r-1$, suppose $e(H)\ge\binom cr+1$. As $c-1\ge r+1$, we have $\binom{c-1}{r-1}\ge\binom{r+1}{r-1}>q$, and hence $e(H)>L$. If $q\ge r$, suppose $e(H)$ exceeds the right side of~\eqref{eq:long}. Since its second term is $L$, we again have $e(H)>L$. By Lemma~\ref{lem:circ}, every Berge cycle in $H$ has length at most $c$.
	
	We will find a $c$-set $Q$ such that $H[Q]$ is Hamilton-connected. By Lemma~\ref{lem:outside}, either there is one edge outside $H[Q]$ containing all $q$ vertices outside $Q$, or the edges outside $H[Q]$ consist of pairwise disjoint $(r-1)$-sets together with a common vertex of $Q$. If $q\ge r$, the first case cannot occur, so $(r-1)\mid q$ and $e(H)\le\binom cr+q/(r-1)$, a contradiction. If $q\le r-1$, two disjoint $(r-1)$-sets outside $Q$ cannot exist, and hence $e(H)\le\binom cr+1$. Equality implies that $H[Q]$ is complete and that the only other edge contains every vertex outside $Q$. This determines the hypergraph up to isomorphism.
	
	A linear forest is a graph whose components are paths (including isolated vertices). We say that a graph $J$ is $\ell$-Hamiltonian if, for every linear forest $D$ on $V(J)$ with $\ell$ edges, there is a Hamilton cycle of $J\cup D$ containing every edge of $D$. The following is a consequence of two theorems of P\'osa and Kronk.
	
	\begin{lemma}[P\'osa and Kronk~{\cite[Theorems~1 and~6]{FKLP19}}]\label{lem:posa}
		Let $J$ be a graph of order $N\ge3$ and let $1\le\ell\le N-2$. If $d_J(u)+d_J(v)\ge N+\ell$ for every nonadjacent pair $u,v$, then $J$ is $\ell$-Hamiltonian. If $\ell\le N-3$ and $J$ is not $\ell$-Hamiltonian, then there is an integer $a$ with $\ell<a\le\lfloor(N+\ell-1)/2\rfloor$ such that at least $a-\ell$ vertices have degree at most $a$.
	\end{lemma}
	
	In the cited theorems a prescribed forest $D$ is a subgraph of the given graph. Applying them to $J\cup D$ gives the stated version: adding $D$ preserves the degree-sum condition, and an upper bound on a vertex degree in $J\cup D$ also holds in $J$. In condition~(6.2) of~\cite[Theorem~6]{FKLP19}, we may take $a=\lfloor(N+\ell-1)/2\rfloor$, since $\ell\le N-3$.
	
	\begin{claim}\label{cl:extend}
		Suppose $|S|=c-1$ and a family of edges in $H[S]$ has a $2$-Hamiltonian shadow on $S$. If every linear forest of this shadow lifts to the family, then $H$ has a Hamilton-connected induced subhypergraph of order $c$.
	\end{claim}
	
	\begin{proof}
		First we show that $H[S]$ is Hamilton-connected. Let $u,v$ be distinct vertices of $S$. The shadow has an edge other than $uv$: a Hamilton cycle through any prescribed two-edge forest has at least $|S|-2\ge2$ edges in the shadow. Prescribe $uv$ and such an edge. They form a linear forest. By the $2$-Hamiltonian property, there is a Hamilton cycle through both pairs in the shadow with $uv$ added. After deleting $uv$, every edge of the resulting Hamilton path is in the shadow. By the assumption, this path lifts to $H[S]$.
		
		Let $X=V(H)\setminus S$. We show that there are two distinct edges whose intersections with $X$ are the same singleton. Observe that for distinct $a,b\in S$ and distinct $x,y,z\in X$, a three-edge Berge path with defining vertices $a,x,y,z$ or $a,x,y,b$ is forbidden. Its edges all lie outside $H[S]$. In the first case, adding a Hamilton path of $H[S]$ ending at $a$ gives a Berge path of order $(c-1)+3=c+2$. In the second, a Hamilton path of $H[S]$ from $b$ to $a$ completes a Berge cycle of length $(c-1)+2=c+1$, contrary to Lemma~\ref{lem:circ}.
		
		Since $e(H)>\binom{c-1}{r}+|X|$, there are more than $|X|$ edges outside $H[S]$. Choose an inclusion-minimal family $\mathcal F$ of these edges with $|\mathcal F|>|U|$, where $U=\bigcup_{e\in\mathcal F}(e\cap X)$. Removing any member of $\mathcal F$ leaves at most $|U|$ edges; hence $|\mathcal F|=|U|+1$. If some $x\in U$ belongs to just one member, deleting that member leaves $|U|$ edges whose union outside $S$ has size at most $|U|-1$, contrary to minimality. Thus every vertex in $U$ is in at least two members.
		
		Some member of $\mathcal F$ meets $S$. Otherwise every member is contained in $U$. Choose a shortest Berge path from a vertex in $S$ to a vertex in $U$. This path has no internal vertex in $S\cup U$ and uses no edge of $\mathcal F$. Let $x$ be its end vertex in $U$. Choose an edge of $\mathcal F$ through $x$ to reach a second vertex $y\in U$, and then another edge of $\mathcal F$ through $y$ to reach $z\in U\setminus\{x,y\}$, which exists since $r\ge3$. The resulting path starts in $S$ and has at least three vertices in $X$ after its first vertex. Its first three edges form a forbidden path of the first type above.
		
		Choose $e_0\in\mathcal F$ with $|e_0\cap S|$ maximum. For every subfamily of $\mathcal F\setminus\{e_0\}$, minimality of $\mathcal F$ implies that the union outside $S$ has size at least the number of its members. By Hall's theorem these edges can be matched bijectively to $U$, where each edge is matched to a vertex it contains. Denote by $e_x$ the edge matched to $x\in U$. Suppose first that $e_x\cap X=\{x\}$ for every $x\in e_0\cap X$. If $e_0\cap X=\{x\}$, the edges $e_0,e_x$ satisfy the assertion. Otherwise choose distinct $x,y\in e_0\cap X$. As $|e_x\cap S|=|e_y\cap S|=r-1\ge2$, there are distinct $a\in e_x\cap S$ and $b\in e_y\cap S$. The path $a,e_x,x,e_0,y,e_y,b$ is forbidden.
		
		We may therefore choose $x\in e_0\cap X$ and $y\in(e_x\cap X)\setminus\{x\}$. For any $a\in e_0\cap S$, the path $a,e_0,x,e_x,y$ cannot be extended through $e_y$ to a third vertex in $X$. Thus $e_y\cap X\subseteq\{x,y\}$, and $e_y\cap S\ne\varnothing$ since $r\ge3$. Moreover, if $b\in e_y\cap S$ and $b\ne a$, the path $a,e_0,x,e_x,y,e_y,b$ is forbidden. Since $a$ was arbitrary, we must have $e_0\cap S=e_y\cap S=\{a\}$. It follows that $r=3$ and $e_y=\{a,x,y\}$. By simplicity, the third vertex of $e_x$ is either $z\in X\setminus\{x,y\}$ or $b\in S\setminus\{a\}$. Accordingly, $a,e_0,x,e_y,y,e_x,z$ or $b,e_x,y,e_y,x,e_0,a$ is forbidden. This proves the assertion.
		
		Let $e,f$ be distinct edges with the common outside part $\{z\}$. It remains to show that $H[S\cup\{z\}]$ is Hamilton-connected. For any $u\in S$, choose $a\in(e\cap S)\setminus\{u\}$, which is possible since $r-1\ge2$. Append a Hamilton path from $a$ to $u$ in $H[S]$ to the path $z,e,a$. For distinct $u,v\in S$, we may choose $a\in e\cap S$ and $b\in f\cap S$ with $a\ne b$ and $ab\ne uv$. Indeed, $e\cap S$ and $f\cap S$ are distinct sets of size $r-1\ge2$, so they cannot have just one possible pair of distinct representatives. Prescribe $uv$ and $ab$ in a Hamilton cycle of the shadow with these pairs added. Deleting both pairs leaves a linear forest in the shadow, which lifts to $H[S]$. Replacing the pair $ab$ by $a,e,z,f,b$ gives a Hamilton path from $u$ to $v$ in $H[S\cup\{z\}]$.
	\end{proof}
	
	We first consider $r+3\le k\le2r$.
	
	\begin{lemma}[Li and Luo~{\cite[Corollary~2.5]{LL}}]\label{lem:block-tree}
		Let $b\ge d\ge2$. If a hypergraph on $b$ vertices has at least $b-1$ edges, each of size at least $d$, then it has a Berge cycle of length at least $d$ or is a $(d,d-1)$-block tree. Multiple edges are allowed. In the latter case each block has $d$ vertices and $d-1$ copies of the same edge, the blocks are joined at cut vertices in a tree, and the hypergraph has exactly $b-1$ edges.
	\end{lemma}
	
	We show that a longest Berge cycle of $H$ has length $c$. Since $c-1\ge r+1$, we have $L\ge c-1+q+1=n$. By Lemma~\ref{lem:block-tree}, $H$ contains a Berge cycle of length at least $r$: the alternative would have just $n-1<e(H)$ edges. Among the longest Berge cycles, choose $C$ to maximize the number of its defining edges contained in its defining vertex set $R$. Let $\ell=|R|$ and suppose $r\le\ell\le c-1$.
	
	For each edge $e$ outside $E(C)\cup E(H[R])$, consider $e\setminus R$, called its trace. These traces are counted with multiplicity. We use two results of Li and Luo~\cite[Claims~3.1 and~3.3]{LL}: 
	\[
	|E(C)\cup E(H[R])|\le\max\{\ell,\tbinom{\ell}{r}\},
	\]
	and each component of the incidence graph of the traces has at most one trace of size one (here $r-1\ge\ell/2$). Both results apply to our choice of $C$ in a hypergraph without a Berge path of order $k+1$.
	
	For $i\ge r$, $\max\{i,\binom{i}{r}\}-i$ is nondecreasing: it is zero for $i=r,r+1$, and $\binom{i+1}{r}-\binom{i}{r}=\binom{i}{r-1}\ge1$. Therefore, if each component has at most as many traces as vertices outside $R$, then
	\[
	e(H)\le n-\ell+\max\{\ell,\tbinom{\ell}{r}\}
	\le n-(c-1)+\binom{c-1}{r}=L,
	\]
	a contradiction. Thus there is a component on a vertex set $B_1$ with at least $|B_1|+1$ traces. Delete its trace of size one, if any. Among the nonempty subsets of $B_1$ containing at least as many remaining traces as vertices, choose an inclusion-minimal one, say $B$. Let $J$ consist of all the remaining traces contained in $B$. By this choice, $e(J)\ge |B|$, whereas any proper nonempty subset $B'$ of $B$ contains at most $|B'|-1$ traces.
	
	We claim that the incidence graph of $J$ is $2$-connected. If it is disconnected, its components partition $B$ into at least two nonempty vertex sets, and summing the bounds just obtained yields $e(J)\le |B|-2$. If a vertex of $B$ is a cut vertex, add that vertex back to the vertex set of each component after its deletion. Each resulting set is a proper nonempty subset of $B$, since every trace has size at least two. These sets meet pairwise in the cut vertex, so summing their bounds yields $e(J)\le |B|-1$. If a trace node is a cut vertex, its deletion leaves components whose vertex sets partition $B$ into at least two nonempty sets. The other traces then number at most $|B|-2$, giving $e(J)\le |B|-1$. Each bound contradicts $e(J)\ge |B|$.
	
	We now use the cycle joins of~\cite[Claims~3.4 and~3.6--3.8]{LL}. An edge of $J$ and its original edge are denoted by the same letter. A path between two distinct edge nodes of $J$ with $s$ vertex nodes gives a Berge path with $s+1$ edges between any two distinct points of their intersections with $R$. All $s$ internal vertices lie outside $R$, and none of its edges defines $C$. Hence the two points have cyclic distance at least $s+1$ on $C$, since otherwise replacing a shorter arc by this path lengthens $C$. If $C'$ is a Berge cycle of length $\ell'$ in $J$, its defining vertices and edges are disjoint from those of $C$. By the cycle join in Section~\ref{sec:prelim}, $H$ has a Berge path of order at least $\ell+\ell'$, and thus $\ell+\ell'\le k\le2r$.
	
	Choose an edge $f$ of $J$ with $|f\cap R|$ maximum, and let $a$ be the second-largest size of an intersection with $R$. The second-largest size exists because $e(J)\ge |B|\ge2$. We first show that $f$ meets $R$. Otherwise all edges of $J$ are distinct $r$-sets contained in $B$. By Lemma~\ref{lem:block-tree} and $e(J)\ge|B|$, there is a cycle $C'$ of length $\ell'\ge r$. Since $\ell\ge r$ and $\ell+\ell'\le2r$, we have $\ell=\ell'=r$. A shortest incidence path joining the defining nodes of $C'$ and $C$ has no internal vertex node, since the join would otherwise have at least $2r+1$ defining vertices. Thus it starts at a defining vertex $u$ of $C'$: all neighbors of a defining edge node of $C'$ belong to $B$ and cannot be defining vertices of $C$. At least one of the two defining edges of $C'$ at $u$ contains a vertex outside $V(C')$, as only one $r$-set is contained in $V(C')$. Starting at this extra vertex, use that edge to reach its other defining vertex and follow the rest of $C'$ to $u$. Continuing through the connector and a spanning path of $C$ yields a Berge path of order $2r+1$, a contradiction.
	
	If $v\in f\cap R$, neither defining edge of $C$ at $v$ meets $B$. Indeed, if such an edge contains $x\in B$, take an incidence path in $J$ from $f$ to $x$. Starting at $v$, following this path and finally using the defining edge of $C$ from $x$ to the neighbor of $v$ on $C$ replaces one defining edge by at least two and lengthens $C$.
	
	We also use the following join. Let $C'$ be a Berge cycle in $J-f$. A shortest incidence path in $J$ from its defining nodes to $f$, followed by an incidence from $f$ to $v\in f\cap R$, joins a spanning Berge path of $C'$ to $v$. If the shortest incidence path starts at a defining edge node of $C'$, open $C'$ at this edge and use that edge as the first edge of the connector. If it starts at a defining vertex, open $C'$ at that vertex. Thus an internal vertex node outside $V(C')$ adds a new defining vertex to the join. If there is no such vertex node, the shortest incidence path consists of the single incidence from some $u\in V(C')$ to $f$.
	
	Next we show that $J-f$ has a Berge cycle of length at least $r-a$. Since $J-f$ has at least $|B|-1$ traces, all of size at least $r-a$, and $r-a\ge2$, it suffices by Lemma~\ref{lem:block-tree} to exclude an $(r-a,r-a-1)$-block tree.
	
	Suppose first that $a=0$. All edges of $J-f$ are distinct $r$-sets, whereas an $(r,r-1)$-block tree has $r-1\ge2$ parallel edges in each block.
	
	Suppose $a\ge1$ and $r-a\ge3$, and let $W$ be the vertex set of a block of the tree. Its $r-a-1$ traces are parallel, and their original edges meet $R$ in distinct $a$-sets. Hence one of them, say $h$, satisfies $h\cap R\ne f\cap R$. Choose a shortest incidence path from $f$ to a vertex of $W$. This path meets $W$ only at its last vertex and uses none of the block edges. We can continue it through $r-a-1$ distinct vertices of $W$, using $r-a-2$ block edges different from $h$, and end at the edge node $h$. The path thus has at least $r-a-1$ vertex nodes. It follows from the cyclic distance condition above that any distinct vertices of $f\cap R$ and $h\cap R$ have distance at least $r-a$ on $C$. If $h\cap R\nsubseteq f\cap R$, Lemma~\ref{lem:spacing}, with the two intersections as its sets and $s=r-a-1$, yields $\ell\ge2a+2(r-a-1)=2r-2$. If $h\cap R\subsetneq f\cap R$, the $a$ vertices of $h\cap R$ together with a vertex of $(f\cap R)\setminus h$ are pairwise at distance at least $r-a$. Their consecutive arcs on $C$ have length at least $r-a$, so $\ell\ge(a+1)(r-a)\ge2r-2$, where the last inequality follows from $(a-1)(r-a-2)\ge0$. Now use the same shortest path from $f$ to $W$ and all $r-a-1$ parallel traces to form a path containing all $r-a$ vertices of $W$. Join this path to a spanning path of $C$ through $f$. Its order is at least $\ell+r-a\ge2r+1$, a contradiction.
	
	It remains to exclude a $(2,1)$-block tree when $r-a=2$. Since all traces of $J$ have size at least two and $|f\cap R|\ge a$, the trace of $f$ also has size two. Thus $J-f$ is a tree of pairs and $J$ is obtained by adding one pair. Since its incidence graph is $2$-connected, $J$ consists of a cycle, where two parallel traces form a cycle of length two. Every edge of this cycle meets $R$ in exactly $r-2$ vertices. Let $\ell'$ be its length.
	
	If $\ell'\ge3$, the longer incidence path between any two consecutive edge nodes of this cycle has $\ell'-1$ vertex nodes. If the two original edges have different intersections with $R$, Lemma~\ref{lem:spacing} yields $\ell\ge2(r-2)+2(\ell'-1)\ge2r$, a contradiction to $\ell\le c-1\le2r-2$. Hence every original edge has the same intersection with $R$. Every two different vertices of that intersection have cyclic distance at least $\ell'$ on $C$. This implies $(r-2)\ell'\le\ell$, also when $r-2=1$, since $\ell\ge r\ge3$ and $\ell+\ell'\le2r$. As $\ell'\ge3$ and $(r-1)\ell'\le\ell+\ell'\le2r$, it follows that $r=3$ and $\ell=\ell'=3$. Let $v$ be the common vertex in $R$. At least one of the two defining edges of $C$ at $v$ contains a vertex outside $R$, and by the preceding observation this vertex lies outside $B$. Delete one defining edge of the cycle in $J$ to obtain a spanning path and use the deleted edge to enter $C$ at $v$. Follow $C$ so that its edge containing the extra vertex is the last edge, using it to reach that vertex. The resulting path has order seven, a contradiction.
	
	If $\ell'=2$, write the two parallel traces as $\{u,v\}$, and denote their original edges by $h$ and $f$. Their intersections with $R$ are distinct $(r-2)$-sets. The segment $h,u,f$ and Lemma~\ref{lem:spacing} imply $\ell\ge2(r-2)+2=2r-2$, so $\ell=2r-2$. If $B_1\setminus\{u,v\}$ is nonempty, connectivity of the trace component provides a further trace $g$ meeting both $\{u,v\}$ and $B_1\setminus\{u,v\}$. Interchanging $u,v$ if necessary, choose $w\in g\setminus(R\cup\{u,v\})$ with $u\in g$. The segment $w,g,u,h,v,f$ joins a spanning path of $C$ through any vertex of $f\cap R$, giving order $\ell+3\ge k+1$. If $B_1=\{u,v\}$, there were at least three traces before the deletion. Since $J$ contains both pair traces and the component had at most one singleton trace, the extra trace is a singleton, say that of $g$ on $\{u\}$. The segment $g,u,h,v,f$ implies that distinct vertices in $g\cap R$ and $f\cap R$ have cyclic distance at least three. If $f\cap R\nsubseteq g\cap R$, Lemma~\ref{lem:spacing} gives $\ell\ge 2(r-2)+4=2r$. Otherwise the $r-2$ points in $f\cap R$ and one point of $(g\cap R)\setminus f$ are pairwise at distance at least three, so $\ell\ge3(r-1)>2r-2$. This excludes the block tree in all cases.
	
	By Lemma~\ref{lem:block-tree}, $J-f$ has a Berge cycle $C'$ of length $\ell'\ge r-a$. We show that $a\le1$. Suppose $a\ge2$. Among the incidence paths in $J$ from $f$ to a different edge meeting $R$ in at least $a$ vertices, choose a longest one and let $g$ be its last edge and $s$ its number of vertex nodes.
	
	We have $s\ge\lceil(\ell'+1)/2\rceil$. To see this, choose another edge meeting $R$ in at least $a$ vertices. By $2$-connectivity and Menger's theorem, there are two vertex-disjoint incidence paths from $f$ and this edge to distinct nodes of $C'$, meeting $C'$ only at their ends. (If one of the starting nodes belongs to $C'$, its path may have length zero.) If at least one end on $C'$ is a vertex node, the two arcs between the ends contain in total at least $\ell'+1$ vertex nodes counted with their ends, so the longer arc contains at least $\lceil(\ell'+1)/2\rceil$. If both ends are edge nodes, the two arcs contain in total $\ell'$ vertex nodes, and the path from $f$ contributes another vertex node outside $C'$, since $f$ is not a defining edge of $C'$. In either case joining the two paths along a suitable arc gives the desired bound on $s$.
	
	If $|(f\cap R)\cap(g\cap R)|\le a-1$, then Lemma~\ref{lem:spacing} yields $\ell\ge2a+2s\ge r+a+1$, contrary to $\ell+\ell'\le2r$ and $\ell'\ge r-a$. Thus the two intersections have at least $a$ common vertices, which are pairwise at cyclic distance at least $s+1$. Consequently, $\ell\ge a(s+1)$. If $r-a=2j$, we have $s\ge j+1$ and $a(s+1)\ge a(j+2)\ge2j+2a=r+a$. If $r-a=2j+1$ and $a\ge3$, then $j\ge1$ and $a(s+1)\ge a(j+2)\ge2j+2a+1=r+a$. In the remaining case $a=2$ and $r$ odd, the same estimate gives $\ell\ge r+1$. Since $\ell\le 2r-\ell'\le r+a$, it suffices to consider $\ell=r+a$ or $a=2$, $r$ odd, $\ell=r+1$.
	
	First suppose $\ell=r+a$. Then $\ell'=r-a$. A shortest join from $C'$ to $f$ has no extra vertex, since otherwise its continuation through $C$ yields a path of order $\ell+\ell'+1=2r+1$. Thus $f$ contains some $u\in V(C')$. Neither defining edge of $C'$ at $u$ contains any vertex of $B\setminus V(C')$: such a vertex could start a path through that edge, along the rest of $C'$ to $u$, then through $f$ and $C$, again giving order $2r+1$. As $|V(C')|=r-a$, both defining edges meet $R$ in at least $a$ vertices. From $f$ through $u$, the longer incidence route to either of these defining edges contains all $\ell'$ vertices of $C'$. Hence the choice of $s$ implies $s\ge r-a$ and $\ell\ge a(r-a+1)$. Comparing with $\ell=r+a$ yields $(a-1)(r-a-2)+a-2\le0$. Since $a\ge2$ and $r-a\ge2$, equality must hold, so $a=r-a=2$, $r=4$ and $\ell=6$. For each of the two defining edges of $C'$ at $u$, the longer route from $f$ implies cyclic distance at least three between distinct vertices of its intersection with $R$ and that of $f$. Each intersection has size two. On a six-cycle, two such two-sets must coincide and consist of opposite vertices: the unique vertex at distance at least three from a given vertex is its opposite. The two defining edges of $C'$ therefore have the same two vertices in $R$ and the same two in $B$, contrary to simplicity.
	
	Now suppose $a=2$, $r$ is odd and $\ell=r+1$. Let $j=(r-1)/2\ge2$. From $\ell\ge2(s+1)$ and $s\ge\lceil(\ell'+1)/2\rceil\ge j$, we obtain $s=j$. The intersections $f\cap R$ and $g\cap R$ both consist of the same pair of opposite vertices of $C$. Indeed, they have at least two common vertices at distance at least $j+1=\ell/2$, and any other vertex of either intersection would be at distance less than $j+1$ from one of them. Index $C$ as $v_0,v_1,\ldots,v_r$ cyclically so that this pair is $\{v_0,v_{j+1}\}$, and let $e_0$ be the defining edge joining $v_0,v_1$. If $e_0\subseteq R$, then $|R|=r+1$ implies that $e_0$ contains $v_i$ for some $i\in\{j+2,j+3\}$. Follow $C$ backward from $v_0$ to $v_i$, use $e_0$ to reach $v_1$, and follow $C$ forward to $v_{j+1}$. This path has $(r-i+2)+(j+1)\ge r$ defining vertices in $R$. Joining its end vertices by the path in $J$ from $f$ to $g$, which has $s=j$ internal vertices outside $R$, yields a cycle of length at least $r+j>r+1$, a contradiction. Thus $e_0$ contains a vertex outside $R$, which lies outside $B$ by the observation for $v_0\in f\cap R$.
	
	Open $C$ at $e_0$, starting at $v_0$, and use $e_0$ at the end to reach this extra vertex. Join $C'$ to $v_0$ through $f$. If $\ell'\ge r-1$, the resulting path has order at least $\ell+\ell'+1\ge2r+1$. If the join contains an extra vertex, the path has order at least $\ell+\ell'+2\ge2r+1$. Otherwise $\ell'=r-2$ and $f$ meets a defining vertex $u$ of $C'$. Each defining edge at $u$ meets $R$ in at most one vertex: otherwise the longer route from $f$ to this edge along $C'$ would give $s\ge r-2>j$. Since each such edge has size $r$ and $|V(C')|=r-2$, it contains a vertex of $B\setminus V(C')$. Start the path at this vertex, use that edge to enter $C'$, and follow the rest of $C'$ to $u$. Continuing through $f$ and the path from $v_0$ constructed above gives order $\ell+\ell'+2=2r+1$. This contradiction proves $a\le1$.
	
	To finish the proof that $\ell=c$, recall that $\ell'\ge r-a\ge r-1$, $\ell\ge r$ and $\ell+\ell'\le2r$. Thus $(\ell,\ell')$ is one of $(r,r),(r,r-1),(r+1,r-1)$. Choose $v\in f\cap R$. If $\ell=r$, one of the defining edges of $C$ at $v$ contains an extra vertex outside $R$, since at most one $r$-edge is contained in $R$. This extra vertex lies outside $B$. Open $C$ at that edge to obtain a spanning path starting at $v$ and extend it via the deleted edge to the extra vertex. Join $C'$ to $v$ through $f$. If $\ell'=r$ or the join has an extra vertex, the resulting path has at least $2r+1$ defining vertices. If $\ell=r+1$ and the join has an extra vertex, opening $C$ at $v$ gives a path of order at least $(r+1)+(r-1)+1=2r+1$.
	
	In all remaining cases, $\ell'=r-1$ and $f$ contains a defining vertex $u$ of $C'$. Neither defining edge of $C'$ at $u$ contains any vertex in $R\setminus\{v\}$. Otherwise, if such an edge contains $v'\in R\setminus\{v\}$, open $C'$ at that edge, enter at $u$ through $f$ from $v$, and leave through that edge to $v'$. The resulting path between $v,v'$ has $\ell'+1=r$ edges, whereas their cyclic distance on $C$ is at most $\lfloor(r+1)/2\rfloor<r$. Replacing the shorter arc of $C$ by this path lengthens $C$. Since the two defining edges of $C'$ at $u$ are distinct and $|V(C')\cup\{v\}|=r$, at least one of the two edges contains a vertex of $B\setminus V(C')$. Start a path there, use that edge to enter $C'$, and follow the rest of $C'$ to $u$. Continue through $f$ to $v$ and through all of $C$. If $\ell=r$, also use the extra vertex outside $B$ found above. In either case the order is at least $2r+1\ge k+1$, a contradiction. This proves that $\ell=c$.
	
	We next estimate the number of edges contained in $R$. Let $d=c-r$ and $m=e(H[R])$. Let $p$ be the number of defining edges of $C$ meeting $V(H)\setminus R$, and $b$ the number of all other edges not contained in $R$. For these $b$ edges, denote their parts outside and inside $R$ by $X_i$ and $T_i$, respectively. Thus $e(H)=m+p+b$. By Lemma~\ref{lem:external}, the $X_i$ are pairwise disjoint, each $T_i$ is nonempty and $p\le c-|T_i|-1=d+|X_i|-1$.
	
	If $b>0$, choose a smallest $X_i$. Since all $X_j$ are nonempty and pairwise disjoint, $|X_i|+b-1\le q$, so $p+b\le d+q$. If $b=0$, some edge in $H[R]$ is not used in $C$, since otherwise $e(H)=c\le n<L+1$. The complement in $R$ of such an edge has size $d$ and meets each external defining pair: if it did not, replacing that defining edge of $C$ by the unused edge in $R$ would increase the number of internal defining edges, contrary to our choice of $C$. Each of the $d$ vertices meets at most two defining pairs. Thus $p\le2d$. Since $q,d\ge2$, both upper bounds on $p+b$ are at most $q+2d-2$. Together with $e(H)\ge\binom{c-1}{r}+q+2$, this implies
	\begin{equation}\label{eq:inside}
		m\ge\binom{c-1}{r}+4-2d.
	\end{equation}
	
	We show that either $H[R]$ is Hamilton-connected or there is a $(c-1)$-set to which Claim~\ref{cl:extend} applies. Suppose first that $d\ge3$. If $\delta(H[R])\ge r-1$, then Lemma~\ref{lem:klm} applies, since $r+3\le c\le2r-1$. Otherwise delete a vertex of degree at most $r-2$ to obtain a set $S$ of order $c-1$. By~\eqref{eq:inside}, 
	\[
	\binom{c-1}{r}-e(H[S])\le (2d-4)+(r-2)=2c-r-6.
	\]
	For $r\ge5$, we have $\binom{c-3}{r-2}\ge2c-7$. Indeed, for $c=r+3$ the inequality is $\binom r2\ge2r-1$, and increasing $c$ by one increases the left side by $\binom{c-3}{r-3}\ge2$. Therefore every pair of vertices in $S$ belongs to at least $\binom{c-3}{r-2}-(2c-r-6)\ge r-1$ edges of $H[S]$. For any collection of pairs of a linear forest on $S$, each containing hyperedge contains at most $r-1$ of the pairs, since a forest on $r$ vertices has at most $r-1$ edges. Counting the incidences between the pairs and their containing hyperedges shows that the number of containing hyperedges is at least the number of pairs. By Hall's theorem every linear forest on $S$ lifts to $H[S]$.
	
	For $r<5$, the bounds $r+3\le c\le2r-1$ force $(r,c)=(4,7)$. At most four $4$-sets on $S$ are missing. Each pair is contained in at least $\binom42-4=2$ edges. Any two different pairs are contained in at least $2\binom42-\binom31-4=5$ edges in total, since their union has size at least three. A linear forest on $S$ has at most five edges. Thus every subfamily of its pairs satisfies Hall's condition, so every linear forest again lifts to $H[S]$. In both cases the shadow is complete, and hence is $2$-Hamiltonian by Lemma~\ref{lem:posa}. Claim~\ref{cl:extend} now yields the required $c$-set.
	
	It remains to consider $d=2$, i.e., $c=r+2$. Here $L=n$. We first show $m\ge r+2$. If $q\le r-1$, the bound $p+b\le q+2$ obtained above implies
	\[
	m\ge\binom{r+2}{r}+1-(q+2)
	\ge\binom{r+2}{2}-r\ge r+2.
	\]
	Suppose $q\ge r$. If $b=0$, then $p\le4\le q+1$. If $b=1$, then $p+b\le |X_1|+2\le r+1\le q+1$, since $T_1$ is nonempty. If $b\ge2$, Lemma~\ref{lem:external} implies $p\le c-|T_1|-|T_2|$. By the disjointness and nonemptiness of the $X_i$, $|X_1|+|X_2|+b-2\le q$, so
	\[
	p+b\le c-2r+|X_1|+|X_2|+b\le q+4-r\le q+1.
	\]
	Thus in every case $m\ge e(H)-(q+1)\ge n-q=r+2$.
	
	If $H[R]$ has a vertex of degree at most two, delete it to obtain an $(r+1)$-set $S$ with $e(H[S])\ge r$. Each edge of $H[S]$ omits a different vertex of $S$. Consequently, any single pair is contained in at least $r-2\ge1$ edges, and any two different pairs are contained in at least $r-1\ge2$ edges in total (their intersection contains at most one possible omitted vertex). As no vertex lies in all the edges of a linear forest with at least three edges, every edge of $H[S]$ contains some pair of any such forest. Since a forest on $S$ has at most $r$ edges, Hall's condition holds for each subfamily of its pairs. Thus every linear forest lifts and the shadow is complete. Claim~\ref{cl:extend} applies.
	
	Finally, suppose $\delta(H[R])\ge3$. For $r=3,4$, Lemma~\ref{lem:klm} implies that $H[R]$ is Hamilton-connected ($|R|=5,6$, respectively). Let $r\ge5$. Two distinct edges through any vertex contain together at least $r$ other vertices. Thus the shadow has minimum degree at least $r$. Since $2r\ge r+3=|R|+1$, Lemma~\ref{lem:posa} with $\ell=1$ yields a Hamilton cycle through any prescribed pair in the shadow with that pair added. After deleting the prescribed pair we obtain a Hamilton path of the shadow between its two vertices.
	
	We show that every such path lifts to $H[R]$. Since $|R|=r+2$, an $r$-edge of $H[R]$ misses all pairs in a prescribed subfamily of the path edges if and only if its complementary pair meets every edge of that subfamily. A single shadow pair has a containing edge by definition. For two adjacent pairs $ab,bc$, an edge of $H[R]$ through $b$ can miss both pairs only if it omits $a,c$. Therefore at least $d_{H[R]}(b)-1\ge2$ edges contain one of the pairs. For two disjoint pairs, there are at most four complementary pairs meeting both, so at least $m-4\ge2$ edges contain one of them.
	
	For three edges of a linear forest, there are at most three pairs of vertices meeting all three edges. Indeed, if the three edges are disjoint, no such pair exists. Otherwise two of them are adjacent, say $ab,bc$. A pair meeting both either consists of $a,c$ or contains $b$. The third edge avoids $b$, so in the latter case the second vertex is an end of the third edge. Hence for three or four edges of the forest at least $m-3\ge4$ hyperedges contain one of the pairs. Finally, since a pair of vertices meets at most four edges of a linear forest, every edge of $H[R]$ contains a pair of any collection of five or more edges of the path. In this case the number of containing hyperedges is $m\ge r+2>r+1$, which exceeds the length of the Hamilton path. Hall's theorem now implies that the Hamilton path lifts. Consequently, $H[R]$ is Hamilton-connected.
	
	The proof for $r+3\le k\le2r$ follows from Lemma~\ref{lem:outside}.
	
	We now consider the case $k\ge2r+1$.
	
	We use the method of distinct representative pairs of F\"uredi, Kostochka and Luo~\cite{FKL21}. Let $a_1,\ldots,a_s$ be distinct pairs and $h_1,\ldots,h_s$ be distinct edges of $H$ such that $a_i\subseteq h_i$ for $1\le i\le s$ and no $a_i$ is contained in an edge of $H-\{h_1,\ldots,h_s\}$. Choose such a system with $s$ as large as possible. Let $E_2=\{a_1,\ldots,a_s\}$, $\B=E(H)\setminus\{h_1,\ldots,h_s\}$, and let $G$ be the graph on $V(H)$ with edge set $E_2\cup\partial_2\B$.
	
	\begin{lemma}[F\"uredi, Kostochka and Luo~{\cite[Lemmas~5.2 and~5.3]{FKL21}}]\label{lem:lift}
		For each nonempty $T\subseteq\partial_2\B$, more than $|T|$ members of $\B$ contain a pair in $T$. In particular, $G$ lifts to $H$ by assigning distinct members of $\B$ to the pairs of $\partial_2\B$ and assigning $h_i$ to $a_i$.
	\end{lemma}
	
	For $N\ge K$ and $1\le a<K/2$, let $H_{N,K,a}$ be obtained from a clique of order $K-a$ by adding $N-K+a$ independent vertices, each adjacent to the same $a$ vertices of the clique. Let $h(N,K,a)=\binom{K-a}{2}+a(N-K+a)$. The following two lemmas will be used to study the structure of $G$.
	
	\begin{lemma}[Erd\H{o}s--Gallai and Kopylov~{\cite[Theorems~2.1 and~5.4 and Section~7]{FKL21}}]\label{lem:graph}
		Let $J$ be an $N$-vertex graph with no cycle of length at least $K\ge3$. Then $e(J)\le(K-1)(N-1)/2$. If $J$ is $2$-connected and $N\ge K\ge5$, then, for $t=\lfloor(K-1)/2\rfloor$,
		\[
		e(J)\le\max\{h(N,K,2),h(N,K,t)\}.
		\]
		Moreover, there exists an integer $s$ with $K-t\le s\le K-2$ such that deleting vertices of current degree at most $K-s$ successively leaves a graph of order $s$.
	\end{lemma}
	
	\begin{lemma}[F\"uredi, Kostochka, Luo and Verstra\"ete~{\cite[Theorem~2.2]{FKLV18}}]\label{lem:stability}
		Let $t\ge4$ and $N\ge2t+1$. If an $N$-vertex $2$-connected graph $J$ has no cycle of length at least $2t+1$ and $e(J)>\max\{h(N,2t+1,3),h(N,2t+1,t-1)\}$, then $J$ is a subgraph of $H_{N,2t+1,t}$ or $H_{N,2t+1,2}$.
	\end{lemma}
	
	By Lemma~\ref{lem:lift}, $G$ has no path of length $k$ and no cycle of length at least $c+1$. For $S\subseteq V(G)$, let the weight $w(S)$ be the number of pairs of $E_2$ and edges of $\B$ contained in $S$. Let $G_i$ be the blocks of $G$ with orders $b_i\ge2$. Each pair lies in exactly one block, and the vertices of each edge of $\B$ form a clique in $G$ and hence lie in exactly one block. By the block decomposition of each connected component,
	\begin{equation}\label{eq:blocks}
		e(H)=|E_2|+|\B|=\sum_i w(V(G_i)),\qquad \sum_i(b_i-1)\le n-1.
	\end{equation}
	In fact, in a component on $N$ vertices the sum of the orders of its blocks minus one, for each block, is $N-1$. Isolated vertices contribute zero.
	
	We need two estimates for $w$. Since the pairs of $E_2$ are disjoint from the shadow of $\B$, by~\cite[Lemma~5.5]{FKL21}, $w(S)\le\Phi(|S|)$, where $\Phi(x)=\max\{\binom{x}{2},\binom{x}{r}\}$. Let $v\in S$, $x=d_{G[S]}(v)$, and let $j$ be the number of pairs of $E_2$ from $v$ to $S\setminus\{v\}$. Every edge of $\B$ contained in $S$ and containing $v$ must use $r-1$ of the remaining $x-j$ neighbors of $v$. Since $j+\binom{x-j}{r-1}$ is convex in $j$ on $0\le j\le x$, its maximum is attained at an endpoint. Hence
	\[
	w(S)-w(S\setminus\{v\})\le j+\binom{x-j}{r-1}\le
	\max\left\{x,\binom{x}{r-1}\right\}=:\Psi(x).
	\]
	Both $\Phi$ and $\Psi$ are nondecreasing and convex on the nonnegative integers, since each is the maximum of two such functions. For $x\ge2$,
	\[
	\frac{\binom{x}{r}}{\binom{x}{2}}=\frac{\binom{x-2}{r-2}}{\binom{r}{2}},
	\qquad \frac{\binom{x}{r-1}}{x}=\frac{\binom{x-1}{r-2}}{r-1}.
	\]
	The two ratios are nondecreasing and equal one at $x=r+2$ and $x=r$, respectively. Thus $\Phi(x)=\binom{x}{2}$ for $x\le r+2$, $\Phi(x)=\binom{x}{r}$ for $x\ge r+2$, and $\Psi(x)=x$ for $x\le r$.
	
	First suppose $2\le q\le r-1$. Recall that $c\ge2r$ and $e(H)>\binom{c}{r}$. We will find a Hamilton-connected subhypergraph of order $c$. Suppose a block has order $c+j$ with $1\le j\le q$. Apply Lemma~\ref{lem:graph} with $N=c+j$ and $K=c+1$. If successive deletions of degree at most $c+1-s$ leave $s$ vertices, the weight of this block is at most $\Phi(s)+(c+j-s)\Psi(c+1-s)$. By~\cite[Eqs.~(2), (8) and Lemma~7.1]{FKL21}, since $c+1\ge r+4$ and $c+j=(c-1)+(j+1)$ with $j+1\le r$, this is at most $\binom{c}{r}+j-\binom{r}{2}$. By~\eqref{eq:blocks}, the sum of the orders minus one of the other blocks is at most $q-j\le r-2$. Their total weight is at most $\binom{q-j+1}{2}$, since $\Phi(x)=\binom{x}{2}$ for $x\le r+2$ and
	$\binom{a+1}{2}+\binom{b+1}{2}\le\binom{a+b+1}{2}$ for nonnegative integers $a,b$. It follows that
	\[
	e(H)\le\binom{c}{r}-\binom{r}{2}+j+\binom{q-j+1}{2}\le\binom{c}{r},
	\]
	where the last inequality follows from $j+\binom{q-j+1}{2}\le j+\binom{r-j}{2}\le\binom{r}{2}$ (the function in $j$ is convex on $[1,r-1]$, and both endpoint values are at most $\binom{r}{2}$). This is a contradiction.
	
	If all blocks have order at most $c-1$, then $b_i-1\le c-2$ and $\sum_i(b_i-1)\le c+q-1\le2(c-2)$ by~\eqref{eq:blocks}. For any two positive summands less than $c-2$, transferring one unit from the smaller to the larger does not decrease the sum of the values of $\Phi$ of the block orders, by convexity. Since $\Phi(1)=0$, the maximum under these conditions is attained when one summand $b_i-1$ equals $c-2$ and a second equals $q+1$. Here $q+2\le r+1$ and $c-1\ge r+2$, so $\binom{q+2}{2}\le\binom{r+1}{2}\le\binom{r+2}{r-1}\le\binom{c-1}{r-1}$. Hence
	\[
	e(H)\le\Phi(c-1)+\Phi(q+2)=\binom{c-1}{r}+\binom{q+2}{2}\le\binom{c}{r},
	\]
	a contradiction.
	
	Thus some block has vertex set $Q$ of order $c$. By~\eqref{eq:blocks}, the other blocks have total weight at most $\binom{q+1}{2}\le\binom{r}{2}$. Let $a$ be the number of pairs of $E_2$ in $Q$ and $M$ the number of $r$-sets of $Q$ not in $\B$. Since $w(Q)=\binom{c}{r}-M+a$ and $e(H)>\binom{c}{r}$, we have $M-a<\binom{r}{2}$. Suppose $xy$ is a pair of $Q$ absent from the shadow of the edges of $\B$ contained in $Q$. Then all $\binom{c-2}{r-2}$ $r$-sets of $Q$ containing $xy$ are missing from $\B$. Each pair of $E_2$ in $Q$ different from $xy$ also lies in at least $\binom{c-3}{r-2}\ge\binom{r}{2}$ missing $r$-sets not containing $xy$: choose a vertex of $\{x,y\}$ outside this pair and exclude it. Counting the incidences of these pairs with the additional missing $r$-sets, each of which is counted at most $\binom{r}{2}$ times, we obtain $M\ge\binom{c-2}{r-2}+a-1$. Since $c\ge r+3$,
	\[
	M-a\ge\binom{c-2}{r-2}-1\ge\binom{r+1}{3}-1\ge\binom{r}{2},
	\]
	a contradiction. Therefore the shadow of the edges of $\B$ on $Q$ is complete. Every edge of $\B$ containing a pair of this shadow is contained in the same block. By Lemma~\ref{lem:lift}, every spanning path on $Q$ lifts within $H[Q]$. Thus $H[Q]$ is Hamilton-connected, as required.
	
	In what follows, suppose $q\ge r$. Let $t=\lfloor c/2\rfloor$, $D=\binom{t}{r-1}$ and $F=\binom{c+1-t}{r}+(q+t-1)D$. Recall that $L=\binom{c-1}{r}+q+1$. Then $F$ and $L$ are the first two terms in~\eqref{eq:long}, and $e(H)>\max\{F,L\}$.
	
	In each block, consider the shadow of the edges of $\B$ contained in the block, restricted to the union of those edges. Each vertex $v$ of this shadow has degree at least $r+1$. Indeed, if it has degree $x$, then, by Lemma~\ref{lem:lift} applied to the $x$ pairs containing $v$, more than $x$ edges of $\B$ contain $v$ in this block. If $x\le r$, there can be at most $\binom{x}{r-1}\le x$ such edges, a contradiction. In particular, if the union is nonempty, it has at least $r+2$ vertices. If it has exactly $r+2$ vertices, its shadow is complete, and Lemma~\ref{lem:lift} implies that it contains more than $\binom{r+2}{2}=\binom{r+2}{r}$ edges of $\B$, which is impossible. Thus the union has at least $r+3$ vertices. Moreover, deleting vertices of current degree at most $r$ in a block cannot remove any member of $\B$ in this block, since the first deleted vertex from their union would still have degree at least $r+1$.
	
	\begin{claim}\label{claim8}
		Let $C_1$ and $C_2$ be cycles of lengths $i$ and $j$ in different blocks of $G$. Then $i+j\le c+2$. Furthermore, if $V(C_1)\cap V(C_2)=\varnothing$, then $i+j\le c+1$.
	\end{claim}
	\begin{proof}
		Fix the assignment of distinct edges of $H$ to the edges of $G$ from Lemma~\ref{lem:lift}. If $C_1$ and $C_2$ meet, they have exactly one common vertex, and removing an edge at this vertex from each cycle yields two paths that join at this vertex. Their union lifts to a Berge path of order $i+j-1$. If the cycles are disjoint, the defining nodes of the two lifted Berge cycles are disjoint. By connectivity of $H$, a shortest incidence path between these sets of nodes joins spanning paths of the cycles, as described in Section~\ref{sec:prelim}. The resulting Berge path has at least $i+j$ defining vertices. Since every Berge path of $H$ has at most $k=c+1$ defining vertices, we obtain both inequalities.
	\end{proof}
	
	We next bound the weight of a block and the weight outside it. We use the following observation: in a graph whose circumference is at most $j\ge2$, every nonempty induced subgraph has a vertex of degree at most $j-1$. For otherwise, an endpoint of a longest path in a subgraph of minimum degree at least $j$ has at least $j$ neighbors on the path. The subpath to its farthest neighbor, together with the edge joining the two ends, forms a cycle of length at least $j+1$.
	
	Assume first that $c\ge2r+1$. If the circumference of $G$ is at most $t+1$, we can delete vertices of degree at most $t$ until $c+1-t$ vertices remain. Since $c+1-t\ge r+2$ and $\Psi(t)=D$, we obtain $e(H)\le\binom{c+1-t}{r}+(q+t-1)D=F$, a contradiction. Thus a longest cycle has length $\ell\ge t+2$. Let it lie in a block of order $b$. By Claim~\ref{claim8}, the other blocks have circumference at most $c+2-\ell$. We can delete all but one vertex from each of these blocks successively, with degree at most $c+1-\ell$ at each step. By~\eqref{eq:blocks}, their total weight is at most $(n-b)\Psi(c+1-\ell)$.
	
	If $b=\ell$, retain all $b$ vertices of this block and let $s=b$. If $b>\ell$, by Lemma~\ref{lem:graph} with $K=\ell+1$ we can retain $s$ vertices by successive deletions of degree at most $\ell+1-s\le\lfloor\ell/2\rfloor\le t$. If $s\le c+1-t$, stop when $c+1-t$ vertices remain; this is possible because $b\ge\ell\ge t+2\ge c+1-t$. Since $c+1-\ell\le t$, the deleted vertices and the other blocks then have total weight at most $(q+t-1)D$. This again yields $e(H)\le F$.
	
	Hence $s>c+1-t$. Let $a=c+1-s$. Both the deletion degrees and $c+1-\ell$ are at most $a$. Counting the weight of the retained set, the deleted vertices and the other blocks yields
	\[
	e(H)\le\Phi(c+1-a)+(q+a-1)\Psi(a).
	\]
	If $s\le c-2$, then $3\le a\le t$. The bound is convex in $a$. Indeed, writing $\Delta f(a)=f(a+1)-f(a)$ for the forward difference, we have
	$\Delta^2((q+a-1)\Psi(a))=(q+a+1)\Delta^2\Psi(a)+2\Delta\Psi(a)\ge0$.
	The other term is convex by convexity of $\Phi$. At $a=t$ the bound equals $F$, and at $a=3$ it equals $\binom{c-2}{r}+3(q+2)$. It follows that either
	\begin{equation}\label{eq4}
		e(H)\le\max\left\{F,\binom{c-2}{r}+3(q+2)\right\},
	\end{equation}
	or one of the following holds.
	\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
		\item A block has order $c$, and every other nontrivial block is a bridge.
		\item A block has order $c-1$, and every other block has circumference at most three.
		\item A block has order greater than $c$, every other nontrivial block is a bridge, and deleting vertices of degree at most two from this block successively leaves $c-1$ vertices.
	\end{enumerate}
	Indeed, if~\eqref{eq4} does not hold, then $s\ge c-1$. If $b=\ell=s\ge c-1$, then $\ell\le c$, and Claim~\ref{claim8} yields (i) or (ii). Otherwise $s\le\ell-1\le c-1$, so $s=c-1$, $\ell=c$ and $\ell+1-s=2$. Claim~\ref{claim8} then yields (iii).
	
	Next suppose $c=2r\ge10$ and $\B\ne\varnothing$. Let a member of $\B$ lie in a block of order $b$ and circumference $\ell$. As the shadow of the members of $\B$ in this block has minimum degree at least $r+1$, the observation on longest paths implies $r+2\le\ell\le c$. By Claim~\ref{claim8}, the other blocks have circumference at most $c+2-\ell\le r$. Their shadows cannot contain a member of $\B$, since otherwise the same observation would give a cycle of length at least $r+2$. Their total weight is therefore at most $(n-b)(c+1-\ell)$.
	
	If $b=\ell$, let $s=b$. Otherwise apply Lemma~\ref{lem:graph} with $K=\ell+1$ to delete vertices of current degree at most $\ell+1-s\le r$ until $s\le\ell-1$ vertices remain. All members of $\B$ in this block survive, so $s\ge r+3$. In particular, the deleted members are pairs. Since $\ell+1-s\le c+1-s$, $c+1-\ell\le c+1-s$ and $\Phi(s)=\binom{s}{r}$, we have
	\[
	e(H)\le\binom{s}{r}+(n-s)(c+1-s).
	\]
	If $r+3\le s\le c-2$, this expression is convex in $s$, since the binomial coefficient is convex and the quadratic term has positive leading coefficient. At $s=c-2$ the bound is $\binom{c-2}{r}+3(q+2)$, and at $s=r+3$ it is
	\begin{equation}\label{eq5}
		\binom{r+3}{3}+(n-r-3)(r-2).
	\end{equation}
	If $s\ge c-1$, the same argument as above gives (i), (ii) or (iii).
	
	We will show that the bounds~\eqref{eq4} and~\eqref{eq5} are at most $\max\{F,L\}$. Define
	\[
	X=\binom{c-2}{r-1},\qquad
	\kappa=\frac{\binom{c-1}{r}+1-\binom{c+1-t}{r}-(t-1)D}{D-1}.
	\]
	Then $L-F=(D-1)(\kappa-q)$. We will verify that $X\ge2\kappa+5$ for $c\ge2r+1$ and for $c=2r\ge10$ below. Assuming this inequality, for $q\le\kappa$ we have
	$L-\bigl(\binom{c-2}{r}+3(q+2)\bigr)=X-2q-5\ge0$.
	For $q\ge\kappa$, since $D\ge3$, the difference between $F$ and the second entry of~\eqref{eq4} is nondecreasing in $q$ and is nonnegative at $q=\kappa$. This proves that~\eqref{eq4} implies $e(H)\le\max\{F,L\}$.
	
	For $c=2r$ and $r\ge5$, the coefficients of $q$ in $L$,~\eqref{eq5} and $F$ are $1,r-2,r$, respectively. Therefore it is enough to compare~\eqref{eq5} with $L$ at $q=\kappa=(\binom{2r-1}{r}-r^2)/(r-1)$. Multiplying the difference by $r-1$ yields
	\[
	2\binom{2r-1}{r}-(r-1)\binom{r+3}{3}+3r^2-10r+5>0.
	\]
	Indeed, $2\binom{2r-1}{r}\ge(r-1)\binom{r+3}{3}$ holds at $r=5$, since $252\ge224$. Replacing $r$ by $r+1$ multiplies the left side by $2(2r+1)/(r+1)>3$ and the right side by $r(r+4)/((r-1)(r+1))<2$. Also $3r^2-10r+5=r(3r-10)+5>0$ for $r\ge5$. Thus~\eqref{eq5} is at most $\max\{F,L\}$ for all $q$.
	
	Assuming $X\ge2\kappa+5$, we may therefore consider only (i)--(iii). Let $w$ denote the weight of the retained set of $c$ or $c-1$ vertices. In (i), by~\eqref{eq:blocks}, at most $q$ pairs lie in the other blocks. Since $e(H)\ge\max\{F,L\}+1$, we have
	$w\ge\max\{\binom{c-1}{r}+2,F+1-q\}$.
	In (ii), the sum of the orders minus one of the other blocks is at most $q+1$, and each allows successive deletions of degree at most two. In (iii), the other blocks are bridges and each deletion within the block has degree at most two. Since $\Psi(2)=2$, in (ii) and (iii) the total weight outside the retained set is at most $2(q+1)$. Thus
	\[
	\binom{c-1}{r}-w\le\min\{L-e(H)+q+1,(D-1)\kappa-(D-2)q\}\le\kappa.
	\]
	For the last inequality, since $e(H)\ge L+1$, the first entry is at most $q\le\kappa$ if $q\le\kappa$, and the second entry is at most $\kappa$ if $q\ge\kappa$.
	
	We will prove that these lower bounds on $w$ imply the existence of a Hamilton-connected subhypergraph of order $c$. Let $p$ be the number of vertices in the union of the members of $\B$ contained in the block from (i), (ii) or (iii). All these members survive the deletions in (iii). Every subgraph of their shadow lifts to these members by Lemma~\ref{lem:lift}. If $p\le c-2$, choose $c-2$ vertices of the retained set that contain this union. Their weight is at most $\Phi(c-2)=\binom{c-2}{r}$, since $c-2\ge r+2$ in the ranges under consideration. All other members counted by $w$ must be pairs. Hence
	\begin{equation}\label{eq6}
		w\le\binom{c-2}{r}+2c-3.
	\end{equation}
	If the retained set has order $c-1$, the last summand can be replaced by $c-2$.
	
	Suppose now that $p\in\{c-1,c\}$, and let $j=c+1-p$. If their shadow on this union is $j$-Hamiltonian, we obtain the required Hamilton-connected subhypergraph: for $p=c$, prescribe an arbitrary pair and lift the path obtained by removing this pair from the resulting Hamilton cycle; for $p=c-1$, use Claim~\ref{cl:extend}. We may therefore assume that this shadow is not $j$-Hamiltonian. Since $p\ge c-1\ge5$ and $j\le p-3$, Lemma~\ref{lem:posa} implies that at least $a-j$ vertices of this shadow have degree at most $a$, where $r+1\le a\le\lfloor(p+j-1)/2\rfloor=t$. The lower bound $a\ge r+1$ follows from the minimum degree of the shadow. A vertex of degree $x$ in this shadow is contained in at most $p-1-x$ pairs of $E_2$ on the union and at most $\binom{x}{r-1}$ edges of $\B$. For $x\ge r+1$, the function $\binom{x}{r-1}-x$ is increasing, as its forward difference is $\binom{x}{r-2}-1>0$. The weight of the union is therefore at most
	\[
	\Phi(p-(a-j))+(a-j)\left(p-1-a+\binom{a}{r-1}\right).
	\]
	Indeed, we count the members meeting the $a-j$ vertices using the last summand and the remaining members using the first. Since $p-(a-j)=c+1-a$, and if $p=c-1$ the one possible further retained vertex contributes at most $c-1$ pairs, in both cases we have
	\begin{equation}\label{eq7}
		w\le\Phi(c+1-a)+(a-1)\left(c-1-a+\binom{a}{r-1}\right).
	\end{equation}
	To see this when $p=c-1$, the difference between the two bounds is $c-3+\binom{a}{r-1}\ge c-1$, enough to count the further pairs.
	
	We next verify $X\ge2\kappa+5$ and exclude the bounds~\eqref{eq6} and~\eqref{eq7}, first when $r\ge4$ and $c\ge2r+2$. Then $t\ge5$ and $3\le r-1\le t-2$. Since $a\le t$ and $c+1-a\ge r+2$, we have $\Phi(c+1-a)=\binom{c+1-a}{r}$. By Pascal's identity and $c+1-a\ge t$,
	\[
	\binom{c-2}{r}-\binom{c+1-a}{r}
	=\sum_{i=c+1-a}^{c-3}\binom{i}{r-1}\ge(a-3)D.
	\]
	Also, $\binom{a}{r-1}\le D$ and
	$(a-1)(c-1-a)\le(a-1)(2t-a)\le(t-1)t$, where the last inequality follows from $a\le t$. Since $2c-3\le4t-1\le t(t-1)$ for $t\ge5$, both~\eqref{eq6} and~\eqref{eq7} imply
	$w\le\binom{c-2}{r}+2D+t(t-1)$.
	Using $D\ge\binom{t}{2}$, $X\ge\binom{2t-2}{3}$ and $\binom{c-1}{r}/X=(c-1)/r\le t/2$, we obtain
	\begin{align*}
		\frac{\kappa}{X}&<\frac{t}{2(\binom{t}{2}-1)}\le\frac5{18},&
		\frac{D}{X}&\le\frac{t}{4(2t-3)}\le\frac5{28},&
		\frac{t(t-1)}{X}&\le\frac{3t}{2(t-2)(2t-3)}\le\frac5{14}.
	\end{align*}
	For the second bound, $\binom{t}{i}/\binom{2t-2}{i}$ decreases in $i$ for $i\le t$, so we use $i=3$. The three upper bounds are obtained at $t=5$. In particular, $X-2\kappa>4X/9>5$ since $X\ge56$. Furthermore,
	$2D+t(t-1)<X$ and
	$\kappa+2D+t(t-1)<(5/18+10/28+5/14)X=125X/126<X$.
	Consequently $w<\binom{c-1}{r}$ and $w<\binom{c-1}{r}-\kappa$, contrary to the lower bounds on $w$ in (i)--(iii).
	
	If $r\ge5$ and $c\in\{2r,2r+1\}$, then $D=t=r$, so the interval $r+1\le a\le t$ from~\eqref{eq7} is empty. Since $\binom{c-1}{r}/((D-1)X)=(c-1)/(r(r-1))\le1/2$, and $\binom{c+1-t}{r}+(t-1)D-1\ge(r-1)D-1\ge(r-1)(D-1)$, we have $\kappa\le X/2-(r-1)$. Since $c\ge10$,
	\[
	X\ge\binom{c-2}{3}\ge(c-2)(c-3)\ge c(c-1)/2>2(2c-3).
	\]
	Here the second inequality uses $c-4\ge6$, while the third follows from $(c-2)(c-3)-c(c-1)/2=(c^2-9c+12)/2>0$ for $c\ge10$. Hence $X\ge2\kappa+5$, $X>2c-3$, and $X>\kappa+2c-3$. The last two inequalities exclude~\eqref{eq6} in (i)--(iii). For $(r,c)=(4,9)$, these three inequalities follow from $X=35$ and $\kappa=44/3$, and again the interval in~\eqref{eq7} is empty.
	
	Let $r=3$ and $c\ge9$. We first show $\kappa<2t-2$. For fixed $t$, its numerator increases by $\binom{2t-1}{2}-\binom{t+1}{2}>0$ when $c$ increases from $2t$ to $2t+1$. At $c=2t+1$, a calculation yields
	\[
	(D-1)(2t-2-\kappa)=\frac{(t-2)(t-1)(2t+3)}6>0.
	\]
	Since $X=\binom{c-2}{2}\ge2c+1\ge4t+1$ for $c\ge9$, we have $X>2\kappa+5$.
	
	We now show that the right sides of~\eqref{eq6} and~\eqref{eq7} are at most $\binom{c-1}{3}-(2t-2)$. For~\eqref{eq6}, it is enough that $X\ge2c-3+2t-2$. This holds at $c=9$, where both sides equal $21$, and for $c\ge10$ we have $X\ge3c-5\ge2c-3+2t-2$. For~\eqref{eq7}, note that the right side is convex on $4\le a\le t$, since $\Phi(c+1-a)=\binom{c+1-a}{3}$ and the second difference of $(a-1)(c-1-a+\binom{a}{2})$ at $a$ is $3a-4>0$. At $a=4$, the right side equals $\binom{c-3}{3}+3(c+1)$. The difference between $\binom{c-1}{3}$ and this value is $(c-3)^2-3(c+1)\ge2t-2$: for $c=9$ there is equality, and for $c\ge10$ the difference is at least $c-2$ since $(c-3)^2-3(c+1)-(c-2)=c^2-10c+8>0$. At $a=t$ and $c=2t$, the difference between $\binom{c-1}{3}-(2t-2)$ and the right side of~\eqref{eq7} equals $2t(t-1)(t-5)/3\ge0$ for $t\ge5$. When $c$ increases to $2t+1$ this difference increases by
	$\binom{2t-1}{2}-\binom{t+1}{2}-(t-1)=(3t^2-9t+4)/2>0$.
	For $c=9$, the only possible value is $a=t=4$, already checked. By convexity, the claimed bound follows. Since $\kappa<2t-2$, this contradicts the lower bounds on $w$.
	
	For $(r,c)=(3,8)$, we have $D=6$, $X=15$ and $\kappa=8/5$, so $X>2\kappa+5$. If the retained set has order seven and $p\le6$, use the improved estimate in~\eqref{eq6}; if $p=7$, then $j=2$ and $a=4$ are the only possible values in the degree bound from Lemma~\ref{lem:posa}. The earlier estimate before adding the possible extra vertex of the retained set gives
	\[
	35-8/5\le w\le\max\left\{\binom63+6,\binom52+2(2+6)\right\}=26,
	\]
	a contradiction. If the retained set has order eight, then (i) applies. Since $q\ge3$, and by~\eqref{eq6} and~\eqref{eq7},
	\[
	44\le29+5q=F+1-q\le w\le\max\left\{33,\binom52+3(3+6)\right\}=37,
	\]
	a contradiction. For $(r,c)=(3,7)$, we have $D=t=3$, $X=10$ and $\kappa=5/2$, so $X=2\kappa+5$. If $p>0$, then $p\ge r+3=6$ and the degree bound $r+1\le a\le t$ from~\eqref{eq7} is impossible; thus the shadow yields the desired Hamilton-connected subhypergraph. If $p=0$, we have at most $\binom72=21<\binom63+2$ pairs on seven vertices, or at most $\binom62=15<\binom63-\kappa$ pairs on six vertices, contradicting the bounds on $w$. This completes the proof for $c\ge2r+1$ and for $c=2r\ge10$ with $\B\ne\varnothing$.
	
	Suppose $(r,c)\in\{(3,6),(4,8)\}$ and $\B\ne\varnothing$. Let a member of $\B$ lie in a block of $G$. If this block has more than $c$ vertices, by Lemma~\ref{lem:graph} with $K=c+1$ there is a sequence of deletions of degree at most $r$ leaving at most $c-1$ vertices. Otherwise retain the entire block. No member of $\B$ in this block is lost. The union of these members has at least $r+3$ vertices and at most $c$ vertices, so its order is $c-1$ or $c$. As above, if its shadow is not $j$-Hamiltonian for $j=c+1-p$, Lemma~\ref{lem:posa}, as above, would imply $r+1\le a\le t=r$, which is impossible. The shadow therefore yields the required Hamilton-connected subhypergraph.
	
	It remains to consider $c=2r$ and $\B=\varnothing$. In this case all edges of $H$ are assigned to distinct pairs of $G$, so $e(H)=e(G)$. Since $F=rn-r^2+1$ and $L=\binom{2r-1}{r}+n-2r+1$, we will show that $e(G)>\max\{F,L\}$ is impossible.
	
	First we show that $n\ge3r$ and $n\ge r(r-1)$. By Lemma~\ref{lem:graph}, $e(G)\le r(n-1)$; since $e(G)>L$,
	\[
	n>\frac{1}{r-1}\binom{2r-1}{r}-1.
	\]
	If $r\ge5$, then $\binom{2r-1}{r}\ge r(r-1)(r+1)$. This holds for $r=5$, since $126>120$, and replacing $r$ by $r+1$ multiplies the two sides by $2(2r+1)/(r+1)>3$ and $(r+2)/(r-1)<2$, respectively. It follows that $n>r(r+1)-1$, or $n\ge r(r+1)$. For $r=3,4$, we deduce from $q\ge r$ that $n=2r+q\ge3r\ge r(r-1)$, as required.
	
	We next show that $G$ has a cycle of length $2r$. If its circumference is at most $2r-2$, then, by Lemma~\ref{lem:graph},
	$e(G)\le(r-1)(n-1)\le F$, where $F-(r-1)(n-1)=n-r(r-1)\ge0$.
	Suppose its circumference is $2r-1$, and a cycle of length $2r-1$ lies in a block of order $b$. By Claim~\ref{claim8}, every other block has circumference at most three. These blocks permit successive deletions of degree at most two, so by~\eqref{eq:blocks} there are in total at most $2(n-b)$ edges in them. If $b=2r-1$, the block has at most $\binom{2r-1}{2}$ edges. If $b\ge2r$, by Lemma~\ref{lem:graph} with $K=2r$ the block has at most
	\[
	\max\left\{2b+2r^2-9r+7,(r-1)b-\frac{(r+1)(r-2)}2\right\}
	\]
	edges. Since $r-1\ge2$, in both cases
	\[
	e(G)\le\max\left\{2n+2r^2-7r+3,(r-1)n-\frac{(r+1)(r-2)}2\right\}\le F,
	\]
	where the differences between $F$ and the two entries are $(r-2)(n-3r+1)$ and $n-r(r+1)/2$, respectively, both nonnegative by the lower bounds on $n$. This is a contradiction. Thus $G$ has a block $G_1$ containing a $2r$-cycle, and by Claim~\ref{claim8} all other blocks are bridges.
	
	Let $b=|V(G_1)|$ and $m=n-b$. If $b=2r$, then $e(G)\le\binom{2r}{2}+m=n+2r^2-3r$. For $r=3$, we have $F-(n+2r^2-3r)=2n-17>0$ since $n\ge9$. For $r\ge4$, since
	$\binom{2r-1}{r}\ge\binom{2r-1}{3}=2r^2-r-1+2r(r-1)(2r-7)/3\ge2r^2-r-1$,
	we have $n+2r^2-3r\le L$. Thus $b\ge2r+1$. By Lemma~\ref{lem:graph} with $K=2r+1$,
	\[
	e(G_1)\le\max\left\{2b+2r^2-7r+3,rb-\frac{r(r+1)}2\right\}.
	\]
	Adding $m$ to the first entry gives at most $F$, since the difference is $(r-2)(n-3r+1)+m\ge0$. Thus, as $e(G_1)\ge e(G)-m>F-m$, we have $e(G_1)>2b+2r^2-7r+3$. Since $e(G_1)\ge F+1-m=rn-r^2+2-m$, it follows that
	\begin{align*}
		0\le\eta&:=rb-\frac{r(r+1)}2-e(G_1)\\
		&\le\binom r2-2-(r-1)m.
	\end{align*}
	In particular, $m<r/2$.
	
	We claim that $b\ge2r+2$ and $b>r+3+\eta$. For $r=3$, we have $m=0$, $\eta\le1$ and $b=n\ge9$, which imply the claim. For $r=4$, we have $m\in\{0,1\}$ and $\eta\le4-3m$. In addition, $e(G)\le e(G_1)+m\le4(n-m)-10+m\le4n-10$. As $e(G)>L=n+28$, we have $n\ge13$ and $b\ge13-m$, which imply both inequalities. For $r\ge5$, using $m\le(r-1)/2$ and $n\ge r(r+1)$, we have $b\ge r(r+1)-(r-1)/2\ge2r+2$. Together with $\eta\le\binom r2-2$, this yields $b-r-3-\eta\ge(r^2-1)/2>0$.
	
	We now apply Lemma~\ref{lem:stability}. Let $J$ be obtained from $G_1$ by adding a new vertex $v$ adjacent to every vertex of $G_1$. The graph $J$ is $2$-connected. A cycle of $J$ through $v$ yields a path in $G_1$ after removing $v$. Since $G_1$ lifts to $H$, it contains no path on $2r+2$ vertices. Thus $J$ has circumference at most $2r+2$. Also, $|V(J)|=b+1\ge2r+3$. We apply Lemma~\ref{lem:stability} with $t=r+1\ge4$. In fact, since $e(J)=e(G_1)+b$, the two required inequalities are
	\begin{align*}
		e(G_1)&> h(b+1,2r+3,3)-b=2b+2r^2-7r+3,\\
		e(G_1)&> h(b+1,2r+3,r)-b=rb-\frac{r(r+1)}2-(b-r-3).
	\end{align*}
	The first holds by the preceding estimate on $e(G_1)$, and the second by $\eta<b-r-3$. Hence $J\subseteq H_{b+1,2r+3,2}$ or $J\subseteq H_{b+1,2r+3,r+1}$. In either graph, $v$ must be a clique vertex adjacent to all independent vertices of the host, since these are the only vertices of degree $b$ (recall $b+1\ge2r+3$). In the first host, removing $v$ leaves a clique on $2r$ vertices, and each remaining vertex has degree one. Thus $e(G)\le\binom{2r}{2}+b-2r+m=n+2r^2-3r$, already excluded. In the second host, removing $v$ leaves a clique on $r$ vertices joined to an independent set of order $b-r$. Let $A$ and $I$ be the two vertex sets, respectively. The number of edges missing from this host of $G_1$ is exactly $\eta$.
	
	We show that, even after deleting one more edge of $G_1$ and excluding at most two vertices of $I$, there is a path starting at any prescribed $a_1\in A$ and using all $r$ vertices of $A$ alternately with $r$ vertices of $I$. Let $W\subseteq I$ be the set of available vertices, and let $d\le\eta+1$ be the number of missing host edges after such a deletion. Order $A$ as $a_1,\ldots,a_r$. It is enough to find distinct representatives of the $r$ sets
	\[
	N(a_i)\cap N(a_{i+1})\cap W\ (1\le i<r),\qquad N(a_r)\cap W
	\]
	in the graph after the deletion. Hall's condition holds if
	$|W|\ge\max\{d+2,r+\lfloor d/2\rfloor\}$.
	Indeed, each set contains at least $|W|-d\ge2$ vertices, so any one or two sets satisfy the condition. If at least three sets are chosen, then a vertex of $W$ not in their union must be incident to at least two missing edges to $A$, since one missing edge can exclude it from at most two sets. There are at most $\lfloor d/2\rfloor$ such vertices of $W$. Their union therefore has at least $|W|-\lfloor d/2\rfloor\ge r$ vertices.
	
	These size conditions hold: for $r=3$, we have $|W|\ge b-r-2\ge4$ and $d\le2$. For $r=4$, we have $|W|\ge7-m$ and $d\le5-3m$, where $m\in\{0,1\}$. For $r\ge5$, we have $|W|-d\ge b-r-3-\eta\ge(r^2-1)/2\ge r$. Therefore, by Hall's theorem, the sets admit distinct representatives $u_1,\ldots,u_r$ in the given order, and $a_1,u_1,a_2,u_2,\ldots,a_r,u_r$ is the required path.
	
	Let $X_0=V(H)\setminus V(G_1)$. We first show that no edge $e$ of $H$ contains distinct vertices $y\in I$ and $x\in I\cup X_0$. Otherwise change the assignment of edges of $H$ to pairs so that $xy$ is an assigned pair. If $xy$ is already such a pair, no change is needed. If not, replace the pair assigned to $e$ by $xy$. This does not affect the injectivity of the assignment and removes at most one edge of $G_1$. Since $G_1$ is $2$-connected and every neighbor of $y$ in $G_1$ belongs to $A$, at least one pair $ya_1$ with $a_1\in A$ remains assigned. By the preceding argument, there exists an alternating path from $a_1$ in the remaining host edges avoiding $x,y$. Adding the vertices $x,y$ at the start with pairs $xy$ and $ya_1$ gives a path on $2r+2$ vertices with distinct assigned edges, and hence a Berge path of length $2r+1=k$ in $H$, a contradiction. Thus every edge of $H$ meeting $I$ consists of exactly one vertex of $I$ and $r-1$ vertices of $A$. There are at most $|I|\binom{r}{r-1}=r|I|$ such edges.
	
	Since $m<r$, every edge avoiding $I$ meets $A$. Suppose an edge $e$ contains two distinct vertices $x,y\in X_0$, and a different edge $f$ contains $x$. Both $e$ and $f$ avoid $I$, so we can choose $a_1\in f\cap A$. Take an alternating path from $a_1$ in $G_1$. Each pair of this path contains a vertex of $I$, so its assigned edge is neither $e$ nor $f$. Adding $y,e,x,f,a_1$ to the beginning of the lifted path yields a Berge path on $2r+2$ vertices, a contradiction. Consequently, if an edge contains at least two vertices of $X_0$, all of those vertices have degree one in $H$. Every other vertex of $X_0$ lies in at most $\binom{r}{r-1}=r$ edges, because each edge containing such a vertex consists of that vertex and $r-1$ vertices of $A$. Counting the edges meeting $X_0$ by the sum of degrees of these vertices gives at most $r|X_0|$ edges. Finally, $|A|=r$, so at most one edge is contained in $A$. Hence
	$e(H)\le r|I|+r|X_0|+1=rn-r^2+1=F$, the final contradiction.
	
	This completes the proof of Theorem~\ref{thm:long}.
	
	\section{Concluding remarks}
	
	We first consider the case in which the nonprivate incidence graph is $2$-connected. Recall the notation $M(n)$ in Section~\ref{sec:short}. For $8\le k<r$ and $r<n\le4r-k+1$, the maximum number of edges without a $\BP_k$ is $k-1$. Indeed, by Claim~\ref{c:thm3},
	\[
	m\ge k\ \Longrightarrow\ n\ge k-2+k(r-k+2)
	=4r-k+1+(k-4)(r-k)-3>4r-k+1.
	\]
	Since $M(n)\ge k$ for $n\ge3r-1$, every extremal family of Theorem~\ref{thm:short} with $3r-1\le n\le4r-k+1$ has a cut node in its nonprivate incidence graph.
	
	For the lower bound, choose $k-1$ distinct $r$-sets on $r+1$ vertices containing a fixed pair. Since there are only $k-1$ edges, no Berge path of length $k$ exists. Replacing repeated incidences outside the pair by private vertices, one at a time, reaches every order from $r+1$ up to $2+(k-1)(r-2)=4r-k+1+(k-5)r-k+3>4r-k+1$. The two vertices of the pair and the $k-1$ labels induce $K_{2,k-1}$. Every other nonprivate vertex has at least two neighbours among the labels. Since $K_{2,k-1}$ is $2$-connected, adjoining these vertices preserves $2$-connectivity.
	
	For $k=r$ and $r<n\le3r$, Theorem~\ref{thm:short} gives the upper bound $\max\{r-1,\lfloor(n-r+2)/2\rfloor\}$ under the same condition. The preceding construction reaches $3r$ since $r^2-6r+4>0$. At $n=3r-2,3r-1,3r$ the extremal sunflower constructions in the theorem have nonprivate incidence graphs $K_{r,r-2}$, $K_{r,r-2}$ minus one edge, and $K_{r+1,r-2}$, respectively, all $2$-connected.
	
	For $r\ge9$ and $m\ge8$, taking $k=\min\{m,r-1\}$ in the first bound forces a path of length $k$ whenever $n+k\le4r+1$. The sunflower with $r$ edges and core size $r-2$ shows that the cap $r-1$ is sharp.
	
	Finally, for $8\le k<r$, let $n_0$ be the least order of a $\BP_k$-free family with $k$ edges and $2$-connected nonprivate incidence graph. We have
	\[
	4r-k+2\le n_0\le \min\{k-2+k(r-k+2),\,4r-5\}.
	\]
	The first upper bound uses the sunflower. For the second, take three single edges and $k-3$ distinct $r$-edges on $r+1$ vertices. All edges contain a common pair and the four families are disjoint outside it. Their union has order $2+3(r-2)+(r-1)=4r-5$. A path changes families at most twice and uses at most $(k-3)+2=k-1$ edges. The common pair ensures two-connectivity as above.
	
	Suppose that deleting two vertex nodes from the full incidence graph leaves $j\ge4$ components containing labels. Each such component contains at least $r-2$ vertex nodes, since every label has degree at least $r-2$ after the deletion. If $j=4$, at least one component contains two labels, as $k\ge8$. If their union after the deletion had size $r-2$, both original edges would be the union of that same $(r-2)$-set and the two deleted vertices, contrary to simplicity. Hence that component contains at least $r-1$ vertex nodes. Thus $n\ge2+j(r-2)+\ind_{j=4}\ge4r-5$, which proves that the construction is sharp under this condition. Without this extra condition, $k=8$ gives $4r-6\le n_0\le\min\{8r-42,4r-5\}$. Hence $n_0=30$ at $r=9$ and $n_0\in\{4r-6,4r-5\}$ for $r\ge10$.
	
	For $k\ge r+3$ and $n\ge k+r-1$, the three terms of~\eqref{eq:long} have slopes $\binom{a}{r-1}$, $1$ and $1/(r-1)$ in $n$. For $k\ge2r+1$ we have $a\ge r$, so the first term is largest for all sufficiently large $n$. For $r+3\le k\le2r$, we have $a\le r-1$, and the first term is at most the second (as shown in the proof of Theorem~\ref{thm:long}). When the third term is allowed, the third term minus the second is
	\[
	\binom{k-2}{r-1}-1-\frac{r-2}{r-1}(n-k+1).
	\]
	Thus for $r+3\le k\le2r$ the third construction is extremal precisely when
	\[
	(r-1)\mid(n-k+1)
	\qquad\text{and}\qquad
	n-k+1\le\frac{r-1}{r-2}\left(\binom{k-2}{r-1}-1\right).
	\]
	For $(r,k)=(3,10)$, the terms are $6n-16$, $n+48$ and $84+(n-9)/2$. The last term is allowed only at odd orders. The maximum therefore drops from $86$ at $n=13$ to $68$ at $n=14$.
	
	For $k\ge r+3$, Lemma~\ref{lem:outside} describes the edges outside any $(k-1)$-set that induces a Hamilton-connected $r$-graph in an extremal family. For $n\ge k+r-1$, it remains to classify the extremal families with no such set.

\end{document}